\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[margin=30mm,headheight=15pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}
\newtheorem*{rem}{Remark}
\allowdisplaybreaks[2]
\usepackage[unicode,hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Greene--Krantz conjecture for pseudoconvex domains and for domains in C2},
pdfauthor={Armen Edigarian},
pdfsubject={Noncompact automorphism groups, pseudoconvexity and finite type}}
\begin{document}
\newcommand{\HH}{\mathbb H}
\newcommand{\D}{\mathbb D}

\newcommand{\diver}{\operatorname{div}}
\newcommand{\Gam}{\Gamma}

\title[The Greene--Krantz conjecture]
{The Greene--Krantz conjecture for\\
pseudoconvex domains and for domains in $\C^2$}

\author[A. Edigarian]{Armen Edigarian}
\address{Institute of Mathematics,
Jagiellonian University,\newline
Prof.~St.~\L{}ojasiewicza~6, 30-348 Krak\'ow, Poland}
\email{armen.edigarian@uj.edu.pl}

\date{30 December 2026}

\begin{abstract}
Let $D$ be a bounded domain in $\C^n$, $n\ge2$, with $C^\infty$
boundary and noncompact automorphism group. We prove that if
$D$ is pseudoconvex, every point of $\partial D$ has finite
D'Angelo one-type. In dimension two we prove that $D$ is
necessarily pseudoconvex and hence that every boundary point
has finite type. We construct a one-parameter group of
automorphisms from translations near the boundary and compare
the order of contact of a holomorphic curve with the rate of
contraction of the differential along an orbit.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Let $D$ be a bounded domain in $\C^n$. A point $p\in\partial D$
is a boundary orbit accumulation point if $\varphi_j(a)\to p$
for some $a\in D$ and some sequence $\varphi_j\in\Aut(D)$.
Denote the set of these points by $L(D)$. Greene and Krantz
conjectured that every point of $L(D)$ has finite type when
$\partial D$ is smooth \cite{GKB,GK}. See also
\cite[p.~812]{Krantz}.

We prove the following two results.

\begin{thm}\label{main}
Let $D\Subset\C^n$, $n\ge3$, be pseudoconvex with $C^\infty$
boundary. If $\Aut(D)$ is noncompact, every point of
$\partial D$ has finite D'Angelo one-type.
\end{thm}

\begin{thm}\label{mainc2}
Let $D\Subset\C^2$ have $C^\infty$ boundary. If $\Aut(D)$
is noncompact, then $D$ is pseudoconvex and every point of
$\partial D$ has finite D'Angelo one-type.
\end{thm}

Here the type at $p$ is
\[
           \Delta_1(p)=\sup_{\gamma}
           \frac{\operatorname{ord}_0(\rho\circ\gamma)}
                {\operatorname{ord}_0(\gamma-p)},
\]
where $\rho$ is a smooth defining function near $p$ and
$\gamma$ ranges over all nonconstant holomorphic curve germs
$(\C,0)\to(\C^n,p)$, including singular germs. Throughout the
paper smooth means $C^\infty$ and $\Aut(D)$ carries the
compact-open topology.

Both theorems concern the whole boundary. In the convex case
this conclusion was obtained by Arosio and \"Okten
\cite[Theorem~1.2]{AO}. Their proof starts with a
one-parameter group of automorphisms obtained by rescaling,
as in the work of Bedford and Pinchuk \cite{BedPin}. We also
use a one-parameter group. We first explain what information
about a single orbit suffices to bound the type. This will
indicate which group to look for.

\subsection*{An orbit and the order of contact}
In the upper half-plane the iterates of $w\mapsto w/(1-w)$
take $i$ to $i/(1-ji)$. Their distance to the real axis is
$(1+j^2)^{-1}$. On the domain $\im w>|z|^{2m}$ the same
map in the last variable occurs in the group
\[
 T_t(z,w)=\left(\frac{z}{(1-tw)^{1/m}},\frac{w}{1-tw}\right),
                          \qquad t\in\R ,
\]
where we continue the root from $t=0$. Along the orbit of
$(0,i)$ the differential in the $z$ direction has modulus
$(1+t^2)^{-1/(2m)}$. Thus the exponent $1/m$ of its decay
determines the type $2m$ at the origin.

Suppose now that $f\in\Aut(D)$ and $x_j=f^j(a)\to p$,
where $\delta(x_j)\asymp j^{-2}$ and
$\|d(f^j)_a\|\le C_\epsilon j^{-\beta+\epsilon}$ for some
$\beta>0$ and every $\epsilon>0$. Here $\delta$ denotes the
Euclidean distance to the boundary. Take a curve through
$p$ of multiplicity $k$ and contact at least $N$. If we can
move the curve to $x_j$ so as to obtain a disc
\[
    g_j(\zeta)=x_j+b_j\zeta^k+O(\zeta^{k+1})\in D,
       \qquad |\zeta|<c j^{-2/N},\qquad \liminf_j |b_j|>0,
\]
Cauchy's estimate for $f^{-j}\circ g_j$ gives
\[
     |(d(f^j)_a)^{-1}b_j|\le C j^{2k/N}.
\]
It follows that $\beta\le2k/N$. The difficulty is that $x_j$
may approach $p$ tangentially. In Section~\ref{transport} we use
pseudoconvexity in a two-dimensional section to correct the
pseudoconvexity in a two-dimensional section to correct the
translation of the curve. Once $p$ has finite type, we show
that a chain of discs of nearly minimal length crossing a
small annulus about $p$ must meet a fixed compact subset of
$D$. Applying this observation to both ends of the orbit gives
$f^j(q)\to p$ for every $q\in\partial D\setminus\{p\}$.

\subsection*{Finding the orbit}
The model group above is defined also for $\im t>0$, when
its maps carry the domain into itself. Its generator vanishes
to second order at the origin. For a general flow with these
complex times we shall obtain the orbit estimates starting
only from a boundary zero of the generator $V$ at which
\[
                          \operatorname{tr}dV=0 .
\]
First the differential must be nilpotent. Among such zeros
we choose one through which there is no analytic disc in
the boundary. The principal difficulty is to show that the
normal derivative of $V$ at this point vanishes. A nonzero
normal derivative would determine a formal curve in the
boundary. Since the boundary is only smooth, a formal
curve alone gives no contradiction. In Section~\ref{corank}
we use the differential equation for this curve to obtain
an analytic disc in the boundary. We can then determine the quadratic
term of $V$ and construct the orbit. These arguments form
the proof of Theorem~\ref{nilthm}.

To obtain the flow, let $\varphi_j$ be automorphisms tending
on compact sets to $G:D\to\partial D$. If $G$ is constant,
one can translate near its value in a fixed direction and
pull the translations back by $\varphi_j$. If $G$ varies,
the direction of translation has to vary holomorphically
with the point. A choice of the time scale may change by a
positive factor on continuation round a loop. We therefore
construct the group first on a covering of $D$.

It remains to arrange the trace condition. The pullback of a
constant field by $\varphi_j$ has zero divergence in the
$\varphi_j$ coordinates, but its flow need not be complete.
To see the precision needed in replacing it by a complete
field, write $J_j=\det d\varphi_j$. Then
\[
   \diver((\varphi_j)_*Y)(\varphi_j x)
           =\diver Y(x)+Y(\log J_j)(x).
\]
The logarithmic derivatives need not be bounded as $j\to\infty$.
In Sections~\ref{qframes}--\ref{projection} we estimate the error
of approximation by comparing Bergman kernels on an exhaustion
of the covering. In Section~\ref{lie} we use conjugation in
the Lie algebra of $\Aut(D)$ to find a generator with the
required zero.

The proof of Theorem~\ref{main} in
Sections~\ref{construction}--\ref{lie} applies for $n\ge2$.
Thus to prove Theorem~\ref{mainc2} it suffices to show that
$D$ is pseudoconvex. Suppose, to the contrary, that the Levi
form is negative at some boundary point.
A constant limit of automorphisms and a limit of rank one
lead by different arguments to a generator with a boundary
zero of trace zero. In Section~\ref{sec:half} we study the
flow near this zero for times of order $1/|w|$, where $w$
is a complex normal coordinate. Continuation in complex time
above the pole of the limiting flow relates the Levi forms
on the two sides of the zero. This proves local pseudoconvexity
there and gives the contradiction to the existence of a
negative Levi direction.

\setcounter{tocdepth}{1}
\tableofcontents

\section{Translations near the boundary}\label{construction}

We first give a construction common to the two theorems.
In this section $D\Subset\C^n$, $n\ge2$, is smoothly bounded.
Write $\rho$ for a smooth defining function, negative on $D$,
equal to signed distance near $\partial D$ and to a negative
constant well inside $D$. We use the normalization
$k_{\D}(0,r)=\tanh^{-1}r$ for the Kobayashi distance and
write $\kappa_D$ for its infinitesimal form.

The group $\Aut(D)$ is a Lie group by Cartan's theorem
\cite{Cartan}. If it is noncompact we may choose a sequence
$\varphi_j$ escaping its compact subsets. Such a sequence is
compactly divergent, that is, $\varphi_j(K)$ eventually misses
each fixed compact subset of $D$ whenever $K\Subset D$.
Indeed, otherwise $\varphi_j(a_j)\to b\in D$, $a_j\to a\in D$
after extraction. Take simultaneous normal limits of the maps
and their inverses. These limits are inverse near $a$ and $b$.
By Hurwitz's theorem their Jacobians do not vanish anywhere.
Openness puts both images in $D$, and the identity theorem
then gives inverse automorphisms, a contradiction.

Pass to a subsequence so that $\varphi_j\to G:D\to\partial D$
uniformly on compact sets. First suppose that $G$ is constant,
say $G=p$. Choose a unit vector $e$ with $2\partial\rho(p)e=i$.
Real multiples of $e$ are tangent to the boundary, whereas
$ie$ points inwards. We would like to take limits of
\[
           \varphi_j^{-1}(\varphi_j(x)+s_j\zeta e),
                            \qquad \im\zeta\ge0 .
\]
At $\zeta=i$ the translation is strictly inward. We can
therefore increase $s_j$ until the inverse image has moved a
prescribed small distance on a fixed ball. The addition law
will then give the real translations as well.

For a nonconstant $G$ the inward direction depends on $G(x)$.
To choose one scale on the whole domain we first allow the
translation vector $v$ to vary independently of $x$. Put
\[
           \theta(y)=2\partial\rho(y)/i,\qquad
           d\rho_y(v)=-\im(\theta(y)v).
\]
Write $\theta_x^G=\theta(G(x))$ and consider
\[
     \mathcal E=\{(x,v)\in D\times\C^n:\im(\theta_x^G v)>0\}.
\]
It is connected since its fibres are convex and there is a
continuous section, for instance $i(\theta_x^G)^*$, where the star denotes the Hermitian transpose.

\begin{lem}\label{jointtranslations}
Suppose $\varphi_j\in\Aut(D)$ converge locally uniformly to
$G:D\to\partial D$. After taking a
subsequence, there are $s_j>0$, $s_j\to0$, such that the maps
\[
        P_j(x,v)=\varphi_j^{-1}(\varphi_j(x)+s_jv)
\]
are eventually defined and converge uniformly on compact
subsets of $\mathcal E$ and locally across its edge
$\im(\theta_x^G v)=0$, $x\in D$. The limit $\mathcal T$ takes values
in $D$. Writing $\mathcal T_v x=\mathcal T(x,v)$, we have
\begin{equation}\label{eq:c2laws}
 \mathcal T_0x=x,\qquad G(\mathcal T_vx)=G(x),\qquad \mathcal T_u \mathcal T_vx=\mathcal T_{u+v}x
\end{equation}
whenever $\im(\theta_x^G u),\im(\theta_x^G v)\ge0$.
For fixed $v$ the map $\mathcal T_v$ is locally biholomorphic at these
points, and $\mathcal T_vx$ depends on $v$ only through $\theta_x^G v$.

Furthermore
\begin{equation}\label{eq:c2tensor}
 \mathcal W_j=s_j(d\varphi_j)^{-1}\longrightarrow \mathcal W=\partial_v\mathcal T(\cdot,0),
 \qquad dG\,\mathcal W=0,\qquad \mathcal W(x)|_{\ker\theta_x^G}=0
\end{equation}
on compact subsets of $D$, where $\mathcal W$ is a holomorphic matrix
of rank at most one, not identically zero. On each $K\Subset D$
there is $c_K>0$ with
\begin{equation}\label{translower}
               \delta(\varphi_j x)\ge c_K s_j
                     \quad(x\in K)
\end{equation}
eventually. If $\mathcal W$ is nonzero everywhere on $K$, the opposite
bound $\delta(\varphi_j x)\le C_Ks_j$ holds as well.
\end{lem}

\begin{proof}
Fix $a\in D$ and $e$ with $\theta_a^G e=1$. On a small closed
ball $B$ about $a$, shifts $\varphi_j(x)+ise$ are in $D$
for $0\le s\le s_0$, with $s_0>0$ independent of large $j$.
For fixed $s>0$ these points stay in a compact subset of $D$,
so their inverse images escape compact sets. Let $s_j$ be the
first $s>0$ with
\[
          \max_{x\in B}|\varphi_j^{-1}(\varphi_j x+ise)-x|
                   =\varepsilon .
\]
Choose $\varepsilon$ so small that these maps up to the
stopping time stay in a compact subset of $D$ on $B$ and their
differentials at $a$ are within $1/2$ of the identity, by
Cauchy's estimate. This choice gives $s_j\to0$.

On compact subsets of $\mathcal E$ the change in $\rho$ is
$-s_j\im(\theta_x^G v)+o(s_j)$. Take a joint normal limit
$\mathcal T$ with values in $\overline D$. The Jacobian with respect to $x$ is
nonzero at $(a,ie)$ and hence everywhere by Hurwitz's theorem
in the joint variables applied to $\det d_x P_j$. Openness
gives $\mathcal T(\mathcal E)\subset D$. For fixed $v$, $\mathcal T_v$ is
injective wherever the strict inequality holds. Two distinct
local inverse branches at the same value would persist for
$P_j(\cdot,v)$. Passing to the limit first in
$\varphi_j(P_j(x,v))=\varphi_j(x)+s_jv$ and then in
the addition law gives the last two identities of \eqref{eq:c2laws}
for strict inequalities.

We claim that $\mathcal T_{tv}x\to x$ locally uniformly on $\mathcal E$
as $t\downarrow0$. Any normal limit $H(x,v)$ takes interior
values for $x\in B$, $v=ie$, by the stopping rule. It therefore
takes interior values on a nonempty open subset of the joint
domain. There $G(H(x,v))=G(x)$ and
\[
                 \mathcal T_v H(x,v)=\lim_{t\downarrow0} \mathcal T_{(1+t)v}x=\mathcal T_vx
\]
along the chosen sequence. Injectivity gives $H(x,v)=x$ there,
and uniqueness proves the claim on $\mathcal E$.

Near a pair $(x_0,v_0)$ on the edge, choose a fixed vector $u$
strictly inward at $G(x_0)$, small enough that $\mathcal T_u$ has a
local inverse near $x_0$ close to the identity. This is possible
by the preceding convergence along any inward ray. Then
\[
                        \mathcal T_{v+u}\mathcal T_u^{-1}x
\]
is defined near $(x_0,v_0)$, because $G(\mathcal T_u^{-1}x)=G(x)$.
It gives the required continuation by addition. The same
formula with the converging local inverse branches of
$P_j(\cdot,u)$ gives precisely $P_j(x,v)$ there, including
the assertion that the argument of $\varphi_j^{-1}$ lies in
$D$. This proves convergence across the edge, invertibility
of the differentials in $x$ and \eqref{eq:c2laws} by continuity.
For fixed $x$, boundedness on each complex affine hyperplane
$\theta_x^G v=\zeta$, $\im\zeta>0$, gives constancy on that
hyperplane by Liouville's theorem. Continuity takes care of
real $\zeta$.

Differentiation at $v=0$ gives \eqref{eq:c2tensor}. Were $\mathcal W$
identically zero, differentiation of the addition law along
rays would make every $\mathcal T_v$ the identity, contrary to the
displacement $\varepsilon$ at $ie$. The continuations at
$(x,0)$ show that $\varphi_j(x)$ admits a ball of radius
$c s_j$ in $D$, locally uniformly in $x$. This gives
\eqref{translower}. Finally Cauchy's estimate gives
$\|\mathcal W_j(x)\|\le C s_j/\delta(\varphi_j x)$, proving the upper
bound.
\end{proof}

Fix a closed Euclidean ball $K_0\Subset D$ of positive radius.
We can and will take
\begin{equation}\label{scale}
        s_j=\min_{K_0}\delta\circ\varphi_j,\qquad
        \delta(\varphi_j x)\ge c_K s_j\quad(x\in K\Subset D).
\end{equation}
Indeed, by the lemma the minimum is bounded below by a
positive multiple of the scale just constructed. For the upper
bound choose a point in $K_0$ where $\mathcal W\ne0$. Taking
a subsequence, the quotient of the two scales tends to a
positive number. Replacing the scale in the lemma by the
minimum merely rescales the parameter of the limiting maps.
For a pair on the edge this follows from convergence on a
neighbourhood of the rescaled pair.

\subsection*{Choosing the direction holomorphically}
From now until the end of Section~\ref{lie} we assume that
$D$ is pseudoconvex, except where expressly indicated.
We shall use the following estimate for the mean distance
to the boundary. By \cite[Lemma~2.4]{KC} there are
$\alpha\in(0,1)$ and $C>0$ such that for every holomorphic
$g:\D\to D$ and $u=-\rho\circ g$,
\begin{equation}\label{azmean}
    \frac{1}{2\pi}\int_0^{2\pi}u(te^{i\theta})\,d\theta
                     \le C u(0),\qquad 0<t<\alpha .
\end{equation}
In particular $D$ is taut. If a normal limit takes a boundary
value, apply \eqref{azmean} on complex lines through that
point in the source. It takes only boundary values near the
point, hence on the entire connected source.

In the notation of Lemma~\ref{jointtranslations}, a direction $E$
with $\theta_x^G E>0$ gives an upper half-plane of
parameters $\zeta$ for which $\mathcal T_{\zeta E}x$ is
defined. We want $E$ to depend holomorphically on $x$.
This can be done locally. We shall see that two local
choices give the same motion up to a constant positive
change of time. We introduce a covering to allow for the
change of scale on continuation round a loop.

Let $\pi:X\to D$ be the connected regular covering corresponding
to the kernel of the homomorphism
\[
       \pi_1(D)\longrightarrow
       \Gam=H_1(D;\mathbb Z)/\mathrm{torsion}\simeq\mathbb Z^b .
\]
It is the restriction of the same covering of $\overline D$.
Indeed a smooth inward deformation gives a homotopy equivalence,
and the compact manifold with boundary has finite homotopy type.
We denote the manifold with boundary upstairs by $\overline X$.
All vector components on $X$ are written in the coordinates $\pi$.
We often suppress $\pi$ in functions pulled back from $D$.

\begin{lem}\label{frames}
There is a character $\chi:\Gam\to\R_{>0}$, a positive smooth
function $A$ on $X$ with $A(\gamma x)=\chi(\gamma)A(x)$, and
local holomorphic vector functions $E$ on $X$ such that
\[
      2\partial\rho(G(\pi x)) E(x)=i A(x),\qquad
          |E(x)|\le C A(x).
\]
\end{lem}
\begin{proof}
We first work on $D$. Choose locally a constant unit vector
$e$ with $|2\partial\rho(G)e|>1/2$. For $E=b e$ the required
argument of $b$ is $\pi/2-\arg(2\partial\rho(G)e)$.
We show that this function is pluriharmonic. After rotating
$e$ by a constant of modulus one, pull the boundary back by
$(x,w)\mapsto G(x)+we$ and write it as
$\im w=h(x,\re w)$, with the domain above the graph.
We have $h(x,0)=0$. Restrict $x$ to an arbitrary affine complex
line with coordinate $\zeta$. Put $B=h_s(\zeta,0)$, $s=\re w$.
The vector $(1,-2h_\zeta/(h_s+i))$ is complex tangent
to the graph. The Levi form of $h-\im w$ on this vector is
\[
 h_{\zeta\bar\zeta}
 -2\re\left(\frac{h_{\zeta s}h_{\bar\zeta}}{h_s-i}\right)
 +h_{ss}|h_\zeta|^2/(1+h_s^2).
\]
It is nonnegative by pseudoconvexity, since the pullback is
by a holomorphic map. It vanishes at $s=0$. Its derivative
there with respect to $s$ is therefore zero. Since
$h_\zeta(\zeta,0)=0$, this gives
\[
  0=B_{\zeta\bar\zeta}-\frac{2B|B_\zeta|^2}{1+B^2}
                   =(1+B^2)(\arctan B)_{\zeta\bar\zeta}.
\]
The $w$ derivative of $h-\im w$ at $w=0$ is $(B+i)/2$,
whose argument is $\pi/2-\arctan B$. The pullback of $\rho$
differs from $h-\im w$ by a positive smooth factor. This
proves the asserted pluriharmonicity. Taking the exponential
of a holomorphic function with the prescribed imaginary
part gives $b$. With $A=|2\partial\rho(G)e|\,|b|$ the bound
$|E|\le2A$ follows.

The ratios of two such positive functions $A$ on an overlap are
locally constant. In fact $dG$ takes values in the Levi kernel
by differentiation of $\rho\circ G=0$ and pseudoconvexity.
Thus every antiholomorphic derivative of the row
$\partial\rho(G)$ annihilates the complex tangent space and
is a multiple of that row. The quotient of the two evaluations
on holomorphic vector functions is holomorphic, and real.
Consequently continuation of the local $A$ gives a multiplicative
character on $\pi_1(D)$ with values in $\R_{>0}$. It factors
through $\Gam$ since the target is abelian and torsion free.
Continuation thus gives a single $A$ on $X$ with the asserted
transformation law. In each chart one multiplies $E$ by a
positive constant to agree with this $A$.

\end{proof}

Fix $x_*\in X$ with $\pi x_*$ in the interior of $K_0$.
We normalize $A(x_*)=1$, multiplying the local fields $E$
by the same positive constant as $A$. We keep this
normalization throughout. Replacing $A$ by $cA$ would replace
the flow below by $T_{c\zeta}$ and its generator by $cV$.

\begin{lem}\label{group}
There is a holomorphic semigroup $T_\zeta$ on $X$ for
$\im\zeta\ge0$, extending holomorphically in time across the
real axis locally at every interior point. For real time the
maps are automorphisms of $X$. We have
\begin{equation}\label{deck}
  T_\zeta\gamma=\gamma T_{\chi(\gamma)\zeta},\qquad
  G\pi T_\zeta=G\pi,\qquad A T_\zeta=A .
\end{equation}
Its nonzero generator $V$ satisfies $V(\gamma x)=\chi(\gamma)V(x)$.
\end{lem}
\begin{proof}
For $\im\zeta\ge0$ define
\[
      S_\zeta(x)=\mathcal T_{\zeta E(x)}(\pi x).
\]
Since $\theta_{\pi x}^G E(x)=A(x)$, Lemma~\ref{jointtranslations}
makes this independent of the local choice. In particular
$S_\zeta$ is holomorphic, locally also across the real axis
in the time variable. Lift $S_{t\zeta}$, $0\le t\le1$, starting
with the identity on $X$. The resulting maps $T_\zeta$ have
the same holomorphy properties. The transformation law for
$A$ gives $S_\zeta\gamma=S_{\chi(\gamma)\zeta}$, so the first
equality of \eqref{deck} follows by uniqueness of the lift.
The second is a consequence of \eqref{eq:c2laws}.

Along a trajectory the covector $\theta_{\pi T_\zeta x}^G$
is constant. Thus the positive function $A(T_\zeta x)$ is
locally the evaluation of this fixed covector on a holomorphic
vector function of time. It is constant, giving the last
identity of \eqref{deck}. In computing $S_u(T_vx)$ we may
now replace $E(T_vx)$ by $E(x)$ since the covector has
the same value on both. Equation~\eqref{eq:c2laws} gives
$\pi T_u T_v=\pi T_{u+v}$, and the lifts agree by continuity
from $(u,v)=(0,0)$. In particular $T_{-t}=T_t^{-1}$ for
$t\in\R$.

Differentiation at zero gives, in the coordinates $\pi$,
\[
       V(x)=\mathcal W(\pi x)E(x)
           =\lim_j s_j(d\varphi_j|_{\pi x})^{-1}E(x).
\]
Where $\mathcal W(\pi x)\ne0$ this vector is nonzero by
\eqref{eq:c2tensor}. The transformation law for $V$ follows
by differentiation of \eqref{deck}.
\end{proof}

Let $Z=\{\pi x:x\in X,\ V(x)=0\}$. This is well defined
since a change of lift multiplies $V$ by a positive constant.

We shall use the following observation both on the covering
and on $D$ itself.

\begin{lem}\label{fixed}
Let $V$ be a nonzero holomorphic field on $X$ whose flow
$T_\zeta$ is defined for $\im\zeta\ge0$. At every interior
zero $a$ of $V$ we have $\operatorname{tr}dV_a\in i(0,+\infty)$.
\end{lem}
\begin{proof}
Every $T_\zeta$ fixes $a$. In projection coordinates its
differential at $a$ is $\exp(\zeta dV_a)$. These matrices
are uniformly bounded by Cauchy's estimate for $\pi T_\zeta$
on a fixed lifted ball about $a$. Considering all real times
shows that $dV_a$ is diagonalizable with purely imaginary
eigenvalues $i\beta_\nu$. Taking $\zeta=it$, $t>0$, gives
$\beta_\nu\ge0$. If all the weights vanished, we would have
$dV_a=0$. Let $P_k$ be the first nonzero homogeneous term of
$V$ at $a$. Then $k\ge2$ and the term of degree $k$ in the
real flow at $a$ is $tP_k$, by the flow equation. This
contradicts the uniform Cauchy bound for the derivatives of
order $k$ on the same ball.
\end{proof}

\section{Boundary regularity of the generator}\label{regularity}

The construction so far gives a field only in the interior.
We need its Taylor coefficients at a boundary zero. Moreover,
when we conjugate the approximating fields in Section~\ref{lie},
we shall need regularity of all the infinitesimal automorphisms
of $D$. Both assertions follow from the same argument.

In this section let $V$ denote any holomorphic field on $X$
with complete real flow $T_t$ and
$V(\gamma x)=\chi(\gamma)V(x)$, in the coordinates of $\pi$.
We include the case $X=D$ with trivial character. In this case
the argument applies to every smoothly bounded domain, without
a sign condition on the Levi form. We first recover the
tangency of $V$ in the sense of distributions, by differentiating
a change of variables formula in the interior. Reflection
then gives estimates for the normal components of all the
derivatives of $V$. We shall use complex integral curves to
estimate the remaining components.

For a flow on $D$ we shall use the pullback of square
integrable holomorphic forms of top degree, in particular
those with coefficients $1,z_1,\ldots,z_n$. On an infinite
covering these forms are no longer square integrable.
We therefore multiply them by a nonvanishing holomorphic
function $g$ which decreases rapidly on the translates of
each fixed chart. At the same time we need a positive
function $B$ which, like $A$, transforms by $\chi$, but
is smooth and strictly positive up to the boundary.

When $X=D$ we take $g=B=1$. For the covering of
Section~\ref{construction} we use holomorphic functions
with prescribed real periods. Choose smooth closed real
forms $\alpha_l$ on $\overline D$ representing the $b$
coordinate homomorphisms of $\Gam$, and let $v_l$ be real
primitives of $\pi^*\alpha_l$ on $X$. Since
$\alpha_l^{0,1}$ is $\bar\partial$-closed, smooth solvability
on smoothly bounded pseudoconvex domains
\cite{Ko}, \cite[Theorem~4]{BS} gives
$u_l\in C^\infty(\overline D)$ with
$\bar\partial u_l=\alpha_l^{0,1}$. Thus $F_l=v_l-u_l\circ\pi$
are holomorphic, smooth up to the boundary, and satisfy
$F_l(\gamma x)=F_l(x)+\gamma_l$. Write
\[
  \log\chi(\gamma)=\sum c_l\gamma_l,\qquad
  F=\sum c_l F_l,\qquad B=\exp(\re F),\qquad
  g=\exp\left(-\sum F_l^2\right).
\]
Then $B(\gamma x)=\chi(\gamma)B(x)$, and $dF$ descends to a
smooth form on $\overline D$. Fix a finite family of relatively
compact lifted charts whose projections cover $\overline D$,
with slightly larger charts available. On their translates
by $\gamma$, all derivatives of $g$ of any fixed order are
$O(\exp(-|\gamma|^2/2))$. Indeed the imaginary parts of the
$F_l$ are bounded, and only their real parts change under
the deck group.

\begin{lem}\label{weak}
In each lifted chart $V$ and $\diver V=\sum_j\partial_{z_j}V_j$
are locally square integrable up to the boundary.
For every smooth test function $h$ supported in such a chart,
possibly meeting the boundary,
\begin{equation}\label{flux}
 \int_D\sum_j\{\partial_{z_j}(hV_j)+
                   \partial_{\bar z_j}(h\overline{V_j})\}\,dV_{\rm Eucl}=0
\end{equation}
in the projected coordinates, with the branch on that chart.
\end{lem}
\begin{proof}
First we show that on the chosen lifts
\begin{equation}\label{polyV}
                         |V(x)|\le C\delta(x)^{-2}.
\end{equation}
For $x$ in a fixed compact subset of $X$, the function
$t\mapsto\pi T_t x$ extends holomorphically to a strip
$|\im t|<\epsilon$, with values in $D$. Indeed one first
flows for a short complex time near that compact set and
then for an arbitrary real time. Uniqueness gives agreement
on the overlaps. To carry the resulting estimates towards the
boundary, take the Fourier transform
\[
           H_\xi(x)=\int_\R e^{-t^2-it\xi}\pi T_t x\,dt .
\]
It is holomorphic in $x$ and bounded by a common constant $M$
on $X$ for all $\xi\in\R$. On the compact set, shifting the
contour by $-i\,\mathrm{sgn}(\xi)\epsilon/2$ gives instead
$|H_\xi|\le C e^{-\epsilon|\xi|/2}$. The Gaussian justifies
this change of contour and $M$ can be increased to absorb $C$.

Take interior tangent balls of a fixed small radius $R$, lifted
in the slightly larger charts. The concentric closed half-balls
lie in a fixed compact subset of $X$ for the selected lifts.
On each annulus between these spheres apply the subharmonic
maximum principle to $\log(|H_\xi|/M)$, with bounds
$-\epsilon|\xi|/2$ on the inner sphere and zero on the
outer one. The radial harmonic function equal to one and
zero on the respective spheres is bounded below by a positive
constant times the distance to the outer sphere. Evaluation
on the inward normal gives
$|H_\xi(x)|\le M e^{-c\delta(x)|\xi|}$. In particular we may
differentiate Fourier inversion for $e^{-t^2}\pi T_t x$ at
$t=0$. This gives \eqref{polyV} since
$\int_\R |\xi|e^{-c\delta|\xi|}\,d\xi=O(\delta^{-2})$.
On a translate by $\gamma$ the estimate acquires a factor
$\chi(\gamma)$. Each differentiation in space costs at most
one further inverse power of $\delta$ by Cauchy's estimate.

Identify forms of top degree with their coefficients in the
coordinates $\pi$. On $L^2(X,\pi^*dV_{\rm Eucl})$ the operators
\[
 U_t h=(h\circ T_t)\det_{\C} dT_t,\qquad t\in\R,
\]
are unitary by change of variables. They preserve the closed
holomorphic subspace in both directions and commute with its
orthogonal projection $P_X$. The formal derivative at zero is
\[
       \mathcal L h=\sum_j(V_j\partial_{z_j}h+
                 \overline{V_j}\partial_{\bar z_j}h)+h\diver V.
\]
For $f=g(P\circ\pi)$ with $P$ a holomorphic polynomial we
wish to prove
\[
           \frac{U_t f-f}{t}\ \longrightarrow\ \diver(fV)
                      \qquad\text{in }L^2(X).
\]
The bound $|V|=O(\delta^{-2})$ would justify differentiating
a function which vanishes to sufficiently high order at the
boundary. For $f$ itself we can exploit the commutation with
$P_X$.

We use the integration by parts of Bell and Ligocka
\cite{BL} on the lifted charts. Replace $f$ by
$f_k$ vanishing to order $k$ at the boundary with $P_X f_k=f$,
preserving the rapid decrease on translated charts. Start
with $f_0=f$. Choose a smooth cutoff $\theta$ equal to one
near the boundary and supported where the signed distance
is smooth. Given $f_k$, subtract from it
\[
 \sum_\nu\partial_{z_\nu}
 \left(\frac{\theta\rho^{k+1}\overline{\rho_{z_\nu}}}
 {(k+1)|\partial\rho|^2}\,\frac{f_k}{\rho^k}\right)
\]
to obtain $f_{k+1}$. Near the boundary the terms in which the
derivatives fall on $\rho^{k+1}$ add up to $f_k$. All other
terms vanish to order $k+1$ there. The factors inside the derivatives
belong to $W^{1,2}_0(X)$. Indeed first truncate using a lifted
smooth partition of unity, retaining finitely many translates,
then cut off in a shrinking boundary strip. The errors tend
to zero in $W^{1,2}$ by the Gaussian bound and the factor
$\rho^{k+1}$. Integration against the conjugate of any square
integrable holomorphic function therefore gives zero for the
subtracted expression.

Choose $k>4$. On the chosen lifts both
$df_k(V)$, with $V$ viewed as a real vector, and
$f_k\diver V$ are $O(\delta^{k-3})$. On translates the
additional factor is at most
$C\chi(\gamma)\exp(-|\gamma|^2/2)$. Thus $\mathcal L f_k\in L^2$.
The operators $U_t$ form a strongly continuous group, as is
seen first on compactly supported smooth functions and then
by unitarity. Hence
\[
        U_t f_k-f_k=\int_0^t U_s \mathcal L f_k\,ds
\]
holds pointwise by the group law and in $L^2$. Applying
$P_X$ and dividing by $t$ gives the desired convergence
with limit $P_X\mathcal L f_k$. Since interior evaluations
are continuous on the holomorphic subspace, the limit equals
the pointwise derivative $\diver(fV)$. In particular
\[
       g V_j=\diver(z_j g V)-z_j\diver(g V)\in L^2.
\]
We have the asserted local integrability since $g$ never
vanishes and $g\diver V=\diver(gV)-V(g)$.

Differentiate the inner product of $U_t(gP)$ and $U_t(gQ)$ at
zero. By unitarity the result is zero. Expanding the two
derivatives by the product rule gives the integral in
\eqref{flux} over $X$, with $h(x)=|g(x)|^2 P(\pi x)\overline{Q(\pi x)}$.
On pushing down, its vector coefficient, apart from $P\overline Q$,
is the single-valued field
\[
        \sum_{\pi y=x}|g(y)|^2 V(y)=b_0(x)V(\tilde x),\qquad
        b_0(x)=\sum_{\gamma\in\Gam}\chi(\gamma)|g(\gamma\tilde x)|^2
\]
in any chosen branch $\tilde x$ above $x$. The function $b_0$
is smooth and strictly positive on the closure of the chart by rapid
decrease and positivity of the character. The field and its real
divergence are locally $L^2$ up to the boundary. Polynomials in
$z,\bar z$ approximate smooth functions in $C^1(\overline D)$,
for instance by polynomial approximation with derivatives on a
box after smooth extension. Thus $P\overline Q$ in the integral
may be replaced by any smooth function. Taking $h/b_0$
supported in the chart gives \eqref{flux}.
\end{proof}

\begin{lem}\label{allsmooth}
Every holomorphic field $V$ as above is smooth up to the
boundary in the lifted charts and satisfies $d\rho(V)=0$
there. In particular every element of the real Lie algebra
of $\Aut(D)$ is smooth on $\overline D$, also when $D$ is
not pseudoconvex. For the generator of Lemma~\ref{group}
one also has $d\rho(iV)\le0$ on $\partial X$.
\end{lem}
\begin{proof}
For a flat boundary, weak tangency would give an ordinary
Schwarz reflection for the last component of $V$. For a
smooth boundary, we straighten the boundary in the last
complex variable to infinite order. This will give a smooth
scalar product of $V$ with a row agreeing on $\partial D$
with the complex conormal.

Write $|D^mV|$ for the maximum of the norms of the holomorphic
derivatives of order $m$ in fixed linear coordinates. The
estimate we need on the chosen lifts, for $|\alpha|=m\ge1$,
is
\begin{equation}\label{conormal}
 |\partial\rho\,\partial^\alpha V|
 \le C_m\left(1+\sum_{l<m}|D^l V|+\delta|D^m V|\right).
\end{equation}

Use a unitary coordinate system $(z,w)$ in which the graph is
$\im w=h(z,\re w)$ and the domain lies above it. Write $y$ for
the $2n-2$ real coordinates of $z$. Straighten the graph by
$w=\psi(y,s+i\tau)$ with
$\psi(y,s)=s+i h(z,s)$ and $\partial_{\bar u}\psi$ flat at
$\tau=0$, where $u=s+i\tau$. Such a smooth extension is given
by prescribing the Taylor coefficients
$(i\partial_s)^j\psi(y,s)/j!$ in $\tau$ and using Borel's
theorem. The real Jacobian in $(s,\tau)$ at zero is $1+h_s^2$,
and the positive side corresponds to $\tau>0$.
Extend the row $\partial\rho(z,\psi(y,s))$ in the same way
to a row $C(y,u)$. For $\tau>0$ put
\[
       H(y,u)=C(y,u)V(z,\psi(y,u)).
\]
Then $\partial_{\bar u}H$ is smooth and flat up to $\tau=0$,
by holomorphy in $w$ and the polynomial derivative bounds in
the proof of Lemma~\ref{weak}.

We first show that $V(z,\psi(y,u))$ has a trace in distributions
in $(y,s)$. Its $\partial_{\bar u}$ is smooth and flat as well.
After testing against a compactly supported smooth function in
$(y,s)$, its $\tau$ derivative is integrable down to zero, by
$\partial_\tau=i\partial_s-2i\partial_{\bar u}$, integration
by parts in $s$ and local $L^2$ integrability. This also proves
uniform distribution bounds for the slices, allowing smooth
multipliers depending on $\tau$. The trace of $\re H$ is zero.
Indeed apply the divergence theorem on $\tau>\epsilon$ with a
test function supported in the chart. The integral tends to
zero by \eqref{flux}. In the boundary integral the smooth normal
and surface density converge to those on the graph, and the
normal component is a nonvanishing real smooth factor times
$\re(\partial\rho\, V)$ there. The trace assertion follows.

Extend $H$ to $\tau<0$ as $-\overline{H(y,\bar u)}$. The traces
match, so $\partial_{\bar u}H$ is smooth across the edge in
distributions, with no term supported on the edge. We explain
why this implies joint smoothness here. Subtract a smooth
particular solution obtained by a cutoff and the Cauchy
transform in $u$. The remainder is holomorphic in $u$ as a
distribution in $y$, and is smooth for $\tau>0$. Multiply by
a compactly supported cutoff in $y$ and take the Fourier
transform in $y$. The resulting holomorphic functions of $u$
are bounded on each compact subdisc by $C(1+|\xi|)^M$ in the
Fourier variable $\xi$, by testing the distribution against a
translated radial mean kernel in $u$. On a closed subdisc of
the positive side they decrease faster than any power. Take
three concentric discs centred just above the edge, with the
smallest wholly above it and the intermediate one crossing it.
On the intermediate disc the three-circles theorem
bounds the transform by $C_N(1+|\xi|)^{(1-\theta)M-\theta N}$
for every $N$, with $\theta>0$ depending only on the radii.
This gives rapid decrease there, also for derivatives on
smaller discs by Cauchy's estimate. Fourier inversion proves
joint smoothness.
Return to the original coordinates and denote by $\widetilde C$
the row obtained from $C$. Then $\widetilde CV$ is smooth
up to the boundary and $\widetilde C-\partial\rho=O(\delta)$.
Differentiate the product $\widetilde CV$. Terms with at
least one derivative on $\widetilde C$ involve derivatives
of $V$ only through order $m-1$. Replacing $\widetilde C$
in the term of order $m$ by $\partial\rho$ gives precisely
the last error in \eqref{conormal}.

We turn to the tangential components. Suppose a derivative
of $V$ is large near the boundary. At a suitable point of
almost maximal growth we shall divide this derivative by
its norm and regard it as a new holomorphic vector field.
By \eqref{conormal} an integral curve of the new field will
stay in $D$ for a fixed complex time. A weight in the
maximum will force its speed to decrease too rapidly for
this to be possible.

Fix $m\ge1$. We claim that $\delta^2 |D^m V|/B$ is bounded.
If it is unbounded, for a large fixed $R>0$ put
\[
  M(t)=\max_{\delta(x)\ge t}
       \delta(x)^2 e^{R|x|^2}|D^m V(x)|/B(x).
\]
The ratio is independent of the lift. The polynomial growth
already proved gives $M(t)\le C_R t^{-P_m}$ with $P_m$
independent of $R$. Hence there are dyadic $t_j\downarrow0$
with $M(t_j/2)\le 2^{P_m+1}M(t_j)$, for otherwise iteration
contradicts this growth. Let $x_j$ be maximizing points,
$d_j'=\delta(x_j)$. Then $d_j'\to0$ and $M(t_j)\to\infty$.
Choose finitely many triples $U_0\Subset U_1\Subset U_2$
of coordinate neighbourhoods relative to $\overline D$,
with the $U_0$ covering the boundary. All choices of charts
and their lifts are independent of $R$. Pass to a subsequence
with $x_j$ in one $U_0$ and use a fixed lift of $U_2$.
We estimate the field on $U_1$ and integrate along normals
in $U_2$. In particular the distance from $\overline U_0$
to the relative complement of $U_1$ has a uniform positive
lower bound in this finite family.

For $d_j'/2\le\delta(x)\le 2d_j'$ in $U_1$ we have,
since $\delta(x)\ge t_j/2$ and $B$ is bounded on the lift,
\begin{align*}
 |D^m V(x)|&\le C M(t_j)e^{-R|x|^2}(d_j')^{-2},\\
 \sum_{l<m}|D^lV(x)|&\le C_R+
                 C M(t_j)e^{-R|x|^2}(d_j')^{-1}.
\end{align*}
For the latter bound integrate on the inward normal to a fixed
depth $b_R=b/(1+R)$ and use Taylor's formula with integral
remainder. Choose $b>0$ so that these segments stay in $U_2$
for large $j$. Along this segment the exponential weight
changes by at most a fixed factor, and
$\int_{\delta(x)}^{b_R} v^{-2}\,dv\le1/\delta(x)$.
The constant $C$ in both estimates is independent of $R$.

Choose $|\alpha|=m$ attaining the maximum at $x_j$.
To remove the linear part of $R|x|^2$ at $x_j$ by a
holomorphic factor, put
\[
 W_j(x)=
  \frac{\partial^\alpha V(x)}
       {|D^m V(x_j)|}
     \exp\big(2R\langle x-x_j,x_j\rangle\big)
\]
with the scalar product linear in the first variable. Since
\[
 -R|x|^2+R|x_j|^2+2R\re\langle x-x_j,x_j\rangle
           =-R|x-x_j|^2 ,
\]
the two preceding bounds and \eqref{conormal} give
\[
 |W_j(x)|\le C e^{-R|x-x_j|^2},\qquad
 |\partial\rho(x)W_j(x)|\le C d_j' e^{-R|x-x_j|^2}
\]
on the indicated band. Here $C$ is independent of $R$ and
of the chosen chart. Indeed, for each fixed $R$, $C_R+1$
can be absorbed in $M(t_j)e^{-R|x|^2}(d_j')^{-1}$ by
taking $j$ sufficiently large.

The complex solution of $u_j'=W_j(u_j)$, $u_j(0)=x_j$, now
exists on a disc of radius independent of $R,j$. Along any
radial segment the speed is bounded and the rate of change of
$\delta$ is bounded by $2Cd_j'$, so the solution stays within
the chart and the band for a fixed sufficiently small time.
One can apply these bounds on the maximal centred disc and
continue at every point of its circle by the local holomorphic
existence theorem. We have $|u_j'(0)|=1$. By Cauchy's estimate
on the speed, at a fixed small real $\epsilon>0$ both
$|u_j'(\epsilon)|\ge1/2$ and $|u_j(\epsilon)-x_j|\ge\epsilon/2$.
This contradicts $|u_j'(\epsilon)|\le C e^{-R\epsilon^2/4}$
for large $R$.

This proves the claim for every $m$. Starting with $m=k+4$
and integrating along normals gives bounded derivatives through
order $k+1$ for every $k$, since the successive bounds after
$d^{-2}$ are $O(d^{-1})$, $O(1+|\log d|)$ and $O(1)$.
Thus the field is smooth up to the boundary. The first
tangency statement follows from \eqref{flux}, and the sign
assertion for the field of Lemma~\ref{group} follows
from the local flow of $iV$ by continuity from the interior
for positive times.
\end{proof}

\section{Imaginary time and boundary zeros}\label{zero}

Return to the field $V$ of Lemma~\ref{group}. Suppose it has
no interior zero. The bounded holomorphic map
$\zeta\mapsto\pi T_\zeta a$ on the upper half-plane gives
\[
                        |V(T_{it}a)|\le C/t,\qquad t>0 .
\]
If $\chi=1$, every cluster point of $\pi T_{it}a$ as
$t\to\infty$ is a boundary zero of the descended field.
In general it is $V/B$ that descends and we have to allow
for the possibility that the trajectory visits sheets on
which $B$ tends to zero.

\begin{lem}\label{haszero}
Suppose $Z=\varnothing$. For each $a_0\in X$ we have
\begin{equation}\label{fastintegral}
             \limsup_{t\to\infty} t B(T_{it}a_0)=+\infty .
\end{equation}
In particular $V$ vanishes somewhere on $\partial X$.
\end{lem}
\begin{proof}
For trivial $\chi$ we have $B=1$. In general Lemma~\ref{allsmooth}
and the transformation laws give, uniformly in the sheets,
\begin{equation}\label{allscales}
              |D^k V|\le C_k B,\qquad k\ge0 .
\end{equation}
Once \eqref{fastintegral} is proved, $|V|/B$ tends to zero
along a sequence of imaginary times. The last assertion
follows by compactness of $\overline D$.

Assume to the contrary that
\begin{equation}\label{clockbound}
                         t B(T_{it}a_0)\le M,\qquad t>0.
\end{equation}
Rescaling time will give a nonconstant holomorphic map of a
half-plane into $\partial D$. The contradiction comes from
approximating a germ of this map by maps into $D$ defined
on discs of arbitrarily large radius. To control the error
of approximation we use a holomorphic function whose modulus
measures the change of scale.

Let $\tau_j\to+\infty$. For
$\zeta\in\HH=\{\im\zeta>0\}$ put
\[
  y_j(\zeta)=T_{\tau_j\zeta}a_0,\qquad
  f_j(\zeta)=\pi y_j(\zeta),\qquad
  q_j(\zeta)=\tau_j^{-1}\exp(-F(y_j(\zeta))).
\]
Since $f_j'=\tau_j V(y_j)$ and $dF$ is bounded, we have
\begin{equation}\label{lipq}
 |q_j|\,|f_j'|\le C,\quad |q_j'|\le C,\quad
 |q_j(\zeta)|\le C'(|\zeta|+\tau_j^{-1}),\quad
 |q_j'/q_j|\le C'/\im\zeta .
\end{equation}
Use Cauchy's estimate for $f_j$ in the last bound. Pass to
limits $f_j\to f_*$, $q_j\to q$ locally uniformly on $\HH$
and, for $q_j$, locally uniformly on its closure.
Our assumption gives
\[
             |q_j(iy)|\ge y/M,\qquad y>0 .
\]
Consequently $q$ is zero-free in $\HH$ by Hurwitz's theorem,
and $q(0)=0$.

We have $f_*'(i)\ne0$. In fact, on a small closed disc
about $i$, \eqref{allscales} gives
\[
       |f_j''|\le C|f_j'|/|q_j|\le C'|f_j'|
\]
for large $j$. If $f_*'(i)=0$, integration on segments
starting at $i$ and Gronwall's inequality would give
$f_*'=0$ there. Since $q_j'=-q_j\,dF(y_j)f_j'$ and $dF$
is bounded in the coordinates of $\pi$, $q$ would be
constant there, hence constant on $\HH$. This contradicts
$q(0)=0$ and $q(i)\ne0$.

For each $\zeta\in\HH$,
\[
 \frac{|V(y_j(\zeta))|}{A(y_j(\zeta))}
   =\frac{|f_j'(\zeta)|}{\tau_j A(a_0)}\longrightarrow0
\]
by invariance of $A$ along the trajectory. The left hand
side is the value at $f_j(\zeta)$ of a positive continuous
function on $D$ since $Z$ is empty. Hence
$f_*(\HH)\subset\partial D$.

To approximate $f_*$ near $i$, we first move far to the
right along the line $\im\zeta=1$, to a point where
$|q|$ is large. There the derivatives of the projected
trajectory are small. A Taylor polynomial, displaced
slightly inwards, will give a map of a large disc into
$D$. We shall then return by the real flow. The order of
the Taylor polynomial must compensate for the increase
of the error under this last translation.

There is a constant $c_1>0$ such that for every sufficiently
large $R$ we can find $r\in[R,2R]$ with
\begin{equation}\label{choice}
                         |q(r+i)|\ge c_1R .
\end{equation}
Otherwise there would be a sequence $R\to\infty$ along which
$\sup_{R\le r\le 2R}|q(r+i)|/R\to0$. By \eqref{lipq} and
$q(0)=0$ a subsequence of $q(R\zeta)/R$ converges locally
uniformly on the closed half-plane. The Lipschitz bound shows
that the limit vanishes on $[1,2]$. Reflection now contradicts
$|q(iR)|/R\ge1/M$.

Fix a desired radius $L>1$. The comparison of the two
trajectories below costs a factor $R^{C_2}$. The exponent
$C_2$ depends only on the uniform bounds for the field in
charts and the path integral estimated below. Thus we may
choose the integer $N>C_2+1$ first, then take $R$ large
and choose $r$ by \eqref{choice}, and finally choose $j$
sufficiently large depending on $R,r,L,N$. On
$|\zeta|\le L$ the quantity $|q_j(r+i+\zeta)|$ is at least
$c_1R/2$ wherever the argument belongs to $\HH$, provided $R$
is large enough depending on $L$. Repeated differentiation of
$f_j'=\tau_j V(y_j)$ and \eqref{allscales} give
\begin{equation}\label{jetsR}
 |f_j^{(k)}(r+i+\zeta)|\le C_k R^{-k},\quad
                      |\zeta|\le 1/2,\quad k\ge1.
\end{equation}
Indeed every differentiation adds one factor of $\tau_j$ and
one factor equal to a derivative of $V$ of some order, possibly
zero. Let $P_{j,R}(\zeta)$ be the Taylor polynomial through
degree $N$ at $\zeta=0$ of $f_j(r+i+\zeta)$. Its derivatives
of order $k\ge1$ on $|\zeta|\le L$ are bounded by
$C_{L,N}R^{-k}$. Hence the derivatives of order $N+1$ of
$\rho\circ P_{j,R}$ are $O_{L,N}(R^{-N-1})$. The Taylor
coefficients of this real function at zero through degree $N$
tend to zero as $j\to\infty$ for fixed $R$. They agree with
those of $\rho(f_j(r+i+\zeta))$ and $\rho\circ f_*=0$.
Taking $j=j(R)$ sufficiently large, tending to infinity, gives
\[
       \sup_{|\zeta|\le L}|\rho(P_{j,R}(\zeta))|
                     \le C_{L,N}R^{-N-1}.
\]
Translate this polynomial by $R^{-N}$ times the inward unit
normal at the point nearest to $P_{j,R}(0)$. Its entire image
has diameter $O_{L,N}(1/R)$, so the resulting map $h_R$ takes
$|\zeta|<L$ into $D$ for large $R$. By \eqref{jetsR},
\begin{equation}\label{smallerror}
 \sup_{|\zeta|\le1/2}|h_R(\zeta)-f_j(r+i+\zeta)|
                               \le C_{L,N} R^{-N}.
\end{equation}
Lift $h_R$ to the sheet of $y_j(r+i)$ in a small boundary
chart. Denote the lift by $\tilde h_R$. On the half disc the
two points compared in \eqref{smallerror} are in corresponding
lifts of the same chart, by continuity and \eqref{jetsR}.

We claim that the holomorphic maps
\[
       H_R(\zeta)=\pi T_{-\tau_jr}\tilde h_R(\zeta),
                       \qquad |\zeta|<L,
\]
satisfy $H_R(\zeta)-f_j(i+\zeta)\to0$ uniformly on
$|\zeta|\le1/2$. We choose a path in the
time plane on which the integral of $|q_j|^{-1}$ is
$O(1+\log R)$. The estimate holds on the imaginary
axis above height $1/2$ by \eqref{clockbound}, and transfers
to nearby vertical lines by \eqref{lipq}. To cross horizontally we go up to height
$R$, where the crossing has bounded hyperbolic length.
Fix $\zeta$ in
this smaller disc and join $\xi_0=r+i+\zeta$ to $i+\zeta$ by
the three segments with intermediate vertices
\[
          \re\xi_0+iR,\qquad \re\zeta+iR.
\]
At a point $\xi$ on the path compare the two points
\[
        y_j(\xi),\qquad
        T_{\tau_j(\xi-\xi_0)}\tilde h_R(\zeta).
\]
Both paths exist on all three segments. In particular on the
descending segment the total imaginary time from the initial
point of the second path is still nonnegative. They solve the
same differential equation with vector field $\tau_j V$ in the
complex parameter $\xi$.

For points $y,y'$ close in a common lifted chart we have
\[
    |V(y')-V(y)|\le C B(y)\,|\pi y'-\pi y|.
\]
This follows from \eqref{allscales}, boundedness of $d\log B$
and the existence of paths of length at most a fixed multiple
of the chord in a slightly larger chart. The radii and constants
are uniform by compactness downstairs. As long as the projected
difference is small, the paths remain in matching local sheets.
Indeed sufficiently close pairs downstairs admit a continuous
short joining path in a boundary chart, obtained for example
by straight segments in flattened coordinates. The sheet
specified by such paths is locally constant under continuation,
since on sufficiently small overlaps the short paths are
homotopic relative to their ends in a larger chart.

The integral needed to compare the two trajectories satisfies
\[
     \int \tau_j B(y_j(\xi))\,|d\xi|
       =\int \frac{|d\xi|}{|q_j(\xi)|}\le C'(1+\log R).
\]
On the first vertical segment use \eqref{choice} and the
Lipschitz bound up to height $c_2R$ with $c_2>0$ small.
On the rest of that segment and the horizontal segment,
$|q_j|$ remains comparable to $R$ by the last bound of
\eqref{lipq}, since the hyperbolic lengths there are bounded.
On the last segment, $|q_j(\xi)|$ is comparable to
$|q_j(i\im\xi)|$ by the same estimate, since $|\re\xi|\le1/2$
and $\im\xi\ge1/2$. Integrating $M/\im\xi$ along this
segment gives the required bound.

Gronwall's inequality and \eqref{smallerror} therefore bound
the difference by $C_{L,N}R^{C_2-N}$, with $C_2$ independent
of $L,N,R,j$. Taking $N>C_2+1$ makes the estimate valid along
the entire path by the first exit argument. This proves the
claim at its endpoint.

Consequently $H_R'(0)\to f_*'(i)$. Cauchy's estimate on the
disc of radius $L$ gives $|f_*'(i)|\le \sup_D|z|/L$ for every
$L>1$. This contradicts $f_*'(i)\ne0$.
\end{proof}

\section{The spectrum at a boundary zero}\label{spectrum}

The generator $w^2\partial_w$ of the half-plane flow in the
introduction has a double zero at the origin. We shall recover
this behaviour in the normal variable from a condition on
the trace alone. The argument has three steps. We show first
that vanishing of the trace at a boundary zero implies
nilpotence of the differential. We then choose a zero at
which the entire linear part vanishes and determine the
normal component of the quadratic part. Finally we use this
component to construct an orbit and to bound the order of
contact of every holomorphic curve through the fixed point.

For the applications in Sections~\ref{character}--\ref{lie},
we must allow the time parameter to change upon continuation
round a loop. As in Section~\ref{construction}, let $\pi:X\to D$
be a connected regular covering extending to $\overline D$,
with deck group $\Gam$. The reader may first take $X=D$.
The distinction between the two settings will matter chiefly
when we follow an orbit back to the fixed point.

\begin{thm}\label{nilthm}
Let $D\Subset\C^n$, $n\ge2$, be smoothly bounded and
pseudoconvex. Let $V$ be a nonzero holomorphic field on $X$,
smooth up to the boundary, with complete real flow and
$d\rho(iV)\le0$ on $\partial X$. Suppose its flow extends to a
holomorphic semigroup $T_\zeta$ for $\im\zeta>0$, holomorphic
also across the real axis locally at every interior point.
Assume that for a positive character $\chi$ of $\Gam$,
\[
 T_\zeta\gamma=\gamma T_{\chi(\gamma)\zeta},
       \qquad \gamma\in\Gam,\quad \im\zeta\ge0 .
\]
If at some boundary point $\tilde p$ one has
\[
                  V(\tilde p)=0,\qquad
                  \operatorname{tr}dV_{\tilde p}=0 ,
\]
then the covering has one sheet and every point of
$\partial D$ has finite D'Angelo one-type.
\end{thm}

The proof ends in Section~\ref{rest}. The arguments in the
present section use no pseudoconvexity. We shall need them
again in the proof of Theorem~\ref{mainc2}.

At any boundary zero use a fixed lift and unitary coordinates $(z,w)$ centred at
its projection $p$ in which the domain lies above
$\im w=g(z,\re w)$, $g(0)=0$, $dg(0)=0$. Write $e$ for
the last unit vector and $q_d=i d e$, $d>0$ small. The
boundary is invariant under the local real flow by
completeness and smoothness. The Cauchy--Riemann equations hold to every order
at the boundary. Thus the Taylor polynomials of $V$ there
are holomorphic.

In this chart we write $N=dV_p$, suppressing the lift.
The last row of $N$ is zero. Indeed linearized real tangency
makes the last component of $N(z,w)$ a real multiple of
$w$. The nonnegative function $d(\im w-g)(iV)$ on the
graph vanishes at zero and hence has zero derivative in
the real $w$ direction there. This eliminates the multiple.
Changing the lift multiplies $N$ by a positive constant.

An eigenvalue with positive real part would produce
exponential growth of the differential. We need to see this
growth for times of order $\log(1/d)$, since the elementary
Cauchy bound for the differential at depth $d$ is of order
$1/d$. The same observation will be useful in
Section~\ref{quadratic} when the linear term vanishes.
Accordingly we consider the following two rescalings, the
first in space alone and the second also in time. Write
$x=(z,w)$ and let $U_d(x)$ be one of the fields
\[
 d^{-1}a V(dx),\quad a=1,-1,i,\qquad
 d^{-2}a V(dx),\quad a=1,-1 .
\]
In the second case assume $N=0$ and that the homogeneous
quadratic part of $V$ is $(wA_0z+b_1w^2,0)$. Write $U_0$ for
the limiting field, respectively $aNx$ and
$(awA_0z+ab_1w^2,0)$.

\begin{lem}\label{logtimes}
In the first case $aN$ has no eigenvalue of positive real part.
In the second case, for every $w_0$ with $\im w_0>0$ the matrix
$aw_0 A_0$ has no eigenvalue of positive real part.
\end{lem}
\begin{proof}
We first choose an approximate trajectory which stays in the
chart throughout the logarithmic time interval. To estimate
the effect of its error at a given time, we apply the flow
for the remaining time. Cauchy's estimate then gives a bound
independent of the length of the interval.

Fix $w_0$ in the upper half-plane. In both cases the limiting
equation has a solution $X_0(t)=(Z_0(t),w_0)$ polynomial in
$t$. In the first case choose an initial vector in the generalized
nullspace of $aN$ with last coordinate $w_0$. This is possible
since the other generalized eigenspaces have last coordinate
zero. In the second case solve
$Z_0'=aw_0 A_0 Z_0+ab_1w_0^2$. The equation $u'-Mu=P(t)$
with $M$ constant and $P$ polynomial always has a polynomial
solution. On the invertible part use the finite expansion in
derivatives of $P$, and on the nilpotent part use variation
of constants.

Put $L=\log(1/d)$, fix $C>0$ and let $0\le t\le CL$.
Denote by $U_1$ the coefficient of $d$ in the Taylor expansion
of $U_d$ at $d=0$. Choose a polynomial solution of
\[
             X_1'=DU_0(X_0)X_1+U_1(X_0).
\]
In the second case we integrate the last equation first.
The remaining system has constant matrix $aw_0A_0$. With
$Y=X_0+dX_1$ we have, for some $k$,
\[
 Y'-U_d(Y)=O(d^2(1+L)^k),\qquad \delta(dY(t))\asymp d .
\]
Indeed the last coordinate of $Y$ is $w_0+o(1)$ and its norm
is bounded by a fixed power of $1+L$. The depth estimate
follows from the quadratic bound for the graph.

For any differentiable path $y(s)$ in $X$, $0\le s\le t$,
and $\im\lambda\ge0$, invariance of the field under its
flow gives
\begin{equation}\label{compareflow}
 \frac{d}{ds}\pi T_{\lambda(t-s)}y(s)
 =D(\pi T_{\lambda(t-s)})_{y(s)}
       \big(y'(s)-\lambda V(y(s))\big).
\end{equation}
Take $y(s)=dY(s)$ in the chosen lift and set $\lambda=a$
in the first case, $\lambda=a/d$ in the second. Then
$y'-\lambda V(y)=d(Y'-U_d(Y))$ in these coordinates. On a lifted ball
of radius comparable to $d$ about $y(s)$ the projection of the time map is bounded
independently of $s$ and $t$. Its differential at the centre
is therefore $O(1/d)$. Integration gives
\[
 \big|\pi T_{\lambda t}y(0)-\pi y(t)\big|
          =O(d^2(1+L)^{k+1})=o(d).
\]
The trajectory stays in the chosen chart by continuity.
In scaled coordinates the true solution $x_d(t)$ differs
from $X_0(t)$ by $O(d(1+L)^{k'})$ for some $k'$.

In the second case the last column of $DU_0(X_0(t))$ may
grow with $t$. Put $S=I$ in the first case and
$S(z,w)=(L^{-m}z,w)$ in the second, where $m>\deg Z_0+1$
and $m\ge2$. Uniformly for $0\le t\le CL$ we have
\[
 S DU_d(x_d(t)) S^{-1}=M+o(1),\qquad
 M=aN\quad\text{or}\quad M=\operatorname{diag}(aw_0A_0,0).
\]
Indeed the upper right block in the second case is
$O(L^{-m}(1+|Z_0|))+o(1)$ and the conjugated
Taylor error is $O(d(1+L)^{k''})$ for some $k''$.

We can now estimate the differential along this solution.
Suppose the largest real part $\sigma$ among the eigenvalues
of $M$ is positive. Split the space into the generalized
eigenspaces $E$ at real part $\sigma$ and the remaining space
$F$. In a fixed Jordan basis, rescaled to make its off-diagonal
entries small, there is $0<\eta<\sigma/4$ such that the
Hermitian part on $E$ is at least $\sigma-\eta$ and on $F$
at most $\sigma-3\eta$. The variational equation in the
changed norm has coefficient $M+o(1)$. For a solution $(u,v)$
starting at $(u_0,0)$, $|u_0|=1$, the cone $|v|\le|u|$
is invariant. Indeed on its boundary the derivative of
$|u|^2-|v|^2$ is strictly positive for small $d$, and inside
the cone $(|u|)'\ge(\sigma/2)|u|$. This also covers $F=0$.
Consequently the norm of the original differential at time
$CL$ is at least $cL^{-m}d^{-C\sigma/2}$, taking $m=0$ in
the first case.

The scalar dilation cancels upon differentiation. Thus we
have estimated the derivative of $\pi T_{aCL}$ or
$\pi T_{aCL/d}$ at a point of depth comparable
to $d$. These maps are holomorphic and bounded by a common
constant on a lifted ball of radius $c'd$ about the point.
Their derivatives are $O(1/d)$, a contradiction on taking
$C>4/\sigma$.
\end{proof}

\begin{cor}\label{weights}
At any boundary zero $\operatorname{spec}N\subset i[0,+\infty)$.
The set $\mathcal N$ of projections of zeros with nilpotent
$N$ is compact, possibly empty.
\end{cor}
\begin{proof}
The two signs of real time force the real parts to vanish.
Taking $a=i$ in Lemma~\ref{logtimes} then excludes negative
imaginary parts. Thus $N$ is nilpotent precisely when
$\operatorname{tr}N=0$. This is a closed condition in every
lifted chart and is independent of the lift.
\end{proof}

Our choice of a zero rests on a simple observation about
nilpotent matrices. Every derivative of the flow at such a
zero depends polynomially on time. On a disc in the boundary
the corresponding coefficients are bounded for all real
times. Hence the flow fixes the disc pointwise.

\begin{lem}\label{nildisc}
An analytic disc in the boundary through $p\in\mathcal N$
lies locally in $\mathcal N$. In particular, if $p$ maximizes
the Euclidean norm on $\mathcal N$, no nonconstant boundary
disc passes through $p$.
\end{lem}
\begin{proof}
Let $\psi$ be such a disc, with $\psi(0)=p$.
Restrict it to a fixed small radius
on which $\psi+i d e$ takes values in $D$ for small $d>0$,
and use lifts into the chosen chart. For each fixed real $t$
the germ $\pi T_t\psi$ at zero is defined by the smooth local
flow at the fixed point. Its domain may depend on $t$.
Nevertheless its Taylor coefficients are bounded independently
of $t$, order by order. Indeed apply Cauchy's estimates on the
fixed disc to $\pi T_t(\psi+i d e)$ before passing to the limit
in its derivatives at zero as $d\to0$, keeping $t$ fixed.

On the other hand, the jets of the flow at $p$ are polynomials
in $t$.
The linear part is $\exp(tN)$, and variation of constants
gives the assertion successively at each higher order.
Thus the coefficients are constant in $t$. Differentiating at
zero shows that every Taylor coefficient of $V\circ\psi$
vanishes. This function is holomorphic, by inward translation,
and hence vanishes identically near zero. The same translation
gives holomorphicity of $(\operatorname{tr}dV)\circ\psi$.
It has purely imaginary values there by Corollary~\ref{weights}
and is zero at the centre. This proves the first assertion.
The second follows by strict plurisubharmonicity of $|x|^2$.
\end{proof}

\section{The linear term at a nilpotent zero}\label{linearpart}

The absence of a boundary disc through $p$ bounds the
differential of a time map on every small tangential disc
whose centre returns near $p$. The largest discs we shall
use have radius comparable to $d^{1/4}$ at depth $d$ and
are tangent to the Levi kernel. To compare their radii
with the growth of the linear flow, we choose coordinates
in this kernel according to the successive images of $N$.

\begin{lem}\label{shear}
Suppose $p\in\mathcal N$ and no analytic disc in $\partial D$
passes through $p$. Then
\[
                     N(z,w)=(bw,0)
\]
where $b$ belongs to the Levi kernel at $p$.
\end{lem}
\begin{proof}
Write $N(z,w)=(Az+bw,0)$ and $s=\re w$. We first show
that the image of $N$ lies in the Levi kernel. Make a fixed
invertible complex linear change of tangential coordinates
which diagonalizes the Levi form and normalizes its positive
eigenvalues to one. Write $z=(Z,Y)$ in this splitting, with
$Y$ the coordinates in the Levi kernel. The Hermitian part of
the quadratic graph is now $L(z,z)=|Z|^2$, where $L$ is
linear in its first argument. The remaining quadratic terms
are the imaginary part of a holomorphic quadratic polynomial
evaluated at $(z,s)$. Remove them by a quadratic change of $w$.
The initial linear change fixes $e$ and conjugates $N$.
We keep the same notation for its blocks in these coordinates.
Write $r=\im w-g(z,s)$ and $\lambda=dr(iV)$ on the graph.
We have $dr(V)=0$ and $\lambda\ge0$. At degree two the
mixed terms in the first identity say $\re L(Az,z)=0$.
Polarization gives $A(\ker L)\subset\ker L$ and the induced
map on the quotient is skew Hermitian. It is also nilpotent,
so $\operatorname{im}A\subset\ker L$. The remaining terms give
\[
 V_w^{(2)}=2iw L(z,b)+c w^2,\quad c\in\R,\qquad
 \lambda^{(2)}=cs^2-4s\im L(z,b).
\]
Here a subscript on $V$ denotes a component. For each $z$ the
quadratic part of $\lambda$ must be nonnegative for $s$ of
either sign near zero. Hence $\im L(z,b)=0$ for every $z$,
which gives $b\in\ker L$.

To estimate the time for which this linear approximation
is useful, we also need the cubic terms of the graph.
We may arrange that every monomial of $g_3$, the cubic part
of the graph, contains at least two factors from $Z,\bar Z,s$.
Indeed all $Y_j\bar Y_k$ derivatives of $g_3$ vanish. To see this,
evaluate the Levi form on the complex tangential lift of a fixed
$Y$ vector. The normal correction is $O(|(z,s)|^2)$ and
the linear term of a nonnegative function vanishing at zero
is zero. Polarize in the $Y$ vector. The terms of degree three
in $Y$ alone and the terms $sY_jY_k,Z_lY_jY_k$ and their
conjugates can now be removed by a cubic change of $w$.
Remove $\bar Z_lY_jY_k$ and its conjugate by a quadratic
change of $Z_l$. With $X=(Z,w)$ this gives
\begin{equation}\label{weakcomp}
 V_X=O(|X|^2+|X||Y|+|Y|^3).
\end{equation}
In fact the quadratic part of $V_w$ is $cw^2$. The coefficient
of $\bar Z_lY_jY_k$ in the cubic tangency identity at $s=0$
then forces $V_{Z_l}^{(2)}(0,Y,0)=0$. Indeed the derivative
of $g_3$ along $N(z,0)$ still contains at least two factors
from $Z,\bar Z,s$, since the image of $N$ lies in the $Y$
space. The cubic normal component evaluated at $w=0$ contributes
only pure terms and their conjugates.

In these coordinates put $q_d=(0,i d)$. For $Z=s=0$ the
graphing function is $O(|Y|^4)$. Hence the domain admits
discs about $q_d$ of radius $c_1d^{1/4}$ in each unit $Y$
direction and $c_1\sqrt d$ in each unit $Z$ direction.
For real times $t_d$ with $\pi T_{t_d}q_d\to p$ we have
\begin{equation}\label{vary}
 d^{1/4}\|D(\pi T_{t_d})_{q_d}|_Y\|=o(1),\qquad
 d^{1/2}\|D(\pi T_{t_d})_{q_d}|_Z\|=o(1).
\end{equation}
Indeed after composition and rescaling every normal limit of
the discs is constant by tautness and the hypothesis on $p$.
This argument also works in the changed coordinates because
the target coordinate changes and their first derivatives are
bounded on a fixed neighbourhood of the limiting centre.

It remains to show that $N$ vanishes on the complex tangent
space. If $Y=0$ this follows from $\operatorname{im}N\subset Y$.
Otherwise let $m\ge1$ be least with $N^mY=0$. Choose subspaces
$Y_i$ so that
\[
             N^{i-1}Y=Y_i\oplus N^iY,\qquad 1\le i\le m .
\]
We use the same letters for the corresponding coordinates
and denote the projections by $P_i$. Each application of
$N$ moves a vector at least one step further in this
decomposition. Thus, for time of order $T$, we give the
$i$th block the scale $dT^i$. Choose $T$ so that the last
scale is $\sqrt d$, that is, put
\[
 T=d^{-1/(2m)},\qquad
 D_d(X,Y_1,\ldots,Y_m)=(dX,dT Y_1,\ldots,dT^mY_m).
\]
A fixed ball about $D_d^{-1}q_d$ is carried into $D$ for
small $d$ by the graph estimates above. On this ball the
fields $T D_d^{-1}V(D_d\,\cdot)$ are uniformly bounded.
Indeed \eqref{weakcomp} bounds the $X$ components by
$O(dT^{m+1}+d^2T^{3m+1})$. In the other components the
linear terms are bounded by the choice of subspaces and
the nonlinear terms are $O(dT^{2m})$. The bounds hold with
derivatives on a smaller ball. In particular the scaled flow
of the centre stays in the ball for a small fixed time
$\epsilon>0$, so that $\pi T_{\epsilon T}q_d\to p$.

Suppose $m\ge2$. Since $T^m=d^{-1/2}$, both bounds for the
$X$ components tend to zero.
In block $i$ a quadratic term in $Y_j,Y_l$ has factor
$dT^{1+j+l-i}$, which tends to zero unless $i=1$ and
$j=l=m$. Terms of higher degree tend to zero. Thus the
scaled equations converge with their derivatives to
\[
 \begin{split}
 X'&=0,\qquad Y_1'=P_1NX+Q(Y_m,Y_m),\\
 Y_i'&=P_iNY_{i-1},\qquad 2\le i\le m ,
 \end{split}
\]
where $Q$ is the corresponding quadratic coefficient.
Choose $u\in Y_1$ with $N^{m-1}u\ne0$. At time $\epsilon$
the last component of the variation with initial value $u$
is, in the limiting system,
\[
 \frac{\epsilon^{m-1}}{(m-1)!}N^{m-1}u+O(\epsilon^m).
\]
Indeed the first block of the variation is $u+O(t)$ and
we integrate the other equations successively. Terms
skipping a block do not contribute to $N^{m-1}u$.
For small fixed $\epsilon$ this component is nonzero.
By convergence of the differentials, undoing the dilation
gives a lower bound $c_\epsilon T^{m-1}\ge c_\epsilon d^{-1/4}$
for the norm of the differential on $Y$. This contradicts
\eqref{vary}.

Thus $m=1$ and $NY=0$. The block from $Z$ to $Y$ in the
differential of the scaled flow at the centre is
$\epsilon N|_Z+O(\epsilon^2)+o_d(1)$, since $dV_{q_d}=N+O(d)$.
If $NZ\ne0$, undoing the dilation would give a lower bound
$c_\epsilon T=c_\epsilon d^{-1/2}$ on $Z$, again contradicting
\eqref{vary}. This proves the lemma.
\end{proof}

\section{Elimination of the normal column}\label{corank}

It remains to exclude $dV_p e=(b,0)$ with $b\ne0$. This
case calls for a different argument. A disc in the normal
direction has radius only of order $d$, so the preceding
estimates for tangential discs no longer apply. We shall
show instead that $b$ would be tangent to an analytic disc
in the boundary through $p$.

\begin{lem}\label{oneweak}
Under the hypotheses of Lemma~\ref{shear} we have $N=0$.
\end{lem}
\begin{proof}
Suppose $N(z,w)=(bw,0)$ with $b\ne0$. We first look for
a formal curve in the boundary on which $V$ vanishes and
whose tangent vector at every point is the normal derivative
of $V$. In dimension two the equation for the leading terms
of the graph gives most of this assertion at once. In higher
dimensions one must follow a particular curve among the
many curves tangent to the Levi kernel.

There is a second difficulty even in dimension two. An
identity between Taylor series at a smooth boundary point
does not provide a holomorphic curve. In the last part of
the proof we use the differential equation for our particular
curve to prove that the formal identities hold on an actual
disc.

\smallskip
\noindent\textit{Coordinates.}
Write $s=\re w$ and use the graph $\im w=g(z,\bar z,s)$.
It will be convenient to separate the restriction of the
graph to $s=0$ from its first variation in $s$. We choose
coordinates in which, as formal series,
\begin{equation}\label{arcnormal}
 g(z,0,s)=0,\qquad
 r=g(\cdot,\cdot,0),\qquad h=g_s(\cdot,\cdot,0)=O(|z|^3).
\end{equation}
Only the change of the last coordinate need be formal.
Indeed at each degree a change of $w$ by a homogeneous
holomorphic polynomial in $(z,w)$ removes the terms involving
only $z,s$ or only $\bar z,s$, since at that degree it adds
the imaginary part of the polynomial at $(z,s)$.
Do this first through degree three, using the tangential
coordinates of Lemma~\ref{shear} in which the quadratic part
is $|Z|^2$. The Hermitian quadratic part of $h$ vanishes on
the Levi kernel, by the vanishing of the $Y_j\bar Y_k$
derivatives of the cubic term proved there. It can therefore
be written as $2\re\langle Mz,Z\rangle$ for a linear map $M$.
Putting $Z_{\rm new}=Z+wMz$ removes it, since
\[
 |Z_{\rm new}|^2=|Z|^2+2s\re\langle Mz,Z\rangle
                         +O(|(z,s)|^4)
\]
on the graph. Retain this holomorphic chart for use at the end
of the proof and complete the formal normalization of
$g(z,0,s)$ by changes of $w$ alone.
All changes after the initial linear normalization in
Lemma~\ref{shear} have identity differential at zero.
Whenever a finite number of jets is needed, the formal
change may be replaced by a polynomial truncation of
sufficiently high degree.

Write $V'$ for the tangential components of the field and
$V_w$ for the last component. We distinguish the tangential
field $A$ at $w=0$ from its first variation $B$ in the normal
variable. Thus
\[
 V'=A(z)+wB(z)+O(w^2),\qquad
 V_w=w c(z)+O(w^2),\qquad B(0)=b .
\]
Indeed complexify tangency and put $\bar z=0$, $s=0$.
By \eqref{arcnormal} and $V(0)=0$ this gives $V_w(z,0)=0$.
In particular $A=O(|z|^2)$ and $c(0)=0$. Write $A,B$ also
for the associated derivations in $z$ and $\bar A,\bar B$
for their conjugates in $\bar z$. At a zero of $V$ on $w=0$ the tangential component of
$dV\,e$ is precisely $B$. Thus the candidate for the
tangential part of our curve is the formal solution of
$\gamma'=B(\gamma)$, $\gamma(0)=0$. To prove that
$(\gamma,0)$ has the desired properties, it will suffice to
show that $r$, $A$ and $c$ vanish on $\gamma$.

In this proof we write $\rho_+=\im w-g$, positive inside. The function
$\Lambda=d\rho_+(iV)$ on the graph is nonnegative. By real
tangency $2\partial\rho_+\,V$ is purely imaginary, so that
\[
 \Lambda(z,\bar z,s)
     =(1-i g_s)V_w-2i g_z V',\qquad w=s+i g.
\]
Put $\lambda=\Lambda(\cdot,\cdot,0)$ and
$\lambda_1=\Lambda_s(\cdot,\cdot,0)$. Substituting $w=ir$
at $s=0$ and using $w_s=1+ih$ there when differentiating
gives
\begin{align}
 \lambda&=-2iAr+i(1-ih)r c+2r Br+O(r^2), \label{arclam}\\
 \lambda_1&=(1+h^2)c-2i(1+ih)Br-2iAh+O(r), \label{arclamone}\\
 \lambda_1(z,0)&=c(z). \label{arcpure}
\end{align}
Here the error terms denote formal multiples of the indicated
series. In the last identity we used $r(z,0)=h(z,0)=0$.
By \eqref{arcpure} we can recover the holomorphic
coefficient $c$ from the real function
$\lambda_1$ by discarding all terms involving $\bar z$.
On every actual graph $|\lambda_1|^2\le C\lambda$ near zero
by nonnegativity and a bound on the second derivative in $s$.
Consequently along every formal holomorphic arc the order of
$\lambda_1$ is at least half the order of $\lambda$. Indeed
a failure of this inequality would already be detected by
finite jets. Use polynomial truncations of the coordinates
and arc retaining those jets and restrict to a ray on which
the leading part of $\lambda_1$ does not vanish. This gives
a contradiction for that fixed truncation. We shall use
signs of leading terms of smooth functions in this sense
throughout.

\smallskip
\noindent\textit{The first obstruction in dimension two.}
Suppose first that $z$ is a single variable. We give the
calculation in the form needed also in Section~\ref{sec:half}. In this calculation $B(0)$ may be
zero, and we require only $h=O(|z|^2)$ and the absence of
pure terms in $g$. If $r$ has a nonzero leading term $P$ of
degree $m$, give
$z,w$ weights $1,m$. The leading graph is $\im w=P(z,\bar z)$
and $P$ has no pure terms. We claim that every term of the
field has weight at least $m$, after subtracting the weight of
the differentiated coordinate. Otherwise let $l<m$ be the
smallest weight. The corresponding field components are
\[
             a z^{l+1}+b'w,\qquad wD(z),
\]
where $b'=0$ for $l<m-1$ and $b'=b$ otherwise, and $l\ge1$
by the first jet. On $w=s+iP$ the expression
\[
              wD(z)-2iP_z(a z^{l+1}+b'w)
\]
is real and nonnegative. This follows by taking the terms of
weight $m+l$ in the identity for $\Lambda$, or by dilating
$z,w$ by $t,t^m$ respectively and dividing by $t^{m+l}$.
For each $z$ this expression is affine in $s$ and nonnegative
for every $s\in\R$, so the coefficient of $s$ vanishes.
Hence $D=2i b'P_z$.
This is impossible if $b'\ne0$ since $P_z$ is not holomorphic.
Otherwise $D=0$, so $a\ne0$ and $a z^{l+1} P_z$ has zero
real part. This is impossible. Indeed the largest exponents
of $z$ and $\bar z$ in the real polynomial $P$ coincide.
Multiplication of $P_z$ by $z^{l+1}$ increases the first
of these exponents by $l$ and leaves the second unchanged,
since $P$ has no pure terms.

Consequently, if $r$ has finite order $m$, then
\begin{equation}\label{c2weight}
           B(0)=0,\qquad A=O(z^{m+1}),\qquad c=O(z^m).
\end{equation}
In the present proof $B(0)=b\ne0$, so $r$ vanishes to every
order in dimension two. We shall deduce the vanishing of
$A$ from an estimate for the restriction of the real flow
to translates of arcs of high contact. We give the estimate in arbitrary
dimension.

\smallskip
\noindent\textit{Real trajectories and orders on arcs.}
Translate a sufficiently long truncation of an arc of
contact at least $L$ to depth $d$. The resulting disc
lies in the domain for parameter values
of modulus less than $c d^{1/L}$. On this disc the projected
real flow is bounded for all time. On a smaller disc of
radius comparable to $d$ we shall approximate the flow by a
polynomial in a rescaled time variable. Its degree will be
independent of $d$. Thus a bound on a real interval will
control the derivatives at zero.

All arcs $\gamma$ below are formal holomorphic arcs in
$\C^{n-1}$ through zero, including the zero arc. For mixed
series $f$ in $z,\bar z$ write $\nu_\gamma(f)$ for the total
order in $\zeta,\bar\zeta$ after substitution of
$\gamma(\zeta),\overline{\gamma(\zeta)}$, with order infinity
for zero. Call $\alpha\in[0,1]$ admissible if
\begin{equation}\label{arcadm}
 \nu_\gamma(A^k z_j)\ge k\alpha L,\qquad k\ge1,\quad 1\le j<n,
\end{equation}
whenever $L$ is a positive integer and $\nu_\gamma(r)\ge L$.
These exponents form a closed interval with left endpoint
zero. We shall prove that $1/2$ is admissible and, in the
case of several tangential variables, increase this exponent
to one.

Here is a sufficient condition for admissibility. Write
$x=(z,w)$ and regard $g$ as a mixed series in $x,\bar x$
by putting $s=\re w$. Suppose an order function $\omega$ on
such series satisfies
\[
 \sigma\operatorname{ord} f\le\omega(f)\le\operatorname{ord} f,
 \qquad \omega(w)=1,\qquad \omega(g)\ge1
\]
for some $\sigma>0$, and that for some $0<\mu\le1$,
\[
 \min\{\omega(Vf),\omega(\bar V f)\}\ge\omega(f)+\mu
\]
for every $f$. Here $V$ acts on the holomorphic variables
and $\bar V$ on their conjugates. We claim that $\mu$ is
admissible. By closedness it suffices to prove this for
every rational $\theta$ with $0<\theta<\mu$.

To approximate the trajectory starting at $dY$ at time
$d^{-\theta}\tau$, consider the formal series
\begin{equation}\label{arcseries}
 X(\tau,Y,d)=\sum_{k\ge0}\frac{\tau^k d^{-k\theta}}{k!}
                               (V^k x)(dY).
\end{equation}
The $k$th summand has order at least
$\sigma+k(\mu-\theta)$ in $d$. Thus, for $q\theta\in\mathbb N$,
$X$ is a series in $d^{1/q}$ with polynomial coefficients
in $\tau,Y$. The derivation rule gives
$\partial_\tau X=d^{-\theta}V(X)$. More generally, in a
mixed series $f(X,\overline X)$ the coefficient of
$\tau^p\bar\tau^l$ is
\[
 \frac{d^{-(p+l)\theta}}{p!\,l!}
                   (V^p\bar V^l f)(dY,\overline{dY}).
\]
Indeed the two derivations commute, and the order estimates
make these substitutions finite at each order in $d$.
For $f=w,g$ the terms with $p+l>0$ have order at least
$1+(p+l)(\mu-\theta)$. Since $g$ has no constant or linear
terms, $g(dY)=O(d^2)$. We obtain
\begin{equation}\label{arcinside}
 X_w=dY_w+o(d),\qquad g(X',\overline{X'},\re X_w)=o(d).
\end{equation}

Fix $k,j,L,\gamma$ as in \eqref{arcadm} and an integer
$0\le\ell<k\theta L$. Choose an integer $M>\ell+2$ and
truncate \eqref{arcseries} through an order greater than
$M+\theta+1$ in $d$. Denote the resulting polynomial by $X_0$.
Work on the real interval $|\tau|\le1$ with $Y$ in a fixed
closed ball about $ie$ so small that $\im Y_w>1/2$. Here
$X_0=O(d^\sigma)$ uniformly. Choose an integer $h_0$ with
\[
 h_0>L+\ell+k+2,\qquad h_0\sigma>M+\theta+2,
\]
and actual holomorphic coordinates agreeing with the formal
ones through degree $h_0+2$. Write $\Psi$ for the inverse
coordinate map into the chosen lift. The graph and the field
have the prescribed jets through degree $h_0$. By Taylor's
formula for the graph, \eqref{arcinside} places $X_0$ in the
domain, with $\delta(\pi\Psi(X_0))\asymp d$. We may therefore
apply Taylor's formula to the field at these points. We have
\[
 X_0(0,Y,d)=dY,\qquad
 \partial_\tau X_0-d^{-\theta}V(X_0)=O(d^M).
\]
Indeed truncation preserves the formal equation through
order $M$, and the Taylor remainder of the field before
rescaling is $O(d^{(h_0+1)\sigma})$.

For $s$ between $0$ and $\tau$, apply the real flow to
$\Psi(X_0(s,Y,d))$ for the remaining time. Writing
$X_0(s)=X_0(s,Y,d)$, we get as in \eqref{compareflow}
\[
 \frac{d}{ds}\pi T_{d^{-\theta}(\tau-s)}\Psi(X_0(s))
 =D(\pi T_{d^{-\theta}(\tau-s)}\circ\Psi)_{X_0(s)}
       \big(\partial_s X_0(s)-d^{-\theta}V(X_0(s))\big).
\]
The differential on the right is $O(d^{-1})$ by Cauchy's
estimate on a ball of radius comparable to $d$, since all
the projected maps take values in $D$. Integration gives
\[
 \big|\pi T_{d^{-\theta}\tau}\Psi(dY)
                -\pi\Psi(X_0(\tau,Y,d))\big|\le C d^{M-1}.
\]
Only the approximate trajectory needs to remain in the chart.

Choose a polynomial $P$ in the affine coordinates agreeing
with the $j$th chart coordinate at $p$ through degree $h_0$.
Then $P(\pi\Psi(X_0))=X_{0,j}+O(d^M)$. Retain the terms of
$\gamma$ through degree $h_0$, keeping the same notation,
and put $Y=(\gamma(\zeta)/d,i)$. For $|\zeta|\le c_1 d$
this lies in our fixed ball. By the last comparison and
Cauchy's inequality, the polynomial in $\tau$
\[
 B_d(\tau)=[\zeta^\ell]X_{0,j}(\tau,Y,d)
\]
differs by $O(d^{M-1-\ell})$ from the coefficient of
$\zeta^\ell$ in
\[
             P\big(\pi T_{d^{-\theta}\tau}
                            \Psi(\gamma(\zeta),id)\big).
\]
The latter function of $\zeta$ is holomorphic and uniformly
bounded on $|\zeta|<c_2 d^{1/L}$ for real $\tau$. Indeed
the actual graph at $s=0$ along the truncated arc has height
$O(|\zeta|^L)$, so the entire initial disc lies in the domain
for sufficiently small $c_2$. Hence
$\sup_{[-1,1]}|B_d|\le C d^{-\ell/L}$. The degree of $B_d$
is bounded independently of $d$, so the same bound holds
for $|B_d^{(k)}(0)|$ up to a constant. It follows that
\[
         d^{k\theta}B_d^{(k)}(0)=O(d^{k\theta-\ell/L})\to0 .
\]
On the other hand, the limit is
$[\zeta^\ell]((A^kz_j)\circ\gamma)$. Indeed in
\eqref{arcseries} differentiation and multiplication by
$d^{k\theta}$ select $(V^k z_j)(dY)$. Substituting
$\gamma(\zeta)/d$ for the tangential variables of $Y$ costs
at most $\ell$ powers of $d$ in this coefficient, since
$\gamma(0)=0$. Thus the discarded terms contribute $o(1)$.
The constant term in $d$ is obtained by restricting to $w=0$,
which takes $V$ to $A$ since $V_w(z,0)=0$ formally.
This proves the claim.

For the first application give $z,\bar z$ weight $1/2$
and $w,\bar w$ weight one. The graph has weight at least
one. Since $A=O(|z|^2)$ and $c(0)=0$, the components of
$V'$ have weight at least one and $V_w$ has weight at least
$3/2$. Each derivation therefore increases the order by at
least $1/2$. This proves that $1/2$ is admissible. This
argument uses no Levi inequality.

\smallskip
\noindent\textit{Conclusion of the formal argument in dimension two.}
We saw above that $r=0$ formally when $n=2$. Hence
\eqref{arcadm}, with $\alpha=1/2$ and $\gamma(\zeta)=\zeta$,
applies for arbitrarily large $L$. Taking $k=1$ gives $A=0$.
Now $\lambda=0$ by \eqref{arclam}, so $\lambda_1=0$ by
nonnegativity and $c=0$ by \eqref{arcpure}. Thus all three
series $r,A,c$ vanish on the formal integral curve of $B$.
For $n=2$ one may now proceed directly to the return to
holomorphic coordinates just before \eqref{arcformal}.

\smallskip
\noindent\textit{The case of several tangential variables.}
For $n>2$ the series $r$ may have nonzero terms involving
coordinates transverse to $b$. We shall prove that
$(B^p\bar B^q r)(0)=0$ for every $p,q$. For this it suffices
to control how much contact is lost in each differentiation
by $B$ or $\bar B$. We shall show that an admissible exponent
$\alpha<1$ bounds this loss by $1-\alpha$ in units of the
prescribed contact. The same estimate will let us increase
the time exponent and hence bring the loss arbitrarily
close to zero.

To keep the substitutions of formal series finite at each
order we restrict the arcs by a lower bound on their
multiplicity. Fix an admissible $\alpha\in[1/2,1)$ and
choose $0<\delta_0<(1-\alpha)/20$. Define
\[
 v(f)=\inf\left\{\frac{\nu_\gamma(f)}{L}\ \bigg|\
 \nu_\gamma(r)\ge L,\quad \operatorname{ord}\gamma\ge\delta_0 L,
       \quad L\in\mathbb N,\ L\ge1\right\}.
\]
It satisfies $v(fg)\ge v(f)+v(g)$ and
$v(f+g)\ge\min(v(f),v(g))$. Also
\begin{equation}\label{arcbase}
 \delta_0\operatorname{ord} f\le v(f)\le\tfrac12\operatorname{ord} f,
 \qquad v(\partial_{z_j}f)\ge v(f)-1 .
\end{equation}
For the upper bound a generic linear arc with $L=2$ detects
the lowest nonzero homogeneous part of $f$. For the derivative,
substitute $\gamma(\zeta)+\zeta^L y$ with arbitrary $y$.
The new arc satisfies the same two order conditions and the
coefficient of $y_j$ in the transformed series is
$\zeta^L(\partial_{z_j}f)\circ\gamma$.
By \eqref{arcadm} and the product rule, for all $p,q\ge0$
and every mixed series $f$,
\begin{equation}\label{arcrude}
             v(A^p\bar A^q f)\ge(p+q)\alpha .
\end{equation}
In fact each surviving monomial of
$(A^p\bar A^q f)\circ\gamma$ has exponent of $\zeta$ at least
$p\alpha L$ and exponent of $\bar\zeta$ at least $q\alpha L$.
For a monomial of $f$ distribute the $p$ differentiations
among the holomorphic factors and the $q$ conjugate
differentiations among the antiholomorphic ones. Apply
\eqref{arcadm} to the individual coordinates. This passes
to formal series since $A(0)=0$.

The estimate \eqref{arcrude} alone does not distinguish an
arc of high contact from an arbitrary arc when $f=r$. In
particular, applying it with $p=1$, $q=0$ would lose the
initial order $L$. We shall show that this contact
is retained, at the cost of decreasing $\alpha$ by $\delta_0$.
For $0\le a\le\alpha-\delta_0$ consider the assertions
\begin{equation}\label{arccontinuation}
  v(A^p\bar A^q r)\ge1+(p+q)a\quad(p,q\ge0),\qquad
  v(\lambda)\ge1+a .
\end{equation}
Suppose for a moment that \eqref{arccontinuation} holds for
a given $a$. The formal flow of $A$ then preserves our
class of arcs even after a change in the time variable by
a negative power of $\zeta$. This will imply, for every
mixed series $f$,
\begin{equation}\label{arcA}
                      v(Af)\ge v(f)+a .
\end{equation}
In fact if $0\le a'\le a$ is rational, consider the arcs
\[
        \exp(t\zeta^{-a'L}A)\gamma(\zeta),\qquad t\in\C,
\]
where the exponential acts on the coordinate functions
before substitution. We may assume $a'L$ integral, by replacing
$\zeta$ by a power and multiplying $L$ by that same integer,
which leaves all the order quotients unchanged.
For the $k$th term in $t$, $k\ge1$, the order is at least
$k(\alpha-a')L\ge k\delta_0 L$. Thus the new arc has order
at least $\delta_0 L$ and each coefficient in $\zeta$ is a
polynomial in $t$. For a mixed series $f$ evaluated on the
new arc, the coefficient of $t^p\bar t^q$ is
\[
  \frac{\zeta^{-pa'L}\bar\zeta^{-qa'L}}{p!q!}
                  (A^p\bar A^q f)\circ\gamma .
\]
This follows from the derivation rule, first on monomials and
then order by order. The separate bounds on the two exponents
in the proof of \eqref{arcrude} show that neither exponent
becomes negative. For $f=r$, \eqref{arccontinuation} gives
a total order at least $(1+(p+q)(a-a'))L$. Hence the new
arcs still satisfy the contact condition. Apply
the definition of $v$ to an arbitrary $f$ on these arcs.
Since $t$ is arbitrary and each coefficient in the arc
parameter is a polynomial in $t,\bar t$, the bound holds
separately for every $p,q$. Taking $p=1$, $q=0$ gives
\eqref{arcA} on letting $a'$ tend to $a$.
The conjugate estimate holds as well.

By \eqref{arcpure} and the order estimate for $\lambda_1$,
\[
   v(c)\ge v(\lambda_1)\ge(1+a)/2 .
\]
Indeed the pure holomorphic coefficients after composition
with an arc are the coefficients of $c$ on that arc.
Since $v(Ah)\ge a+3\delta_0$ by \eqref{arcA}, it follows from
\eqref{arclamone} that
\begin{equation}\label{arcBr}
                 v(Br)\ge a+3\delta_0 .
\end{equation}
Here $(1+a)/2\ge a+3\delta_0$. The estimate for $Br$ controls
the first derivative of the contact. To pass to all higher
derivatives we shall use the flow of $B$ with a positive
power of $\zeta$ in the time variable. We claim that
\begin{equation}\label{arcB}
             v(Bf)\ge v(f)-(1-a-3\delta_0) .
\end{equation}
To determine the required power of $\zeta$, take the smallest
$\beta\ge\delta_0$ such that
\[
           v(B^p\bar B^q r)\ge 1-(p+q)\beta,\qquad p,q\ge0.
\]
The value $1$ is possible, and only finitely many inequalities
with $p+q<1/\delta_0$ matter. Using the arcs
$\exp(t\zeta^{\beta'L} B)\gamma(\zeta)$ for rational
$\beta'\ge\beta$ as in the proof of \eqref{arcA}, we have
$v(Bf)\ge v(f)-\beta$ and its conjugate. Although $B(0)\ne0$,
the $k$th term in the exponential has a factor
$\zeta^{k\beta'L}$, so the series is locally finite in order.
The defining inequalities for $\beta$ give order at least
$L$ for $r$ on these arcs. Consequently for $p+q\ge1$ we
have by \eqref{arcBr} and its conjugate
\[
            v(B^p\bar B^q r)\ge a+3\delta_0-(p+q-1)\beta .
\]
If $\beta>1-a-3\delta_0$, the lower bound here exceeds
$1-(p+q)\beta$ by $\beta-(1-a-3\delta_0)>0$. As $\beta>\delta_0$
we could decrease $\beta$ slightly in all the finitely many
relevant inequalities, contradicting minimality. This proves
\eqref{arcB}.

\smallskip
\noindent\textit{Continuation of \eqref{arccontinuation}.}
We now prove \eqref{arccontinuation}. The first possible
term of order less than $L$ after a change of time has two
properties. It is
plurisubharmonic by the Levi inequality, and its derivative
in the time variable is restricted by inwardness. Together
these properties force the term to vanish. We give first
the argument at a positive increment of $a$ and indicate
afterwards how the same calculation starts the induction.

Suppose that \eqref{arccontinuation} holds at $a$ and
take $0<a'-a<\delta_0^2/4$, with $a'\le\alpha-\delta_0$.
For each of the arcs in the definition of $v$ form the series
\[
        F=\exp(t u^{-a'L}A)\gamma(u\xi),\qquad
                  u>0,\quad (\xi,t)\in\C^2 .
\]
We use powers of the real parameter $u$, allowing real
exponents. Only finitely many terms occur below each fixed
order by \eqref{arcrude}, and the coefficients are holomorphic
polynomials in $\xi,t$. Both $F$ and its derivatives in these
variables have order at least $\delta_0 L$ in $u$.
For every such arc and $L$ we have
\begin{equation}\label{arcadvance}
 \operatorname{ord}_u r(F)\ge(1-\delta_0)L,\qquad
 \operatorname{ord}_u c(F),\quad\operatorname{ord}_u (Br)(F)
                                  \ \ge (a'+\delta_0)L .
\end{equation}
Indeed for any of the three series $f$ the term with
$t^p\bar t^q$ in $f(F)$ has order at least
$(p+q)(\alpha-a')L$. For $p+q\ge 2/\delta_0$ this suffices.
For the remaining terms use \eqref{arcA} and its conjugate
to get order at least $(v(f)-(p+q)(a'-a))L$.
Here $(p+q)(a'-a)<\delta_0/2$, so $v(r)\ge1$,
\eqref{arcBr} and $v(c)\ge a+3\delta_0$ give \eqref{arcadvance}.

Suppose the first nonzero term of $r(F)$ is $u^{ML}P(\xi,t)$
with $M<1$. Then $P$ is plurisubharmonic on $\C^2$.
To justify this on an actual graph, fix the arc and $L$.
Truncate $F$ past order $ML$ in $u$ and choose the coordinate
jets sufficiently high to retain the graph expansion through
that order after substitution. This is possible since every
coordinate of $F$ has order at least $\delta_0 L$. These
expansions hold with two derivatives on compact subsets in
$(\xi,t)$ by Taylor's formula. We continue to write $F$ for
the truncation and $r$ for the actual graph at $s=0$.

At the boundary point $(F,i r(F))$ lift a derivative of $F$
in any fixed complex direction of $(\xi,t)$ to a complex
tangent vector. Its normal component is $O(u^{ML})$, since
$r_z(F)$ applied to that derivative is the corresponding
derivative of $r(F)$ and $(g-\im w)_w$ is bounded away
from zero. The first $n-1$ components are $O(u^{\delta_0 L})$.
In the Levi form of $g-\im w$ the mixed contributions are
$O(u^{(M+\delta_0)L})$ and the normal square is $O(u^{2ML})$.
The remaining term is the complex Hessian of $r(F)$ on the
given direction. Divide by $u^{ML}$ and let $u$ decrease
to zero. Pseudoconvexity proves the assertion.

Return to the formal series, for which
$\partial_t r(F)=u^{-a'L}(Ar)(F)$. Since $M\ge1-\delta_0>a'$,
equations \eqref{arclam} and \eqref{arcadvance} give
\[
              \lambda(F)=-2i u^{(M+a')L}\partial_t P
                                    +o(u^{(M+a')L}).
\]
To read the sign here use truncations past order $(M+a')L$
as above. Thus $-2i\partial_t P$ is real and nonnegative. For fixed
$\xi$ the real polynomial $P$ is independent of $\re t$
and is convex and monotone in $\im t$ on the whole line.
Its derivative is a nondecreasing polynomial of one sign
on the whole line and must be constant. Thus $P$ is affine
in $\im t$. As $P_{t\bar t}=0$, positivity of its complex
Hessian gives $P_{t\bar\xi}=0$. The real slope in $\im t$
is therefore constant in $\xi$. It is zero at $\xi=0$,
since $F(0,t)=0$. But $P(\xi,0)=0$ by the original contact
condition and $M<1$. This contradicts $P\ne0$.

We have proved $\operatorname{ord}_u r(F)\ge L$.
Taking the individual coefficients of $t^p\bar t^q$ proves
the first inequalities in \eqref{arccontinuation} at $a'$.
Indeed, if
$\sum c_{ij}\zeta^i\bar\zeta^j=(A^p\bar A^q r)\circ\gamma$,
the coefficient of $t^p\bar t^q$ in $r(F)$ is
\[
  \frac1{p!q!}\sum c_{ij}u^{i+j-(p+q)a'L}\xi^i\bar\xi^j .
\]
The extra variable $\xi$ separates terms of equal total
degree, so no cancellation of distinct mixed terms is possible. In particular $v(Ar)\ge1+a'$, and at $t=0$
the last two bounds of \eqref{arcadvance} give
$v(c),v(Br)\ge a'+\delta_0$. Now \eqref{arclam} gives
$v(\lambda)\ge1+a'$.
To start at $a'=0$, use precisely the same argument with
$F=\exp(tA)\gamma(u\xi)$. In place of \eqref{arcadvance}
we have orders at least $2\delta_0 L$ for $r(F)$ and
$\delta_0 L$ for $c(F),(Br)(F)$ by their ordinary orders.
These suffice since any first order $ML$ is then positive.
This proves \eqref{arccontinuation} at zero. The assertions
are closed in $a$ and persist on decreasing $a$, so the
continuation proves them up to $a=\alpha-\delta_0$.

\smallskip
\noindent\textit{Improvement of the time exponent.}
We return to the field $V$. A differentiation by $A$
increases $v$ by at least $\alpha-\delta_0$. A differentiation
by $B$ may decrease $v$, but in $V$ it is accompanied by a
factor $w$. Giving $w$ weight one, we can increase the
weight of the tangential variables slightly so that \emph{both}
terms increase the new order by more than $\alpha$.

Take $a=\alpha-\delta_0$, $K=1+3\delta_0$ and extend the order
estimate to all variables by putting
\[
  \omega\left(\sum_{i,j\ge0}w^i\bar w^j f_{ij}(z,\bar z)\right)
           =\inf_{i,j}\{i+j+K v(f_{ij})\}.
\]
It has the same sum and product inequalities as $v$, and
$\omega(f)\le\operatorname{ord} f$ by \eqref{arcbase}.
We use $V$ and $\bar V$ as derivations on formal series.
By \eqref{arcA}, \eqref{arcB} and \eqref{arcbase},
\begin{equation}\label{arcgain}
     \omega(Vf)\ge\omega(f)+a_1,\qquad
     \omega(\bar V f)\ge\omega(f)+a_1
\end{equation}
for some $a_1>\alpha$. Indeed the gains for the terms
$A,wB,O(w^2)\partial_z$ are at least
\[
        K(\alpha-\delta_0),\qquad
        1-K(1-\alpha-2\delta_0),\qquad 2-K
\]
respectively. Their differences from $\alpha$ are
\[
 (3\alpha-1)\delta_0-3\delta_0^2,\qquad
 (3\alpha-1)\delta_0+6\delta_0^2,\qquad 1-\alpha-3\delta_0 ,
\]
all strictly positive since $\alpha\ge1/2$ and
$0<\delta_0<(1-\alpha)/20$. The normal terms give at least
$\min(K(1+a)/2,1)>\alpha$ by the estimate for $c$. Take
$a_1$ to be the minimum of these four bounds on the gains.

The sufficient condition for \eqref{arcadm} now applies with
$\mu=a_1$. Indeed \eqref{arcbase} gives the lower bound
$\omega(f)\ge\min(1,K\delta_0)\operatorname{ord} f$.
Also $\omega(w)=1$ and $\omega(g)>1$, since $v(r)\ge1$,
$K>1$ and $h(0)=0$. By \eqref{arcgain} the exponent
$a_1>\alpha$ is admissible. Since the closed interval of
admissible exponents contains $1/2$, its right endpoint must
therefore be one.

\smallskip
\noindent\textit{A formal curve in the boundary.}
For each $p,q\ge0$ the proof of \eqref{arcB} gives
\[
       v(B^p\bar B^q r)\ge1-(p+q)(1-\alpha-2\delta_0)
\]
for $1/2\le\alpha<1$ and the corresponding $\delta_0$.
Letting $\alpha$ approach one, we can make the right hand
side positive for each fixed $p,q$. Applying this to the
zero arc gives $(B^p\bar B^q r)(0)=0$. Thus the formal
holomorphic curve $\gamma_*(\zeta)=\exp(\zeta B)(0)$ satisfies
$r\circ\gamma_*=0$. By \eqref{arcadm}, $A\circ\gamma_*=0$
since we may take $L$ arbitrarily large. Also
$c\circ\gamma_*=0$. Indeed on this arc $\lambda=0$ by
\eqref{arclam}, so $\lambda_1=0$ there, and we take its
pure holomorphic part as in \eqref{arcpure}. It follows that
on the curve $(\gamma_*,0)$ the field vanishes and
\[
                   dV\,e=(B,0)
\]
is the tangent vector of the curve.

We can now treat all dimensions together. In dimension
two use the curve obtained just after \eqref{arcadm}, for
which the same formula for $dV\,e$ follows from $c=0$.
Return to the holomorphic chart retained after
\eqref{arcnormal}. Only its last coordinate differs from
the formal coordinates. Denote the field again by $V$, and
put $H=\partial_w V$ in this chart.
Let $\Phi$ take this chart to the formal coordinates and
write $d\Phi_x e=u(x)e$, with $u(0)\ne0$. Let
$y=\Phi^{-1}(\gamma_*,0)$, where in dimension two we use
the same parametrization $\gamma_*'=B(\gamma_*)$,
$\gamma_*(0)=0$. Since $V$ vanishes on the curve, the
second derivative of $\Phi$ makes no contribution when we
differentiate the transformed field there. It follows that
\[
 d\Phi_y\,H(y)=u(y)\,(\gamma_*',0),\qquad
                  y'=u(y)^{-1}H(y).
\]
Choose $\sigma(0)=0$, $\sigma'=u(y)^{-1}$. Then
$\widehat x=y\circ\sigma^{-1}$ satisfies
\begin{equation}\label{arcformal}
          \widehat x'=H(\widehat x),\qquad V(\widehat x)=0,\qquad \rho_+(\widehat x)=0,
                 \qquad \widehat x(0)=0 ,
\end{equation}
where $\rho_+$ denotes a smooth defining function in the retained
chart, again positive inside. In particular $H(0)\ne0$.

\smallskip
\noindent\textit{An actual boundary disc.}
If $V$ extended holomorphically past the boundary, the
equation $\widehat x'=H(\widehat x)$ would give a convergent
curve. Even then its infinite order of contact with the
smooth boundary would not by itself put it in the boundary.
We shall use the sign of the normal component of $iV$ to
deal with both difficulties. First we solve the equation on
each radius separately. The error in the Cauchy--Riemann
equation and the displacement from the boundary will both
be flat at zero. To show that they vanish identically, we
first estimate the normal component of $H$.

Extend $V$ smoothly across the boundary and keep
$H=\partial_w V$ for the extension. All antiholomorphic
derivatives of $V$ and $H$ vanish to infinite order at the
boundary. We claim that
\begin{equation}\label{arcgradient}
         |\partial\rho_+(x)H(x)|^2\le C\big(|V(x)|+\rho_+(x)^2\big)
\end{equation}
on both sides near zero. Put $L_0=\partial\rho_+\, V$.
At a boundary point $y$, $L_0$ is purely imaginary and
$-2\im L_0=d\rho_+(iV)\ge0$. Every unit tangential derivative
of $L_0$ on the boundary is thus bounded by $C|L_0|^{1/2}$,
using bounded second derivatives. Choose a complex number
$\sigma$ of modulus one for which $\sigma e$ is real tangent
at $y$. Differentiation in this direction gives
\[
 |\partial\rho_+(y)H(y)|^2
             \le C\big(|L_0(y)|+|V(y)|^2\big).
\]
Here the derivative falling on $V$ is $\sigma H(y)$.
For a nearby $x$ take $y=x+it e$ on the boundary, with
$|t|\le C|\rho_+(x)|$, using the graph. By Taylor expansion
and $\bar\partial V(x)=O(|\rho_+(x)|^2)$,
\[
 |L_0(y)|\le C\big(|V(x)|+|\rho_+(x)|\,|\partial\rho_+(x)H(x)|
                                      +\rho_+(x)^2\big).
\]
The changes of $\partial\rho_+\,H$ and $V$ from $x$ to $y$
are $O(|\rho_+(x)|)$. Absorbing the mixed term gives
\eqref{arcgradient}.

For small $\zeta$ define $x(\zeta)$ by solving along radii
\[
       \frac{d}{dt}x(t\zeta)=\zeta H(x(t\zeta)),\qquad
                  x(0)=0,\qquad 0\le t\le1 .
\]
This is a smooth function by uniqueness and smooth dependence.
Its Taylor series is $\widehat x$, since the radial equation
determines each homogeneous term from the preceding terms
and \eqref{arcformal} solves it formally. Write
\[
       R=\rho_+(x(\zeta)),\qquad U=V(x(\zeta)),\qquad
                       E=x_{\bar\zeta}.
\]
These three functions are flat at zero by \eqref{arcformal}.
The equations for them are particularly simple because
$\bar\partial V$ and $\bar\partial H$ vanish to second order
in the distance to the boundary. With
$D_0=\zeta\partial_\zeta+\bar\zeta\partial_{\bar\zeta}$,
differentiation of $D_0x=\zeta H(x)$ gives
\[
 |(D_0+1)E|\le C|\zeta|(|E|+R^2),\qquad
             |\partial_{\bar\zeta}U|\le C(|E|+R^2).
\]
It follows by integration along radii and Gronwall's inequality
that
\begin{equation}\label{arcerror}
 |E(t e^{i\theta})|\le C t^{-1}
                  \int_0^t s\,R(s e^{i\theta})^2\,ds .
\end{equation}
Since $x_\zeta=H(x)-(\bar\zeta/\zeta)E$, \eqref{arcgradient}
also gives
\begin{equation}\label{arcreal}
                 |\nabla R|^2\le C(|U|+R^2+|E|^2).
\end{equation}

We finish by estimating $U$ on a fixed small disc.
Since $\partial_{\bar\zeta}$ annihilates $\zeta^{-2m}$
away from zero, we can estimate $U/\zeta^{2m}$ directly
by the Cauchy transform and the boundary values. Fix a small
$r_0>0$. For each integer $m\ge1$ put
\[
       M_m=\sup_{0<|\zeta|\le r_0}
                      \frac{|R(\zeta)|}{|\zeta|^m}<\infty .
\]
By \eqref{arcerror},
\[
           |E(\zeta)|\le \frac{C M_m^2}{2m+2}|\zeta|^{2m+1}.
\]
The function $W=U/\zeta^{2m}$ extends smoothly by zero.
The bound for $\partial_{\bar\zeta}U$ now gives
$|\partial_{\bar\zeta}W|\le C M_m^2$. Subtract from $W$
the Cauchy transform of $\partial_{\bar\zeta}W$ on the disc.
Its supremum is at most $Cr_0 M_m^2$, by integration of
$|\zeta-\xi|^{-1}$. The difference is holomorphic in the
disc and continuous on its closure. The maximum principle
therefore gives
\[
       \|W\|_\infty\le r_0^{-2m}\|U\|_\infty+Cr_0 M_m^2.
\]
Using $|E|^2\le\|E\|_\infty |E|$ in \eqref{arcreal}, we get
\[
       |\nabla R(\zeta)|
              \le C_{r_0}|\zeta|^m(r_0^{-m}+M_m),
\]
where $C_{r_0}$ is independent of $m$. Integration on each
radius from zero gives
\[
         M_m\le\frac{C_{r_0}r_0}{m+1}(r_0^{-m}+M_m).
\]
For large $m$ the last term can be absorbed on the left.
At each $|\zeta|<r_0$ we obtain $R(\zeta)=0$ on letting
$m$ tend to infinity. Now \eqref{arcerror} gives $E=0$.
Thus $x$ is a holomorphic boundary disc through $p$ with
$x'(0)=H(0)\ne0$, contrary to the hypothesis.
\end{proof}

\section{The quadratic term}\label{quadratic}

Under the hypothesis of Theorem~\ref{nilthm} the compact
set $\mathcal N$ is nonempty by Corollary~\ref{weights}.
Take a point $p$ maximizing $|x|$ on $\mathcal N$. No
boundary disc passes through $p$ by Lemma~\ref{nildisc}.
Lemmas~\ref{shear} and \ref{oneweak} give $dV_p=0$.
Return to unitary coordinates as at the beginning of
Section~\ref{spectrum}, with origin $p$.

We need the coefficient of $w^2$ in the last component
of $V$ to be nonzero. To see first that the quadratic
term is divisible by $w$, we compare the second derivatives
of the flow at two scales. The isotropic scale $d$ detects the
quadratic part of the field, whereas a disc of radius $\sqrt d$
in a tangential direction has an image shrinking to the fixed
point. If its normal component
vanished, Lemma~\ref{logtimes} would put the tangential
part in triangular form. A small real time map would then
be so close to the identity on suitable polydiscs that
boundedness of all its iterates would force it to be the
identity.

\begin{lem}\label{jets}
After rescaling real time by a positive constant the time-one
map $f$ of the group on $X$ has the following Taylor expansion
in the chosen chart at the zero,
\begin{equation}\label{special}
      f(z,w)=(z,w)+(wAz+b_0w^2,w^2)+O(|(z,w)|^3),
\end{equation}
where $A$ is a complex $(n-1)$ by $(n-1)$ matrix.
\end{lem}
\begin{proof}
Write $P_2$ for the quadratic term of $V$. On a small ball
about $ie$ the scaled fields $d^{-2}V(dx)$ converge together
with their derivatives to $P_2(x)$. For every sufficiently
small real $\epsilon$ their time-$\epsilon$ maps converge
there in $C^2$ on a smaller ball to the time-$\epsilon$ map
$F_\epsilon$ of $P_2$. In particular $\pi T_{\epsilon/d}q_d\to p$.
For each fixed small $z$ the bounded discs
\[
        \zeta\longmapsto\pi T_{\epsilon/d}(\sqrt d\,\zeta z,id)
\]
therefore converge to $p$, by tautness and the absence of a
boundary disc through $p$. Their second derivatives at zero
are the second derivatives of the scaled time maps at $ie$
in direction $(z,0)$, since the factors $d$ cancel. Hence
$D^2F_\epsilon(ie)[(z,0),(z,0)]=0$ for every such $\epsilon$.
Differentiate at $\epsilon=0$ to obtain $P_2(z,0)=0$.
Tangency at degree two says the last component of $P_2(z,s)$
is real for real $s$. Thus
\[
            P_2(z,w)=(wA_0z+b_1w^2,c_0 w^2),\quad c_0\in\R .
\]
In fact $c_0\ge0$ by inwardness along the real $w$ direction.

Suppose $c_0=0$. By the second case of Lemma~\ref{logtimes},
$\re(w_0\lambda)=0$ for every eigenvalue $\lambda$ of $A_0$
and every $w_0$ in the upper half-plane. Thus $A_0$ is
nilpotent. Choose unitary tangential coordinates in which
it is strictly upper triangular. Choose a small real time
with time map $f$ for which $\pi f\ne\pi$, possible since
the field is nontrivial. Its quadratic term is that time
times $P_2$. Fix
\[
     2/3<\alpha_1<\cdots<\alpha_{n-1}<1,\qquad
     |z_j|<d^{\alpha_j},\qquad |w-id|<d/4 .
\]
The polydisc lies in $D$. In every component the difference
$f-\mathrm{id}$ is at most $C d^{1+\epsilon}$ times the
corresponding radius for some fixed $\epsilon>0$. Indeed
$w z_k$ in component $j$ has $k>j$, the term $w^2$ occurs
only in tangential components, and $3\alpha_1>2$ controls
the remainders. We can thus take $\epsilon$ smaller than
$3\alpha_1-2$, every $1-\alpha_j$ and every difference
$\alpha_k-\alpha_j$ with $k>j$.

The following uniqueness argument uses the two-sided
sequence of iterates. We remove its constant part by
restricting the Fourier series to an arc away from the
origin. On that arc the difference operator is invertible
with an absolutely summable convolution kernel. We can
therefore estimate the functions by their differences,
which in turn are small because the time map moves points
very little.

Choose a coordinate function $g$ of $\pi$ on the covering
for which the bounded sequence $g(f^j x)$, $j\in\mathbb Z$,
is nonconstant at some $x$. Its distributional Fourier series
on the circle has support away from zero at some point. Otherwise
it would be a finite sum of derivatives of the point mass at zero,
so its coefficients would be a bounded polynomial in $j$, hence
constant. Multiply the Fourier series by a smooth cutoff
supported away from zero and equal to one near that point.
Apply the same multiplier for all $x$. Its coefficients $H_j(x)$
are uniformly bounded holomorphic functions, since multiplication
amounts to convolution with a rapidly decreasing sequence.
They are not all zero and $H_j(fx)=H_{j+1}(x)$.
With the Fourier convention $\sum_j H_j e^{ij\theta}$, the
first difference has symbol $e^{-i\theta}-1$. Choose a second
smooth cutoff equal to one on the support of the first and
zero near the origin. Its quotient by $e^{-i\theta}-1$ has
absolutely summable Fourier coefficients. Convolution gives
\[
       \sup_j|H_j(x)|\le C\sup_j|H_j(fx)-H_j(x)|.
\]
We shall apply this inequality repeatedly, once on each of
a decreasing family of polydiscs. Shrink all radii in
$N=\lfloor d^{-1-\epsilon/2}\rfloor$ equal
steps to half their initial values. At each step the segment
from $x$ to $f(x)$ for $x$ in the smaller polydisc stays at least
a fraction $1/(4N)$ of each original radius away from the
corresponding side of the larger one. Cauchy's estimate gives
a factor at most $C N d^{1+\epsilon}\le1/2$ for the successive
suprema. Hence the final bound is $C'\exp(-c_3 d^{-1-\epsilon/2})$.

For $a\in\C^{n-1}$ in a small ball about zero consider
$h(w)=H_j(aw,w)$ in the chosen lift. For small $R>0$ the
disc $|w-iR|<R$ lies in the domain of $h$. Indeed there
$\im w>|w|^2/(2R)$, whereas the graph along the line is
bounded above by $C|w|^2$. For $|w-id|<c_4d$ with $c_4$
small the points $(aw,w)$ belong to the final polydisc.
If $h$ is not identically zero, choose $R$ with $h(iR)\ne0$.
An arc of length at least $c_5d$ of the circle
$|w-iR|=R-d$ lies in $|w-id|<c_4d$. By the bound just
proved and boundedness on the rest of the circle, the mean
of $\log|h|$ is at most $C''-c_6d^{-\epsilon/2}$. This
contradicts the submean inequality at $iR$. Hence every
restriction vanishes. The lines fill an open set, so all
$H_j$ vanish by the identity theorem, a contradiction.

Thus $c_0\ne0$. Taking the time map of time $1/c_0$ gives
\eqref{special}.
\end{proof}

\begin{rem}
The Fourier argument applies to any bounded domain with
smooth boundary, independently of pseudoconvexity.
If an automorphism is smooth up to a boundary point and has
the same two-jet there as the identity, it is the identity.
Indeed take $X=D$ and all the radii of the polydisc centred
at $(0,i d)$ equal to $c d$ with $c>0$ small. The relative
displacement in every coordinate is then $O(d^2)$, so the
same proof applies. In particular a smooth infinitesimal
automorphism whose two-jet vanishes at a boundary point is
zero, by applying the assertion to its real time maps.
\end{rem}

\section{An orbit and its differential}\label{orbsec}

The model map $w\mapsto w/(1-w)$ has iterates
$w/(1-jw)=-1/j+O(j^{-2})$ for fixed $\im w>0$.
The coefficient of $1/j$ is real. To decide whether
an approximate orbit is inside the domain, we must therefore
compute its next normal coefficient and compare it with
the quadratic part of the graph. The tangential coordinates
may introduce powers of $\log j$.

We keep $f$ from Lemma~\ref{jets}, abbreviate $b_0$ to $b$,
and denote its quadratic and cubic terms by $P$ and $Q$,
respectively. The subscript $w$ on a vector polynomial
denotes its last component. Put $L_j=1+\log j$.

\begin{lem}\label{orbits}
The covering has one sheet and $f^{\pm j}\to p$ uniformly on
compact subsets of $D$. For some $a_+\in D$, some $M$ and
every $\epsilon>0$, the forward orbit satisfies
\begin{align}
  \delta(f^ja_+)&\asymp j^{-2},\qquad
    |f^ja_+-p|=O(j^{-1}L_j^M),\label{asym}\\
  \|d(f^j)_{a_+}\|&\le C_\epsilon j^{-\beta+\epsilon},
       \quad \beta=\min\re\operatorname{spec}\operatorname{diag}(A,2)>0 .
       \label{powerbd}
\end{align}
\end{lem}
\begin{proof}
Until the covering is shown to be trivial, the two orbits
will be constructed in the chosen lifted chart at $p$.
Real time maps for any fixed bounded time interval are smooth
there on a sufficiently small neighbourhood of the zero, by
the local flow equation.

\smallskip
\noindent\textit{Approximate orbits.}
An error at step $j$ will be multiplied by at most $Cj^2$
when pulled back by any number of steps. To make the sum
of the resulting errors small compared with the depth
$j^{-2}$ it suffices to find vector polynomials $a,b_2,b_3,b_4$
such that, for some $M$,
\[
 \begin{split}
 X_j&=j^{-1}a(\log j)+\sum_{l=2}^4 j^{-l}b_l(\log j),\\
 X_{j+1}-f(X_j)&=O(j^{-6}L_j^M).
 \end{split}
\]
The computation is first made on Taylor polynomials.
Use $u=\log j$ and take the leading term of $X_j$ to be
$j^{-1}a(u)$, where $a=(Y,-1)$ and
\[
                        Y'=(I-A)Y+b .
\]
This equation has a polynomial solution by the observation
in the proof of Lemma~\ref{logtimes}. Expanding
$\log(j+1)=u+j^{-1}+O(j^{-2})$ and the powers of $j+1$
now gives the following recursion, with $R_l$ determined by
terms of order less than $l$ in $X_j$.
The order two equation is $a'-a=P(a)$.
The terms in $b_l$ at order $j^{-l}$ cancel identically.
At order $j^{-l-1}$, $l=2,3,4$, we solve
\[
          b_l'-(lI+dP_{a(u)})b_l=R_l(u).
\]
Here
\[
 dP_{a(u)}=
 \begin{pmatrix}
       -A & A Y(u)-2b\\
        0 & -2
 \end{pmatrix}.
\]
Thus we solve first the scalar normal equation and then
a constant coefficient equation on the tangent space, obtaining
polynomials at every step.
This cancels all terms through order $j^{-5}$.

The freedom in solving the second normal equation lets us
prescribe the depth of the orbit. Write $q=(b_2)_w$.
At order $j^{-3}$ the terms in $(b_3)_w$
cancel in the last component, leaving
\[
           -1-2q+q'=-2q+Q_w(a).
\]
Thus $q'=1+Q_w(a)$. Write $g_2$ for the quadratic part of $g$.
At $w=s+i g(z,s)$ the cubic boundary identity is
\[
  2s g_2(z,s)+\im Q_w(z,s)
   =D_z g_2(z,s)[sAz+b s^2]+(g_2)_s(z,s)s^2 .
\]
At $(z,s)=(Y,-1)$ use $-AY+b=Y'-Y$ and the real Euler
identity $D_zg_2[Y]-(g_2)_s=2g_2$. This gives
$\im Q_w(a)=D_zg_2(Y,-1)[Y']=\frac{d}{du}g_2(Y,-1)$.
Choose the integration constant so that
$\im q=g_2(Y,-1)+1$ on the real axis. The depth is
$j^{-2}(1+o(1))$ in graph coordinates. In particular $X_j$
lies in $D$ and Taylor expansion of $f$ through degree five
gives the stated remainder.

\smallskip
\noindent\textit{Passage to an orbit.}
Use the lifts of the $X_l$ near the chosen lift of $p$.
For $l\ge j$ large, join $f(X_l)$ to $X_{l+1}$ in that chart
by a straight segment. Both points are in the lifted ball of
radius $c l^{-2}$ about $X_{l+1}$, with the segment in its
half-ball. The derivatives of $\pi f^{j-l-1}$ there are
$O(l^2)$ by boundedness and Cauchy's estimate. The image
of the segment under $f^{j-l-1}$ joins $f^{j-l}X_l$ to
$f^{j-l-1} X_{l+1}$ and has projected length at most
$C l^{-4}L_l^M$. Concatenating for $l=j,j+1,\ldots$
gives a path starting at $X_j$ of projected length
$O(j^{-3}L_j^M)=o(j^{-2})$. It remains in the same
lift of a ball of radius $c'j^{-2}$ about $X_j$ contained
in the domain, and has an interior endpoint
$x_j=\lim_{l\to\infty} f^{j-l}X_l$. Continuity gives $f(x_j)=x_{j+1}$.
With $a_+=x_{j_0}$ for sufficiently large $j_0$, this gives
\[
 x_j=f^{j-j_0}a_+=j^{-1}a(\log j)+O(j^{-2}L_j^M)
\]
of the required depth. For $f^{-1}$ reverse the normal coordinate
$w\mapsto-w$. Its quadratic term then has the same form with
$b$ replaced by $-b$. The new graph is $\widehat g(z,s)=-g(z,-s)$,
and the domain lies below it. Use the same boundary
identity for this graph and choose the imaginary integration
constant so that $\im q=\widehat g_2(Y,-1)-1$. This gives $a_-$.

\smallskip
\noindent\textit{The covering.}
The forward orbit determines which sheet contains the
images of all compact paths starting at $a_+$. Write
$f=T_\sigma$, $\sigma\in
\R\setminus\{0\}$. In the chosen lifted chart
$T_{\sigma t}a_+\to\tilde p$ as $t\to+\infty$, where $\tilde p$
is our lift of $p$. Indeed this is true for integer times, and the
local flow at the zero is continuous uniformly for the remaining
bounded times. The maps $\pi T_{\sigma t}$ converge to $p$
locally uniformly on $X$. To see this take a normal limit. By
tautness it takes values in
$\partial D$ and takes the value $p$ at $a_+$. A nonconstant
limit would give a nonconstant analytic disc through $p$ by
restriction in a source chart, contrary to our choice of $p$.

For any $\gamma\in\Gam$, take a path in $X$ from $a_+$ to
$\gamma a_+$. For all sufficiently large $t$ its image by
$T_{\sigma t}$ projects into a single evenly covered
neighbourhood of $p$. Since the initial endpoint is in the
chosen sheet, the terminal endpoint must be there too. On the other hand,
\[
           T_{\sigma t}\gamma a_+
            =\gamma T_{\sigma \chi(\gamma)t} a_+
                         \longrightarrow \gamma\tilde p .
\]
Both endpoints therefore converge to $\tilde p$, since the
projection on the neighbourhood is a homeomorphism on this sheet.
Thus $\gamma\tilde p=\tilde p$, so $\gamma$ is the identity
by uniqueness of lifts on the connected covering of the
closure. As the covering is regular, it has only one sheet. In particular $V$ is now a smooth field
on the compact manifold with boundary $\overline D$, tangent
to its boundary. All real time maps extend to smooth
diffeomorphisms of $\overline D$ by the ordinary flow theorem.

\smallskip
\noindent\textit{The rate of contraction.}
We have seen that $f^j\to p$ locally uniformly. Applying the
same argument at $a_-$ gives $f^{-j}\to p$ as well. Hence
$M_j=d(f^{j-j_0})_{a_+}\to0$. We now extract a power bound
from this qualitative convergence. The chain rule and the
expansion of $x_j$ give the difference equation
\[
 M_{j+1}=(I+j^{-1}dP_{a(u)}+O(j^{-2}L_j^{M'}))M_j .
\]
The upper right block of $dP_{a(u)}$ depends on $u=\log j$.
To remove it at order $1/j$, choose a vector polynomial $H$
solving
$H'+(A-2I)H=A Y-2b$, and put
\[
     M_j=\begin{pmatrix}I&H(\log j)\\0&1\end{pmatrix} Z_j .
\]
Substitution and Taylor expansion of $H(\log(j+1))$ give
\begin{equation}\label{regular}
 Z_{j+1}=(I-B/j+E_j)Z_j,\qquad B=\operatorname{diag}(A,2),
 \qquad\|E_j\|\le C j^{-2} L_j^m
\end{equation}
for some integer $m$. In fact the upper right entry at order
$1/j$ cancels by the equation for $H$.

Since $H(\log j)$ can be unbounded, convergence of $M_j$
alone does not immediately give $Z_j\to0$. It suffices to
control the last row, the only one multiplied by $H$. The last row $r_j$ of $M_j$
satisfies
$r_{j+1}=(1-2/j)r_j+O(j^{-2}L_j^{M'})$ since $M_j$ is bounded.
The products of the scalar factors from $l$ to $j-1$ are
$O((l/j)^2)$ for $l\ge3$, so $r_j=O(j^{-1} L_j^{M'})$.
Multiplication by $H(\log j)$ still gives a row tending to zero.

For the scalar equation with factor $1-\lambda/j$, the
modulus of the product from $l$ to $j-1$ is comparable
to $(j/l)^{-\re\lambda}$ for large $l$. We first bound
the matrix product from above, allowing a small loss in
the exponent to account for Jordan blocks. For every
$\epsilon>0$ and all $j\ge l$ large enough,
\begin{equation}\label{product}
       \|Z_jZ_l^{-1}\|\le C_\epsilon(j/l)^{-\beta+\epsilon}.
\end{equation}
Indeed, by scaling a Jordan basis make the off-diagonal entries
of the nilpotent blocks arbitrarily small. In the resulting
norm each factor in \eqref{regular} is bounded by
$1+(-\beta+\epsilon)/j$ for large $j$. Multiplication and
equivalence of norms give \eqref{product}.

To deduce $\beta>0$ we need a lower bound with no loss in
the exponent. It suffices to follow one row. Choose a left
eigenvector $\ell$ of
$B$ of norm one for an eigenvalue $\lambda$ with $\re\lambda=\beta$.
Put $a_{j,l}=\prod_{r=l}^{j-1}(1-\lambda/r)$, of modulus
comparable to $(j/l)^{-\beta}$ uniformly for large $l$.
Multiply \eqref{regular} on the left by $\ell$, on the right
by $Z_l^{-1}$ and divide the equation at step $r$ by $a_{r+1,l}$.
Telescoping and applying \eqref{product} gives
\[
 \left\|\frac{\ell Z_jZ_l^{-1}}{a_{j,l}}-\ell\right\|
 \le C_\epsilon\sum_{r=l}^{j-1}(r/l)^\epsilon
                       r^{-2}(1+\log r)^m .
\]
For $0<\epsilon<1$ comparison with the integral bounds the
right hand side by $C'_\epsilon l^{-1}(1+\log l)^m$,
uniformly in $j$. Fix $l$ large enough to make this less than
$1/2$. Then $\|Z_j\|\ge |a_{j,l}|/(2\|Z_l^{-1}\|)$, so that
\[
       c j^{-\beta}\le\|Z_j\|\le C_\epsilon j^{-\beta+\epsilon}.
\]
Since $Z_j\to0$, the lower bound forces $\beta>0$.
Use the upper bound with $\epsilon/2$ and absorb the polynomial
in $\log j$ from the change of basis into $j^{\epsilon/2}$
to obtain \eqref{powerbd}.
\end{proof}

\section{Transport of a curve of high contact}\label{transport}

Let $\gamma$ be a curve germ of contact at least $N$ at
$p$. Translating it by $d$ along the inward normal gives
an interior disc of parameter radius comparable to $d^{1/N}$.
To use the derivative estimate \eqref{powerbd} we must centre
this disc instead at $x_j=f^j a_+$. At depth $d=\delta(x_j)$
the tangential displacement may be as large as
$\sqrt d\,(1+|\log d|)^M$, by \eqref{asym}. Its first-order
contribution to the defining function could therefore be
much larger than $d$. We shall correct the translation
holomorphically to make this contribution negligible.
After subtraction of the value at the centre, the quadratic
terms in the displacement will be small enough without
further correction.

\begin{lem}\label{move}
Let $\gamma$ be a nonconstant holomorphic germ with
$\gamma(0)=p$, $\operatorname{ord}_0(\gamma-p)=k$, and
$\rho\circ\gamma=O(|\zeta|^N)$, where $N\ge2k$ is an integer.
Suppose $x\in D$ tends to $p$ with
$|x-p|=O(\sqrt d\,(1+|\log d|)^M)$, $d=\delta(x)$,
for some fixed $M\ge0$. For all such $x$ sufficiently close
to $p$ there is a holomorphic map of $|\zeta|<c d^{1/N}$
into $D$ of the form
\[
 g_x(\zeta)=x+b_x\zeta^k+O(\zeta^{k+1}),\qquad
 b_x\to\gamma^{(k)}(0)/k!\ne0 ,
\]
where $c>0$ is independent of $x$.
\end{lem}
\begin{proof}
Translate $p$ to the origin. To correct the term linear
in the tangential displacement we first construct, for
each $v\in T_0\partial D$, a holomorphic vector function $H_v$
satisfying
\begin{equation}\label{H}
 H_v(\zeta)=v+O(|v||\zeta|^k),\qquad
 d\rho_{\gamma(\zeta)} H_v(\zeta)=O(|v||\zeta|^{N/2+k}).
\end{equation}
The differential in this formula is real. It suffices to do this
on a fixed real basis of $T_0\partial D$ consisting of vectors
outside the complex tangent space $T_0\partial D\cap iT_0\partial D$, and extend by real linearity.

The argument is a finite order version of the construction
of Lemma~\ref{frames}. For a basis vector $e$ pull the domain
back by
$(\zeta,w)\mapsto\gamma(\zeta)+we$. Reversing $e$ if necessary,
the graph on the parameter space is
\[
           \im w>h(\zeta,s),\qquad s=\re w .
\]
The pulled back defining function has nonzero normal derivative
and its tangential Levi form is nonnegative, even if the map has
a critical point. Thus $h-\im w$ has nonnegative tangential
Levi form. Write $A=h(\zeta,0)$ and $B=h_s(\zeta,0)$. We have
$A=O(|\zeta|^N)$ and $B=O(|\zeta|^k)$ by the implicit function
theorem and the order of $\gamma$.

On the boundary the Levi form in direction
$(1,-2h_\zeta/(h_s+i))$ is
\[
 L=h_{\zeta\bar\zeta}
  -2\re\left(\frac{h_{\zeta s}h_{\bar\zeta}}{h_s-i}\right)
  +\frac{h_{ss}|h_\zeta|^2}{1+h_s^2}.
\]
The function $h$ is a smooth function of $\gamma(\zeta)$
and $s$, by the implicit function theorem. Thus, also after
differentiation in $s$, $h_\zeta=O(|\zeta|^{k-1})$ and
$h_{\zeta\bar\zeta}=O(|\zeta|^{2k-2})$. In particular $L$
and $L_{ss}$ are $O(|\zeta|^{2k-2})$ uniformly in $s$. Apply
Taylor's inequality in $s$ to the nonnegative function
$L/|\zeta|^{2k-2}$ for $\zeta\ne0$. Its second derivative
and its value are bounded on a fixed interval, so
$|L_s|^2\le C|\zeta|^{2k-2}L$ on a smaller interval.
As $L(\zeta,0)=O(|\zeta|^{N-2})$, differentiation gives
\[
 \begin{split}
 O(|\zeta|^{N/2+k-2})=L_s(\zeta,0)
 &=B_{\zeta\bar\zeta}-\frac{2B|B_\zeta|^2}{1+B^2}
                      +O(|\zeta|^{N+k-2})\\
 &=(1+B^2)(\arctan B)_{\zeta\bar\zeta}+O(|\zeta|^{N+k-2}).
 \end{split}
\]
Indeed the error terms contain $A_\zeta$ or $A_{\bar\zeta}$
and at least one other first derivative in the disc variables.
The Taylor polynomial of $\arctan B$ through degree
$\lceil N/2\rceil+k-1$ is therefore harmonic. Write it as
$\im H$ for a holomorphic polynomial $H$ with $H(0)=0$.
Then $H=O(\zeta^k)$ and $b=\exp H$ satisfies
$\im b-B\re b=O(|\zeta|^{N/2+k})$. The defining function on the
parameter space is a smooth positive multiple of $h-\im w$.
At $w=0$ the derivative of the multiplier contributes
$O(|\zeta|^N)$, sufficient since $N\ge2k$. Hence $H_e=be$
has the required properties.

Fix a real unit normal $n_0$ and write $x=v+u n_0$,
$v\in T_0\partial D$, $u\in\R$. Taylor expansion gives
$|u|\le C(d+|x|^2)$. Put
\[
             g_x(\zeta)=\gamma(\zeta)+H_v(\zeta)+u n_0 .
\]
Then $g_x(0)=x$, and the assertion about $b_x$ follows
from the first estimate in \eqref{H}. Expand $\rho$ at
$\gamma(\zeta)$ in the displacement $H_v(\zeta)+u n_0$
and subtract the expansion at $\zeta=0$. The linear term in
$u$ changes by $O(|u||\zeta|^k)$. The integral quadratic
remainder changes by $O(|x|^2|\zeta|^k)$, since the base
point changes by $O(|\zeta|^k)$ and the displacement by
$O(|x||\zeta|^k)$. Using the second estimate of \eqref{H},
we obtain
\[
 |\rho(g_x(\zeta))-\rho(x)|\le C\big(
       |\zeta|^N+|x||\zeta|^{N/2+k}
           +(d+|x|^2)|\zeta|^k\big).
\]
On $|\zeta|\le c d^{1/N}$ the last two terms are
$O(d^{1+k/N}(1+|\log d|)^{2M})=o(d)$. Choose $c$ small
and then $d$ small. Since $\rho(x)=-d$, the disc lies in $D$.
\end{proof}

\begin{cor}\label{type}
The point $p$ of Lemma~\ref{jets} satisfies
$\Delta_1(p)\le 2/\beta$.
\end{cor}
\begin{proof}
Apply Lemma~\ref{move} along $x_j=f^j a_+$.
The coefficient of $\zeta^k$ in $f^{-j}\circ g_{x_j}$ is
$(d(f^j)_{a_+})^{-1}b_{x_j}$, since the lower nonconstant
coefficients of $g_{x_j}$ vanish. The composition is bounded
on the disc of radius $c\delta(x_j)^{1/N}$. Cauchy's estimate,
$\liminf_j|b_{x_j}|>0$ and \eqref{powerbd} imply
\[
     c_1j^{-2k/N}\le c_2\delta(x_j)^{k/N}
           \le\|d(f^j)_{a_+}\|\le C_\epsilon j^{-\beta+\epsilon}.
\]
Thus $\beta\le2k/N$. A complex tangent line gives $\beta\le1$,
so curves of contact less than $2k$ satisfy the bound as well.
Arbitrarily large $N$ exclude infinite contact.
\end{proof}

\section{From one point to the whole boundary}\label{rest}

\begin{proof}[Conclusion of the proof of Theorem~\ref{nilthm}]
Let $p$ be the point of Corollary~\ref{type} and let $f$ be
the time map of Lemma~\ref{jets}. The covering has one sheet by
Lemma~\ref{orbits}. For each $a\in D$ we know that
$f^ja\to p$ and $f^{-j}a\to p$. We wish to show that
$f^jq\to p$ for every $q\in\partial D\setminus\{p\}$.
We use the forward limit to force a chain of discs to cross
a small annulus about $p$. The backward limit will then
tell us where the original chain must pass.

Since $\Delta_1(p)<\infty$,
\cite[Proposition~3.1]{KC} gives a neighbourhood $U$ of $p$
and constants $c,\epsilon>0$ with
\begin{equation}\label{cho}
   \kappa_D(x;X)\ge c\,\delta(x)^{-\epsilon}|X|,
                          \qquad x\in U\cap D .
\end{equation}
In particular all nearby boundary points have finite type.
Indeed let $\gamma$ be a germ at such a point $q$ of
multiplicity $k$ and contact at least $N\ge2k$.
The discs $\gamma(\zeta)+d\nu_q$, with $\nu_q$ the inward
unit normal, lie in $U\cap D$ at depths comparable to $d$
for $|\zeta|\le r=c d^{1/N}$ and small $c,d>0$.
On the concentric half-disc, contraction of the infinitesimal
metric and \eqref{cho} give $|\gamma'|\le C d^\epsilon/r$.
Estimating the coefficient of order $k-1$ of $\gamma'$ yields
$0<|\gamma^{(k)}(0)|\le C_k d^{\epsilon-k/N}$. Thus $k/N\ge\epsilon$.

Fix $a\in D$ and choose $r>0$ so small that
$\overline B(p,2r)\subset U$ and $|a-p|>2r$. Consider a
chain of holomorphic discs in $D$ of total Poincar\'e length
at most the Kobayashi distance of its endpoints plus one.
Follow the images of the Poincar\'e geodesic segments,
measuring length in the parameter discs. The same additive
bound holds for every subchain, allowing partial segments
at either end, since otherwise we could shorten the chain
by more than one.

We claim that every crossing of the annulus
\[
                  A=\{x:r\le|x-p|\le2r\}
\]
by such a chain meets a fixed compact subset $K$ of $A\cap D$.
Integration along inward normals gives
\[
                 k_D(a,x)\le C_a+C\log(1/\delta(x))
\]
near the boundary. Consequently the length between the
first and last visits of the chain to
$2^{-h-1}\le\delta\le2^{-h}$ is at most $C'(h+1)$.
By infinitesimal contraction and \eqref{cho}, the Euclidean
length contributed inside $A$ by this band is at most
$C''(h+1)2^{-h\epsilon}$. Take $h_0$ so large that the sum
over $h\ge h_0$ is less than $r$. Since a crossing has
Euclidean length at least $r$, the claim follows with
$K=\{x\in A\cap D:\delta(x)\ge2^{-h_0}\}$.

Suppose that along a subsequence there are $x_j\in D$ with
$|x_j-p|\ge2r$ and $|f^jx_j-p|\ge2r$. Join $a$ to $x_j$
by a chain as above. If it meets the sphere $|x-p|=r$, take
its last meeting with this sphere and choose $b_j\in K$ on
the subsequent outward crossing. Otherwise put $b_j=a$.
The part from $b_j$ to $x_j$ avoids $B(p,r)$. Its image
under $f^j$ still satisfies the additive length bound. It
starts at $f^jb_j\to p$ by Lemma~\ref{orbits} and ends
outside $B(p,2r)$. It must therefore meet $K$ for large $j$.
But $f^{-j}K\subset B(p,r)$ eventually, a contradiction.

For $q\in\partial D\setminus\{p\}$ choose $r$ with $2r<|q-p|$.
By continuity of each iterate up to the boundary we obtain
$|f^jq-p|\le2r$ for all sufficiently large $j$. We may take
$r$ arbitrarily small. Thus $f^jq\to p$ and $f^jq$ has finite
type for large $j$. Each $f^j$ is a smooth diffeomorphism up to the
boundary and its Taylor polynomials at boundary points are
holomorphic. The pullback of a defining function is a
nonvanishing smooth multiple of a defining function.
Composing a curve germ with a sufficiently long Taylor
polynomial of $f^j$ therefore preserves its multiplicity
and preserves the order of contact up to any prescribed
finite order. Applying this also to $f^{-j}$ gives
$\Delta_1(q)=\Delta_1(f^jq)$. This proves the theorem.
\end{proof}

\section{Triviality of the character}\label{character}

We return to the sequence of automorphisms in
Section~\ref{construction}. It remains to produce the zero required
in Theorem~\ref{nilthm}. Until the end of Section~\ref{lie} suppose
that no field satisfying the flow hypotheses of that theorem has
a boundary zero of trace zero, on any of the coverings allowed
there. In particular this assumption applies on $D$ itself.

Consider first the field $V$ already constructed on $X$. The
components of $V$ and its divergence in the coordinates of $\pi$
have the same transformation law under the deck group. At a
zero the divergence is the trace of the differential. We shall
approach the zero set along imaginary times. The divergence,
suitably normalized, then has a nonzero constant limit by
Lemma~\ref{fixed}, Corollary~\ref{weights} and holomorphy.
This forces the multipliers of $V$ to be one.

\begin{lem}\label{trivial}
Suppose no field on any covering as in Theorem~\ref{nilthm}
has a boundary zero of trace zero. Then the character $\chi$
in \eqref{deck} is trivial.
\end{lem}
\begin{proof}
If $V$ has an interior zero $a$, then $B(T_{it}a)=B(a)>0$
and we may choose any sequence $t_j\to+\infty$. Otherwise fix $a\in X$ and choose
$t_j\to+\infty$ by \eqref{fastintegral}. In both cases
\[
           b_j=B(T_{it_j}a),\qquad t_j b_j\longrightarrow\infty .
\]
For $(x,\zeta)\in X\times\HH$ put $y_j=T_{t_j\zeta}x$.
Locally uniformly in these variables
\[
 B(y_j)\asymp b_j,\qquad
 |V(y_j)|=O(1/t_j),\qquad |V(y_j)|/B(y_j)=o(1).
\]
Indeed $\pi y_j$ is a bounded holomorphic map of both
variables. Thus its first derivatives in fixed charts are
locally uniformly bounded, and $d\log B$ descends to a smooth form on $\overline D$.
Join $(a,i)$ to points of a given compact set by paths of bounded
length inside a fixed larger compact set. Integrating along
these paths gives the first comparison. For the second estimate
differentiate in $\zeta$.

By Lemma~\ref{allsmooth} the functions $V/B$ and $(\diver V)/B$ descend continuously
to $\overline D$. At each zero the second function is purely
imaginary with strictly positive imaginary part, by
Lemma~\ref{fixed} in the interior and by
Corollary~\ref{weights} and our assumption on the boundary. Thus
\[
                P_j(x,\zeta)=b_j^{-1}(\diver V)(T_{t_j\zeta}x)
\]
are locally bounded holomorphic functions, and each subsequential
limit is purely imaginary and nonzero. Here one uses compactness
of the zero set downstairs and both bounds in $B(y_j)\asymp b_j$.
Pass to a locally uniformly convergent subsequence. Its
limit is constant by the open mapping theorem. For any $\gamma\in\Gam$,
\[
           P_j(\gamma x,\zeta)=\chi(\gamma)
                              P_j(x,\chi(\gamma)\zeta).
\]
Taking the limit proves $\chi(\gamma)=1$.
\end{proof}

We denote the descended field again by $V$. We call a nonzero
holomorphic vector field a \emph{positive generator} if its
real flow is complete and its imaginary flow exists in $D$
for all positive times. Thus $V$ is a positive generator.
For a nonzero holomorphic field smooth up to the boundary this
condition is equivalent to real tangency and $d\rho(iV)\le0$
there. Indeed the boundary inequalities follow from the
local flow by continuity. Conversely real tangency gives
a complete real flow on the compact closure, and along the
imaginary flow the derivative of the depth is bounded below
by minus a constant times the depth near the boundary.
The two flows commute by holomorphy, so they give a semigroup
on the upper half-plane of complex times.

For any positive generator $U$ smooth up to the boundary our
assumption implies
\begin{equation}\label{notrace}
       U(x)=0,\quad x\in\overline D
               \quad\Longrightarrow\quad\im\diver U(x)>0 .
\end{equation}
At an interior zero use Lemma~\ref{fixed}. At a boundary zero use
Corollary~\ref{weights} and our assumption on the identity
covering.

\section{Estimates for the pulled back translations}\label{qframes}

We need information about $V$ in the coordinates of
$\varphi_j$, even though these coordinates vary with $j$.
If $G=p$ is constant, choose a constant $E$ with
$2\partial\rho(p)E=i$. In this case $A$ is locally constant
and $A(x_*)=1$, so $A\equiv1$. Thus the fields
$Z_j=s_j(d\varphi_j)^{-1}E$ converge to $V$.
In the coordinates of $\varphi_j$ they are the constant
fields $s_jE$, so their divergences vanish. In the original
coordinates this reads
\[
            \diver Z_j+Z_j(\log J_j)=0,\qquad
                   J_j=\det d\varphi_j .
\]
We wish to replace $Z_j$ by complete fields and retain small
values and divergences after conjugation. Mere convergence
to $V$ gives no control over the term containing $d\log J_j$.
As we shall see in Section~\ref{lie}, this differential is
$O(1+\log(1/s_j))$ on compact sets. A uniform error of
order $s_j^\epsilon$, for any $\epsilon>0$, will suffice.
Indeed, for the divergence we can average over a fixed ball
and integrate by parts.

For a nonconstant $G$ we have local transverse vectors at
$G(z)$ by Lemma~\ref{frames}, but no rate of convergence of
$\varphi_j$ to $G$. We shall instead choose transverse vectors
at $\varphi_j(z)$. The resulting fields $W_j$ will be smooth
with small $\bar\partial W_j$ and small error in the divergence
identity. Their construction may introduce periods even when
$\chi=1$, so for now we work on $X$.

We write $s=s_j$, $\varphi=\varphi_j$, $z=\pi x$ and
$y=\varphi z$. We shall need estimates on sets increasing
to $X$. On $D$ the losses in the estimates are powers of
$1/\delta(z)$. On $X$ we must also allow for the change
of scale under deck transformations. Accordingly put
\[
 L_D(z)=1+\log(M/\delta(z)),\qquad
 L(x)=L_D(\pi x)+\sum_l|v_l(x)|,
\]
where $M>1+\operatorname{diam}D$ and the $v_l$ are the
real primitives of Section~\ref{regularity}. In particular
$e^{CL}$ allows for both losses.

Unless a larger set is specified, the estimates
$O(e^{CL})$ and $O(s^\epsilon e^{CL})$ below hold for
\[
                          L(x)\le c\log(1/s)
\]
with positive constants independent of $j$, and similarly
with $L_D$ on the base. For any finite number of estimates
we may first increase $C$ and decrease $\epsilon$, and then
take $c$ small enough to have
$s^\epsilon e^{CL}\le s^{\epsilon/2}$. The same convention
applies with $L$ replaced by a fixed multiple of $L$.
Derivatives on $X$ are taken in the coordinates of $\pi$.

The estimate \eqref{scale} gives no control of $c_K$ as
$K$ approaches the boundary. We now use \eqref{azmean}
along a chain of balls to obtain a lower bound with an explicit
dependence on the depth. Traversing the chain in reverse gives
an upper bound for a mean and hence estimates for derivatives.

\begin{lem}\label{polyscale}
For $z\in D$ we have, with constants independent of $j$,
\[
   s e^{-C L_D(z)}\le\delta(\varphi z)
                  \le s^\epsilon e^{C L_D(z)} .
\]
For each fixed $m$ the derivatives of $\rho\circ\varphi$ through
order $m$ are $O(s^\epsilon e^{C L_D})$, with constants
depending on $m$.
\end{lem}
\begin{proof}
Put $u=-\rho\circ\varphi$. Thus $u\asymp\delta\circ\varphi$,
and by integrating \eqref{azmean} in directions and radii,
\[
  \int_{B(z,b\delta(z))}u\,dV\le C\delta(z)^{2n}u(z)
\]
for some fixed $0<b<1/2$. Join $z$ to a point of $K_0$ by
a chain of centres $z_i$ with successive distances at most
$b/10$ times the smaller of the two depths. We need at most
$C L_D(z)$ centres. Near the boundary follow the inward
normal, increasing the depth in geometric progression.
In the remaining compact part a fixed finite collection of
balls and connecting paths suffices.

Set $B_i=B(z_i,b\delta(z_i)/10)$. For $a_i\in B_i$ the
averaging ball about $a_i$ contains $B_{i+1}$, and their
volumes are comparable. We may therefore choose a point
$a_{i+1}\in B_{i+1}$ with $u(a_{i+1})\le C u(a_i)$.
Start at $z$ and end at the centre of $K_0$, decreasing the
last radius by a fixed factor if necessary to stay in $K_0$.
There $u\ge s$ for large $j$. Multiplication of the successive
bounds proves the lower estimate.

Now start at a minimum point of $\delta\circ\varphi$ on $K_0$,
where $u=s$ for large $j$, and end at $z$. One more application
of the mean estimate, on a ball containing $B(z,b'\delta(z))$
for some fixed $b'>0$, gives
\[
 U_z(\xi)=u(z+\delta(z)\xi),\qquad
 \int_{|\xi|<b'} U_z(\xi)\,dV(\xi)\le H,\qquad
 H=Cs e^{C L_D(z)} .
\]
On the ball of radius $b'/2$ the $C^m$ norm of $U_z$ is
bounded by $C_m$ for each fixed $m$, by the Cauchy estimates
for $\varphi$. Let $P$ be its real Taylor polynomial at zero
of degree $m-1$. Since $U_z\ge0$, for $0<r<b'/2$ we have
\[
  \int_{|\xi|<1}|P(r\xi)|\,dV(\xi)\le r^{-2n}H+C_m r^m.
\]
The integral controls every coefficient of $P(r\,\cdot)$
up to a fixed factor. Taking $r=H^{1/(m+2n)}$ for small $H$
gives, for real multi-indices $\alpha$,
\[
 |D^\alpha u(z)|\le C_m\delta(z)^{-|\alpha|}
         H^{(m-|\alpha|)/(m+2n)},\qquad |\alpha|<m .
\]
For larger $H$ the same inequality follows from the uniform
$C^m$ bound for $U_z$, with a larger constant. Taking
$\alpha=0$ gives the upper bound. For any prescribed finite
number of derivatives, first fix $m$ larger than their orders,
then absorb the powers of $\delta(z)^{-1}$ in $e^{CL_D(z)}$.

\end{proof}

Near the boundary write $\nu(y)=2\partial\rho(y)$, a row of
unit length, and let $\nu(y)^*$ denote its conjugate transpose.
On the indicated range we abbreviate $\nu(\varphi z)$ to $\nu$.
To see how to choose the scale, first replace $\varphi$ by $G$ and write
$\nu_0=2\partial\rho(G)$. In the proof of Lemma~\ref{frames}
we saw that $\bar\partial\nu_0$ is proportional to $\nu_0$.
Differentiating $\nu_0 E=iA$ on a local lift gives
\[
                \bar\partial\log A=(\bar\partial\nu_0)\nu_0^*.
\]
Thus the real part of this form, multiplied by two, is
$d\log A$. For $\varphi$ the corresponding real form is
\[
            \omega_j=(\bar\partial\nu)\nu^*
                            +\overline{(\bar\partial\nu)\nu^*}.
\]
We estimate how far $\bar\partial\nu$ is from being
proportional to $\nu$ and $\omega_j$ from being closed.

\begin{lem}\label{flatconn}
On the indicated range of $L_D$ one has
\[
  |\omega_j|\le C/\delta(z),\qquad
  |\bar\partial\nu-\omega_j^{0,1}\nu|+|d\omega_j|
                                  \le C s^\epsilon e^{C L_D}.
\]
\end{lem}
\begin{proof}
The bound for $|\omega_j|$ follows from the chain rule
and Cauchy's inequality. For every unit vector $v$,
$u=d\varphi_z v$ has norm $O(1/\delta(z))$. Both
$\nu u$ and the Levi form of $\rho$ on $u$ are
$O(s^\epsilon e^{CL_D})$ by Lemma~\ref{polyscale}.
Project $u$ onto the complex tangent space to the level
of signed distance, which is the complex tangent space at
the nearest boundary point. This changes $u$ by
$O(s^\epsilon e^{CL_D})$. The change of the Levi matrix
on passing to that point is $O(\delta(\varphi z))$.
Cauchy--Schwarz for the positive semidefinite tangential
Levi form gives, for any unit $v'$ with $\nu v'=0$,
\[
       |(\bar\partial\nu)(\bar v)v'|=O(s^\epsilon e^{CL_D}).
\]
This estimates the restriction of $\bar\partial\nu$ to the
kernel of $\nu$. Its component in the direction of $\nu$ is
exactly $\omega_j^{0,1}\nu$, proving the second bound.

To estimate $d\omega_j$ at $z$ choose the constant vector
$e=i\nu(\varphi z)^*$. On a ball about $z$ of radius
comparable to $\delta(z)$ we have $|\nu e|>1/2$ by Cauchy's
estimate. On this ball put
\[
 F=\nu^*-\frac{e}{\nu e},\qquad
 R_j=\bar\partial\nu-\omega_j^{0,1}\nu .
\]
Then $\nu F=0$, so that
\[
  \omega_j^{0,1}-\bar\partial\log(\nu e)
                  =(\bar\partial\nu)F=R_j F .
\]
Since $F(z)=0$, only the derivatives of $F$ contribute when
we differentiate the product at $z$. They are $O(1/\delta(z))$.
Adding the conjugate identity and taking exterior derivatives
at this point, we obtain
\[
      d\omega_j=2i\partial\bar\partial\arg(\nu e)
                                  +O(s^\epsilon e^{CL_D}) .
\]
The point is to estimate the complex Hessian of the argument.
In Lemma~\ref{frames} a nonnegative Levi form attained its
minimum zero. Here it is small. A second derivative bound
and nonnegativity will make its first derivative small as well.
Fix a unit complex direction $v$ and pull the boundary back by
$(\zeta,w)\mapsto\varphi(z+\zeta v)+we$. At $(0,0)$ the
derivative of the pulled back defining function with respect
to $\im w$ is $-1$. Thus the boundary is given by the graph
$\im w=h(\zeta,t)$, $t=\re w$, with the domain above it.
For $|\zeta|<c'\delta(z)$, $|t|<c'$ and $c'$ small this derivative
stays bounded away from zero. All fixed order derivatives of
the graph are $O(e^{CL_D})$ by implicit differentiation.
Moreover $h(\cdot,0)$ and its derivatives in $\zeta,\bar\zeta$
through order two are $O(s^\epsilon e^{CL_D})$. Indeed,
$\rho(\varphi(z+\zeta v))$ is $h(\zeta,0)$ times a smooth
factor bounded away from zero, obtained by integrating the
imaginary derivative between the two heights. Its reciprocal
has derivatives of order at most two bounded by $O(e^{CL_D})$,
so the assertion follows from Lemma~\ref{polyscale}.
For fixed $\zeta$ put
\[
 l(t)=h_{\zeta\bar\zeta}
       -2\re\left(\frac{h_{\zeta t}h_{\bar\zeta}}{h_t-i}\right)
       +\frac{h_{tt}|h_\zeta|^2}{1+h_t^2}.
\]
As in Lemma~\ref{frames}, $l(t)\ge0$. Moreover
$l(0)=O(s^\epsilon e^{CL_D})$ and $l''=O(e^{CL_D})$.
Taylor's inequality on the fixed $t$ interval gives
\[
 |l'(0)|\le C\big(l(0)+\sqrt{l(0)\sup |l''|}\big)
                                =O(s^{\epsilon'}e^{C'L_D}) .
\]
Writing $H=h_t(\cdot,0)$, this derivative equals
\[
             (1+H^2)(\arctan H)_{\zeta\bar\zeta}
                                      +O(s^\epsilon e^{CL_D}).
\]
Indeed, apart from $H_{\zeta\bar\zeta}$, the only term
without a factor involving a derivative of $h(\cdot,0)$ is
$-2H|H_\zeta|^2/(1+H^2)$.
At $w=i h(\zeta,0)$ the argument of the complex normal
evaluated on $e$ is $\arg(H+i)=\pi/2-\arctan H$. Moving
to $w=0$ changes the argument and its derivatives through
order two by $O(s^\epsilon e^{CL_D})$, by the estimates for
$h(\cdot,0)$. Thus the complex Hessian of $\arg(\nu e)$
at $z$ has the required bound in every unit direction.
Polarization finishes the proof.
\end{proof}

On a ball, radial integration now gives a function whose
differential differs little from $\omega_j$. To obtain
a single function on $X$ with constant increments under
the deck group, we first approximate $\omega_j$ by a closed
form on the base. It suffices to do this on a fixed compact
deformation retract and then integrate along the normals.

\begin{lem}\label{primitives}
There exist smooth real functions $p_j$ on a neighbourhood
of $L\le c\log(1/s)$ and homomorphisms $\ell_j:\Gam\to\R$ such that
\begin{align}
  p_j(\gamma x)-p_j(x)&=\ell_j(\gamma),\qquad |p_j(x)|\le C L(x),
                    \label{inc}\\
  dp_j&=\pi^*\omega_j+O(s^\epsilon e^{CL}) .\label{dp}
\end{align}
The first identity is used when both sides are defined.
With the normalization $p_j(x_*)=0$ at the point where
$A(x_*)=1$, we have $e^{p_j}\to A$ in $C^1$ on compact sets.
\end{lem}
\begin{proof}
First work on a fixed compact set $\{\delta\ge d_0\}$, with
$d_0>0$ small enough for this set to be a deformation retract
of $D$ containing $\pi x_*$ in its interior and for the normal
coordinates to be defined up to depth $3d_0$. We shall find
a smooth closed form $\beta_j$ on a neighbourhood of this
set with $\omega_j-\beta_j=O(s^\epsilon)$ uniformly there.
Cover the set by finitely many balls with closures in $D$.
On each ball radial integration of $\omega_j$ gives a function
$u_i$ with $du_i-\omega_j=O(s^\epsilon)$ by the homotopy
formula and Lemma~\ref{flatconn}. Since the overlaps are convex,
$u_i-u_k$ differs in $C^1$ by $O(s^\epsilon)$ from a constant
$a_{ik}$ on each nonempty overlap. Choose $a_{ki}=-a_{ik}$.
On triple overlaps,
\[
                     a_{ik}+a_{kl}+a_{li}=O(s^\epsilon).
\]
The matrix of these finitely many equations is independent
of $j$. Projection onto its kernel changes the $a_{ik}$
by $O(s^\epsilon)$ and gives a cocycle $a'_{ik}$. With a
subordinate partition of unity $\eta_k$ near the retract put
$u'_i=\sum_k\eta_k(u_k+a'_{ik})$ on the $i$th ball. Then
$u'_i-u'_l=a'_{il}$ and $\|u'_i-u_i\|_{C^1}=O(s^\epsilon)$
near the retract. Thus $\beta_j=du'_i$ is well defined and
has the required estimate.

Choose a smooth deformation $R_t$, $0\le t\le1$, equal to
the identity off a normal neighbourhood of the boundary.
In that neighbourhood keep the nearest boundary point fixed
and replace the depth $d$ by $d+t\psi(d)$, where $\psi\ge0$
satisfies $\psi(d)=d_0$ for $d\le d_0$, $\psi(d)=0$ for
$d\ge2d_0$ and $\psi\le d_0$. Thus $R_1$
has image in the compact set just considered. For a form
$\omega$ write $H_R\omega$ for integration of the contraction
of $R^*\omega$ with $\partial_t$ from zero to one. Then
\[
 \widetilde\omega_j=R_1^*\beta_j-dH_R\omega_j,\qquad
 \widetilde\omega_j-\omega_j
         =R_1^*(\beta_j-\omega_j)+H_R d\omega_j .
\]
The first form is closed. The second identity follows from
the homotopy formula. As $\delta(R_t z)\ge\delta(z)$, the
difference is $O(s^\epsilon e^{CL_D})$ by Lemma~\ref{flatconn}
and the uniform bounds for the first derivatives of $R$.

Take first the whole inverse image of
$\{L_D<c'\log(1/s)\}$ for a sufficiently small fixed
$c'>0$. This open subset of the base has the homotopy type
of $D$ for large $j$. Its inverse image is connected, and
the pullback of $\widetilde\omega_j$ has a single-valued
primitive there, since all real periods factor through $\Gam$.
Normalize the primitive at $x_*$ and only then restrict it
to a neighbourhood of $\{L\le c\log(1/s)\}$, with $c<c'$.
Its deck increments are the periods of $\widetilde\omega_j$.
The periods on a fixed basis are bounded, since the basis
can be represented by finitely many loops in the compact
part. A path from $\pi x_*$ to $\pi x$ may be taken in this
part with bounded length, followed if necessary by a normal
segment. The integral of $\widetilde\omega_j$ along it is
$O(L_D(\pi x))$ by the bound $|\omega_j|\le C/\delta$. The
$v_l$ stay bounded on its lift starting at $x_*$, since
$dv_l$ is bounded. Hence the deck transformation taking the
endpoint to $x$ has length $O(1+\sum_l|v_l(x)|)$ in a fixed
basis. This proves $|p_j(x)|\le C L(x)$.

On compact subsets $\pi^*\omega_j$ converges smoothly to
$d\log A$, as observed before Lemma~\ref{flatconn}.
Since $p_j(x_*)=\log A(x_*)=0$, integration along compact
paths and \eqref{dp} give the stated convergence.
\end{proof}

We can now specify the displacement. Its direction is $i$
times the outward normal, so the real translation has zero
first variation of depth. The factor $e^{p_j}$ is chosen to
cancel the normal component of the antiholomorphic derivatives
up to a small error. In the coordinates of $\pi$ put
\begin{equation}\label{approxfield}
   E_j(x)=i e^{p_j(x)}\nu(y)^*,\qquad
   W_j(x)=s(d\varphi_{\pi x})^{-1}E_j(x).
\end{equation}
The vector $E_j$ depends on $x$. To estimate the effect of this
dependence in the image coordinates we need the real differential
$D E_j$ multiplied on the right by $(d\varphi)^{-1}$. We claim that
\begin{equation}\label{scaledE}
        \|s\,D E_j(x)(d\varphi_{\pi x})^{-1}\|
                          \le C s^\epsilon e^{CL}.
\end{equation}
In fact $s\|(d\varphi_{\pi x})^{-1}\|\le e^{CL}$ by
Lemma~\ref{polyscale} and the ball estimate for the inverse.
The derivatives of $\nu(\varphi z)^*$ factor through
the real differential of $\varphi$. The same holds for
$\omega_j$, which is the pullback by $\varphi$ of a smooth
form near $\partial D$. In each case the factor left over
after differentiating $E_j$ is $O(e^{CL})$. Only the error
term in \eqref{dp} remains. It is $O(s^\epsilon e^{CL})$
before multiplication by $s(d\varphi)^{-1}$.

Although $E_j$ need not be holomorphic, the normal component
of its $\bar\partial$ derivative is small. Along the remaining
directions the matrix $s(d\varphi)^{-1}$ is itself small.

\begin{lem}\label{nearhol}
On the above range we have
\[
       W_j=O(e^{CL}),\qquad
       \bar\partial W_j=O(s^\epsilon e^{CL}).
\]
Moreover $|DW_j|=O(e^{CL})$ and $W_j\to V$ locally uniformly.
For $J_j=\det d\varphi$ one has
\begin{equation}\label{qpiola}
       \diver W_j+W_j(\log J_j)=O(s^\epsilon e^{CL}),
\end{equation}
where $\diver$ takes the complex derivatives also for
smooth fields.
\end{lem}
\begin{proof}
The bounds on $W_j$ and its first derivatives follow from
\eqref{approxfield}, \eqref{dp} and Cauchy's estimates for
$s(d\varphi)^{-1}$ on balls of radius comparable to $\delta(z)$.
On a unit complex tangent vector to the
level of $\rho$ at $y$, this matrix has norm at most
$Cs/\sqrt{\delta(y)}$, by applying the Cauchy estimate to
$\varphi^{-1}$ on a tangential disc of radius
$c'\sqrt{\delta(y)}$. This is $O(\sqrt s\,e^{CL})$ by
Lemma~\ref{polyscale}. Now
$\nu(y) E_j=i e^{p_j}$ and
$\bar\partial(\nu(y))=\omega_j^{0,1}\nu(y)+O(s^\epsilon e^{CL})$.
Thus $\nu(y)\bar\partial E_j=O(s^\epsilon e^{CL})$ by
\eqref{dp}. Apply the tangential bound to the kernel of
$\nu(y)$ and the ball bound to its complement. This proves
the estimate for $\bar\partial W_j$.

On compact sets $\nu(y)(E_j-E)\to0$ for the local frames
of Lemma~\ref{frames}. The same two estimates and
differentiation of the shifts of Lemma~\ref{group} give
$W_j\to V$ locally uniformly. Finally apply the Wirtinger derivatives
$\partial_{z_k}$ to $d\varphi\, W_j=s E_j$.
By symmetry of the second derivatives of $\varphi$, taking
the trace after multiplication by $(d\varphi)^{-1}$ gives
\[
  \diver W_j+W_j(\log J_j)
          =s\operatorname{tr}\big((\partial E_j)(d\varphi)^{-1}\big).
\]
The matrix inside the trace, multiplied by $s$, is the
complex linear part of the real differential in \eqref{scaledE}.
This proves \eqref{qpiola}.
\end{proof}

\section{Holomorphic approximation and the time maps}\label{expanding}

Solving a $\bar\partial$ equation will give holomorphic fields
close to $W_j$ on large subsets of $X$. To compare Bergman
kernels we need the real flow of each new field for a fixed
interval, say $[-1,1]$, on a set which grows with $j$.
A direct comparison of solutions introduces an exponential
in $\sup |DW_j|$, which may itself grow exponentially in $L$.

There is a way to avoid this loss. If $E_j$ were constant,
the solution would be
$\varphi^{-1}(\varphi z+stE_j)$. Use this expression with
$E_j$ evaluated at the initial point. It gives a family of
local changes of variables in which the new equation has
small right hand side. We shall need estimates both for these
paths and for their differentials with respect to the initial
point.

First we choose an exhaustion on which the estimates of
the preceding section apply. On $D$ we can use the sets
$\{u_D>r\}$, where $u_D$ is smooth, positive, strictly
plurisuperharmonic and comparable to $\delta^\eta$ for some
$\eta>0$. Such a function exists by Diederich and Forn\ae ss
\cite[Theorem~1]{DF}. On $X$ we also have to bound the $v_l$.
Recall the holomorphic functions $F_l$ of
Section~\ref{regularity}. For sufficiently small fixed
$\sigma>0$ the positive pluriharmonic functions
\[
          h_l=\re(1/\cosh(\sigma F_l))
                      \asymp \exp(-\sigma|v_l|)
\]
are defined on $X$, since the imaginary parts of $F_l$
are bounded. To take a smooth minimum while preserving
plurisuperharmonicity we put
\[
       u=\left((u_D\circ\pi)^{-1}+\sum_l h_l^{-1}\right)^{-1},
       \qquad X_r=\{x\in X:u(x)>r\}.
\]
The function $(t_0,\ldots,t_b)\mapsto(\sum t_l^{-1})^{-1}$
on the positive orthant is concave by Cauchy--Schwarz and
has positive partial derivatives. Thus $u$ is strictly
plurisuperharmonic, the strict inequality coming from $u_D$.
The sets $X_r$ are relatively compact. Indeed their projections
lie in $\{u_D>r\}\Subset D$, and the bounds on the $v_l$ allow
only finitely many sheets over the chosen charts.
The function $u$ is comparable to the minimum of $u_D\circ\pi$
and the $h_l$. Thus $\log(1/u)$ differs by
a bounded amount from the maximum of
$\eta\log(M/\delta(\pi x))$ and the $\sigma|v_l(x)|$.
After multiplication of $u$ by a small constant,
\begin{equation}\label{Lbounds}
            c_0 L(x)\le\log(1/u(x))\le C_0 L(x).
\end{equation}
When smooth boundary is required we take regular values of
$u$, changing a threshold by a factor of at most two.

\begin{lem}\label{pathest}
For real $|t|\le1$ let $P_t(x)$ be the lift, starting at $x$,
of
\[
        \varphi^{-1}\big(y+st E_j(x)\big),\qquad
                  y=\varphi(\pi x).
\]
On $L(x)\le c\log(1/s)$ these maps are defined and satisfy
\begin{align}
  L(P_t x)&\le C L(x),\qquad
             \|(DP_t(x))^{-1}\|\le e^{C L(x)},\label{pathsize}\\
  |\partial_t P_t(x)-W_j(P_t x)|
                 &\le C s^\epsilon e^{C L(x)}.\label{pathfield}
\end{align}
Here the inverse differential is taken over $\R$.
\end{lem}
\begin{proof}
Write $L=L(x)$. The translation has a holomorphic dependence
on time for fixed $x$. To estimate the depth at a real time
$t$, we shall join $0$ to $t$ by a path in the upper half-plane.
This is useful because the available radius increases with
the height of the path.

First define $P_\zeta x$ on the simply connected set
$|\zeta|<4$, $\im\zeta>-r$, with
$r=e^{-C_1L}<1/8$. Indeed Taylor expansion of signed distance
gives
\[
  \delta(y)+s e^{p_j(x)}\im\zeta+O(s^2 e^{CL})
\]
for the shifted depth. By Lemma~\ref{polyscale} this is at
least $s e^{-C_2L}$, choosing $C_1$ large and then $c$
small. The lifts give a holomorphic map of this parameter
domain into $X$ for fixed $x$.

The function $\zeta\mapsto u(P_\zeta x)$ is positive and
superharmonic. By the Cauchy estimate on $|\zeta|<r$ the
projection $\pi P_\zeta x$ stays within $\delta(\pi x)/2$
of $\pi x$ for $|\zeta|\le c_2r\delta(\pi x)$. The lift
stays in the same local chart. Thus \eqref{Lbounds} gives
$u(P_\zeta x)\ge e^{-C_3L}$ on this smaller disc.

Follow the three segments from $0$ to $i$, from $i$ to $t+i$
and from $t+i$ to $t$. At height $h$ the parameter domain
contains the disc of radius $(r+h)/2$ about the point of
the path. Take steps of length $(r+h)/32$, shortening only
the last step on each segment. The number of steps is
$O(1+\log(1/r))=O(L)$. A lower bound on the disc of radius
$(r+h)/16$ passes to the corresponding disc at the next
centre with the loss of a fixed factor. Indeed, at each
point of the latter disc the disc of radius $(r+h)/3$
contains the former one and lies in the parameter domain,
so we can apply the area mean inequality there. At the first
step the smaller initial disc costs at most an additional
factor $C\delta(\pi x)^{-2}$. We obtain
$u(P_t x)\ge e^{-C_4L}$, which gives the first assertion
of \eqref{pathsize}.

To estimate the inverse differential, first vary the initial
point while keeping the vector $E_j(x)$ fixed. The resulting
map is holomorphic with local inverse
\[
                z'\longmapsto
           \varphi^{-1}(\varphi(z')-st E_j(x)).
\]
We show that this formula holds on a ball of radius
$e^{-C L}$ about $\pi P_t x$. On the ball of radius
$\delta(\pi P_t x)/2$ about that point we have
$L_D(z')\le C L$ by the bound just proved. Thus
Lemma~\ref{polyscale} gives
$\delta(\varphi(z'))\ge s e^{-C_5 L}$ on this ball.
Given $C_6>0$, Cauchy's estimate allows us to reduce the
radius to $e^{-C_7 L}$ so that
\[
           |\varphi(z')-(y+stE_j(x))|\le e^{-C_6 L} .
\]
The constant $C_5$ has already been fixed. The displacement
$-stE_j(x)$ is real tangent at $y$ to the level surface of
$\rho$. In Taylor's formula at $\varphi(z')$ we may therefore
subtract $d\rho_y$ from the linear term. As
$|\varphi(z')-y|\le e^{-C_6 L}+Cs e^{CL}$, the loss in depth
for the reverse translation is at most
\[
       Cs e^{CL}\big(e^{-C_6 L}+s e^{CL}\big).
\]
Choose $C_6$ sufficiently large and then decrease $c$ to make
this less than $\tfrac12 s e^{-C_5L}$. The inverse is defined on the reduced ball, and Cauchy's
estimate bounds its differential at the centre by $e^{C_8L}$.

Write $D_0=d\varphi_{\pi x}$, $D_t=d\varphi_{\pi P_t x}$.
The full differential is
\[
         DP_t=D_t^{-1}D_0(I+stD_0^{-1} DE_j).
\]
We have just estimated the inverse of $D_t^{-1}D_0$.
In the second factor the order of the matrices is important.
By \eqref{scaledE}, $I+st DE_j D_0^{-1}$ has inverse of
norm at most two. Hence $(I+stD_0^{-1} DE_j)^{-1}$ equals
\[
    I-stD_0^{-1}(I+st DE_j D_0^{-1})^{-1} DE_j ,
\]
of norm $O(e^{CL})$ by the ball estimate and the derivative
bounds for $E_j$. This proves \eqref{pathsize}.

Finally decrease $c$ so that \eqref{scaledE} holds along
the path, using $L(P_t x)\le CL(x)$. Since
$\partial_t P_t=sD_t^{-1}E_j(x)$, we have
\[
      \partial_t(E_j(P_t x))
        =sDE_j(P_t x)D_t^{-1}E_j(x)=O(s^\epsilon e^{CL}).
\]
Integrating and using the bound on $sD_t^{-1}$ now gives
\eqref{pathfield}.
\end{proof}

\begin{lem}\label{shortflow}
There exist holomorphic vector fields $\widetilde W_j$ on
open subsets of $X$ eventually containing each compact subset,
and a fixed $\lambda>0$, such that on compact subsets
\[
             \|\widetilde W_j-W_j\|_{C^0}=O(s^\epsilon).
\]
Their real time maps $\Psi_t$ are defined on $X_{s^\lambda}$
for $|t|\le1$ and are injective holomorphic maps into $X$.
\end{lem}
\begin{proof}
Write $H_s=\log(1/s)$. We distinguish three sets. On
$X_{r_j}$, where $r_j\asymp s^a$, we solve the $\bar\partial$
equation in $L^2$. We pass to a uniform estimate on
$\{L\le c_1 H_s\}$. Finally we choose
$\lambda$ so that paths starting in $X_{s^\lambda}$ remain
in this smaller set. Thus the constants will be chosen in
the order $a,c_1,\lambda$.

\smallskip
\noindent\textit{Solution of the $\bar\partial$ equation.}
By \eqref{Lbounds}, $L\le (a/c_0)H_s$ on $X_{s^a}$. Fix
$a>0$ so small that Lemma~\ref{nearhol} applies there with
$|\bar\partial W_j|\le Cs^{\epsilon_0}$ for some fixed
$\epsilon_0>0$. Choose a regular value $r_j\in[s^a,2s^a]$.
In the finite family of charts of Section~\ref{regularity}
the number of translates meeting $X_{r_j}$ is
$O((1+H_s)^b)$ by the bounds on the $v_l$. In particular
this bounds the volume as well.

We solve $\bar\partial h_j=\bar\partial W_j$ componentwise on
$X_{r_j}$ with
\[
 \|h_j\|_2\le C\|\bar\partial W_j\|_2
       \le C s^{\epsilon_0}(1+H_s)^{b/2}
       \le C' s^{\epsilon_0/2}.
\]
Here and below we use the flat metric and volume pulled
back by $\pi$. The basic estimate with weight $|\pi|^2$
has a uniform constant. The weight is bounded, its complex Hessian is the
identity in the projected coordinates and the boundary Levi
term is nonnegative. For a closed $(0,1)$-form in the domain
of the weighted adjoint, this estimates the weighted norm
by that of its adjoint image. Pairing with the closed datum
defines a bounded functional on these adjoint images. Orthogonal
projection of an arbitrary form in the adjoint domain onto
$\ker\bar\partial$ leaves its adjoint image unchanged, since
the range from functions is contained in this kernel.
Extension and representation give the asserted solution.
For the weighted identity and graph norm density see
\cite[Theorems~2.3 and~2.4]{MV}. The transition maps in
the flat charts are identities. Hence the integration by
parts giving the identity works on the covering, and the
local approximations for density may be combined by a
partition of unity on each fixed smooth member of the
exhaustion.

\smallskip
\noindent\textit{Interior estimates.}
Put $\widetilde W_j=W_j-h_j$, using its holomorphic
representative. Around $x$, with $L=L(x)$, take a lifted
ball of radius $e^{-C L}$. It satisfies $L(y)\le C'L$
at each of its points $y$,
by the definition of $L$ and the bounded derivatives of the
$v_l$. Choose $c_1>0$ with $C_0 C' c_1<a/2$. For
$L\le c_1 H_s$ the ball is contained in $X_{r_j}$ for large
$j$. By Lemma~\ref{nearhol} we can fix $B\ge C$ so that
$|DW_j|\le e^{BL}$ throughout this ball.

For $0<\tau<e^{-BL}$ let $B_\tau$ be the concentric ball
of radius $\tau$. By the mean value formula for
$\widetilde W_j$,
\[
  h_j(x)=\frac{1}{|B_\tau|}\int_{B_\tau}
            \big(h_j(y)+W_j(x)-W_j(y)\big)\,dV(y).
\]
Cauchy--Schwarz and the preceding estimates give
\[
 |h_j(x)|\le C\tau^{-n}s^{\epsilon_0/2}+C\tau e^{BL}.
\]
Take $\theta=\epsilon_0/(4(n+1))$ and decrease $c_1$ so that
$Bc_1<\theta/2$. We can then take $\tau=s^\theta$, obtaining
$|h_j(x)|=O(s^{\theta/2})$ uniformly for $L\le c_1H_s$.

\smallskip
\noindent\textit{Existence for both signs of real time.}
If $P_t$ were the flow of $\widetilde W_j$, a trajectory
would have the form $P_t(z(t))$ with $z(t)$ constant.
For $x\in X_{s^\lambda}$ we use the same expression and
allow $z(t)$ to vary. By the chain rule its equation in
real coordinates is
\[
 z'(t)=(DP_t(z(t)))^{-1}
      \big\{\widetilde W_j(P_t(z(t)))-(\partial_t P_t)(z(t))\big\},
             \qquad z(0)=x .
\]
We need only local invertibility of $P_t$. Fix constants
$C_3,C_4$ so that on the ball of radius $e^{-C_3 L(x)}$
about $x$ we have $L(z)\le C_4L(x)$ and $L(P_t z)\le C_4L(x)$,
provided $L(x)\le c' H_s$ with $c'$ sufficiently small.
This follows from the preceding ball estimate and
Lemma~\ref{pathest}. Decrease $c_1$ to be smaller than $c'$.
Take $0<\lambda<a$ with
$C_4\lambda/c_0<c_1$. Since $L(x)\le(\lambda/c_0)H_s$,
the estimates just obtained apply at every $P_t z$.
By \eqref{pathsize}, \eqref{pathfield} and the approximation,
the right hand side is bounded on this ball for $|t|\le1$ by
\[
                   C s^{\epsilon_2}e^{C_2 L(x)}
\]
with $\epsilon_2>0$ and $C_2$ independent of $\lambda$.
Finally decrease $\lambda$ so that
$(C_2+C_3)\lambda/c_0<\epsilon_2/2$. The equation is smooth
for each $j$ and for large $j$ the speed is less than half
the radius. Thus the solution remains in the ball for
$-1\le t\le1$. Its image by $P_t$ solves the holomorphic
field equation. Holomorphic dependence on the initial point
and uniqueness, also backwards along each trajectory,
give the assertion about the time maps.
\end{proof}

\section{The Bergman metric of the covering}\label{berg}

The maps $\Psi_t$ of Lemma~\ref{shortflow} are injective
on $X_{s^\lambda}$. Pulling back holomorphic forms of top
degree therefore relates the Bergman kernel of $X$ to that
of $X_{s^\lambda}$. In the next section we shall differentiate
this comparison at $t=0$. For this we need an estimate for
the difference of the kernels as the domains increase to $X$.
We also need completeness of the Bergman metric on $X$ in
order to integrate its Killing fields for all real times.

Use $\pi^*(dz_1\wedge\cdots\wedge dz_n)$ to identify holomorphic
forms of top degree with their coefficient functions. Write $K_\Omega$ for the diagonal
Bergman kernel of an open set $\Omega\subset X$ and
$b_\Omega$ for its metric, with
$b_\Omega^2=\partial\bar\partial\log K_\Omega$ in Hermitian
matrix notation. The form with coefficient $g$ of
Section~\ref{regularity} is square integrable and nowhere
zero, so $K_X>0$. By Section~\ref{expanding}, $-u$ is a
strictly plurisubharmonic exhaustion of $X$ with values in
$[-1,0)$. Thus $X$ is hyperconvex and its Bergman metric
is complete by Chen's theorem \cite[Theorem~1]{ChenHyp}.

To compare $K_{X_r}$ with $K_X$ we cut off an extremal
function for the smaller set and project it onto the Bergman
space of $X$. The projection does not increase its norm.
To see that its value changes little at a fixed point, we
use a form of Berndtsson's weighted estimate for the canonical
solution. See \cite[Theorem~2.2]{Chen}
for the estimate on bounded pseudoconvex domains. We give
the argument on the covering.

\begin{lem}\label{bapprox}
On every fixed compact subset of $X$,
\[
                     0\le K_{X_r}-K_X\le C r^{1/4}
\]
for all sufficiently small $r>0$.
\end{lem}
\begin{proof}
Let $\|f\|_{L^2(X_r)}\le1$ with $f$ holomorphic.
Put $h=\kappa(u/r)f$ on $X_r$ and zero elsewhere, with
$0\le\kappa\le1$ smooth, zero up to $5/4$ and one from
$2$ on. The derivative $v=\bar\partial h$ is supported
where $u$ is comparable to $r$. We choose $q=\sqrt u$ so
that the positive matrix $H=-\partial\bar\partial q$ controls
the derivative of the cutoff. Indeed $-\partial\bar\partial u$
is positive, whence
\[
         H\ge(q/4)\,\partial\log u\otimes\bar\partial\log u .
\]
For $w=h-P_Xh$, where $P_X$ is the orthogonal Bergman
projection, we claim
\begin{equation}\label{weighted}
   \int_X q|w|^2\le\int_X q^2 |v|_{H}^2\le C r^{1/2},
\end{equation}
where the norm on covectors uses the inverse matrix.
Indeed $v$ is a bounded multiple of $f\bar\partial\log u$
on $5r/4\le u\le2r$ and vanishes elsewhere. The Hessian
bound gives $q^2|v|_H^2\le Cq|f|^2$ there, proving the last
inequality.

To see the first inequality start on a relatively compact
smooth strongly pseudoconvex member $\Omega$ of the exhaustion
by the $X_t$, containing the support of $h$.
Put $w=h-P_\Omega h$ for this calculation.
The estimate with weight $|\pi|^2$ in
Lemma~\ref{shortflow} gives closed range for $\bar\partial$
on functions, also in the equivalent unweighted norms. The
unweighted adjoint therefore has range $(\ker\bar\partial)^\perp$
in $L^2(\Omega)$. Write $w=\bar\partial^*\alpha$, taking
$\bar\partial\alpha=0$ by projecting the representing
form onto the kernel on $(0,1)$-forms as before.
All integrals in the next computation are over
$\Omega$. Set
\[
  I=\int q|w|^2,\qquad
  B_\alpha=\sum_k q_{z_k}\alpha_k,\qquad
  T=\re\int w\overline{B_\alpha}.
\]
Integrating by parts and using $\bar\partial w=v$ gives
\[
 I=\re\langle qw,\bar\partial^*\alpha\rangle
   =\re\langle qv,\alpha\rangle+T .
\]
To eliminate $T$ we use the basic identity with weight
$-\log q$. Its curvature satisfies
\[
 q\,\partial\bar\partial(-\log q)
     =H+q^{-1}\partial q\otimes\bar\partial q .
\]
The weighted basic identity gives
\[
  \int q\big(|\bar\partial^*\alpha-B_\alpha/q|^2
                      +|\bar\partial\alpha|^2\big)
        \ge\int H(\alpha,\alpha)+\int |B_\alpha|^2/q .
\]
Indeed the weighted adjoint is
$\bar\partial^*\alpha-B_\alpha/q$, and the terms omitted
are the nonnegative derivative and boundary Levi terms.
Here form components are identified with vectors by the
flat metric. The justification by graph norm approximation
is the same as in Lemma~\ref{shortflow}, since $q$ and
$q^{-1}$ are smooth and bounded on this fixed closure.
Expanding the square, cancelling $\int |B_\alpha|^2/q$
and using $\bar\partial\alpha=0$ gives
\[
             I\ge\int H(\alpha,\alpha)+2T .
\]

Substitute $T=I-\re\langle qv,\alpha\rangle$ and complete
the square to obtain
\[
 I\le 2\re\langle qv,\alpha\rangle-\int H(\alpha,\alpha)
                    \le \int q^2 |v|_H^2 .
\]
As $\Omega$ increases to $X$, the solutions $h-P_\Omega h$
extended by zero have unweighted norms at most $\|h\|_2$.
Every weak limit solves $\bar\partial w=v$ on $X$ and
is orthogonal to its Bergman space, since each Bergman
function on $X$ restricts to one on $\Omega$. This identifies
the limit as $h-P_Xh$. Weak lower semicontinuity gives
\eqref{weighted}.

On a neighbourhood of a fixed compact subset $w$ is
holomorphic for small $r$. Since $q$ is bounded below by
a positive constant there, the mean inequality on slightly
larger compact sets gives $|w|\le C r^{1/4}$. As
$\|P_X h\|_2\le1$, we obtain
$\sqrt{K_{X_r}}\le\sqrt{K_X}+C r^{1/4}$. Monotonicity and
local boundedness of $K_X$ finish the proof.
\end{proof}

\section{Approximation by complete vector fields}\label{projection}

The Bergman metric provides a linear equation for complete
fields. A holomorphic field generating automorphisms is a
Killing field. Conversely a holomorphic Killing field on a
complete Riemannian manifold has complete real flow.
We shall use the comparison of kernels to show that the
Killing equation holds for $\widetilde W_j$ up to an error
of order $s^\epsilon$. Since a Killing field is determined
by its first jet, it will suffice to correct finitely many
numbers. We must take account of continuation around loops
both in constructing the global field on $X$ and in passing
from $X$ to $D$.

Write $\mathfrak g$ for the real Lie algebra of $\Aut(D)$,
identified with the holomorphic fields on $D$ with complete
real flow by
Cartan's theorem \cite{Cartan}. In estimates on compact
subsets the constant may depend on the compact set. The
positive exponent of $s$ will be decreased a finite number
of times, independently of that set.

\begin{thm}\label{globalfields}
Let $D\Subset\C^n$ be pseudoconvex with $C^\infty$ boundary.
Let $\pi:X\to D$, $\varphi_j$, $V$ and $\chi$ be as in
Section~\ref{construction} and let $W_j$ be the fields
of \eqref{approxfield}. If $\chi=1$, there exist $\epsilon>0$
and $Y_j\in\mathfrak g$ such that, in the coordinates of $\pi$,
on every fixed compact subset of $X$,
\[
                     \|Y_j-W_j\|_{C^0}=O(s^\epsilon).
\]
In particular $Y_j\to V$ in $\mathfrak g$.
\end{thm}
\begin{proof}
\noindent\textit{The metric estimate.}
Take the fields $\widetilde W_j$ of Lemma~\ref{shortflow}
and let $r=s^\lambda$. For their time maps one has
\[
  K_X(\Psi_t x)|\det d\Psi_t(x)|^2\le K_{X_r}(x),
                               \qquad |t|\le1,\quad x\in X_r .
\]
Indeed the pullback of a square integrable holomorphic top
form by an injective map has no greater norm. This gives
only an upper bound. We can nevertheless estimate the
derivative at zero from both sides since the maps exist
for both signs of $t$. Write
\[
     \Phi_j(t,x)=\log K_X(\Psi_t x)+\log|\det d\Psi_t(x)|^2 .
\]
On each fixed compact set $K_X$ has positive minimum.
Hence Lemma~\ref{bapprox} gives
$\Phi_j(t,x)-\Phi_j(0,x)\le Cr^{1/4}$ there. By
Lemmas~\ref{nearhol} and~\ref{shortflow}, $\widetilde W_j$
is uniformly bounded on a larger compact neighbourhood.
Cauchy's estimates therefore give uniform bounds for its
derivatives of any fixed order on a smaller neighbourhood.
For small times independent of $j$ the trajectories stay
in this neighbourhood, so $\partial_t^2\Phi_j$ is uniformly
bounded on the original compact set. Taylor's formula at
$t$ and $-t$ gives, for small $t>0$,
\[
 \left|\partial_t \Phi_j(0,x)\right|
                  \le C\big(r^{1/4}/t+t\big).
\]
Taking $t=r^{1/8}$ we obtain
\[
   \partial_t \Phi_j(0,x)
        =2\re(\widetilde W_j\log K_X+\diver\widetilde W_j)
        =O(r^{1/8}).
\]
We need three derivatives of this estimate. Since the
expression has uniformly bounded $C^6$ norm on larger
compact sets, its Taylor polynomial of degree five on a
ball of radius $r^{1/48}$ has supremum $O(r^{1/8})$.
Rescaling gives a $C^3$ bound $O(r^{1/16})$ at the centre.
Applying $\partial\bar\partial$ kills the real part of the
holomorphic divergence. Thus for the underlying real fields
$R_j$ and the real Bergman metric $g_X$,
\begin{equation}\label{nearK}
                  \|\mathcal L_{R_j}g_X\|_{C^1}=O(s^\epsilon)
\end{equation}
on compacta. Here the flow is holomorphic, so the derivative
of the pullback of the metric is computed by differentiating
the pulled back potential.

\smallskip
\noindent\textit{Passage to global Killing fields.}
Fix $a\in X$ and let $\nabla$ denote the Levi-Civita
connection. We recall how to transport the first jet of
a Killing field along a path. For a real field $R$ put
$H=\mathcal L_R g_X$. Lowering indices, consider
\[
          \nabla_i H_{jk}+\nabla_j H_{ik}-\nabla_k H_{ij},
     \qquad H_{ij}=\nabla_i R_j+\nabla_j R_i .
\]
Commuting the covariant derivatives gives $2\nabla_i\nabla_j
R_k$ plus a fixed linear curvature expression in $R$.
Thus there is a fixed curvature tensor $C$ such that
$\nabla(\nabla R)=C(R)$ for every Killing field. Along a
path $\gamma$ transport a pair $(v,A)$ by
\[
             \nabla_{\dot\gamma}v=A\dot\gamma,\qquad
             \nabla_{\dot\gamma} A=C(v)(\dot\gamma).
\]
For an arbitrary field the pair $(R,\nabla R)$ satisfies
the first equation exactly and the second with error at
most $C_1|\dot\gamma|\,|\nabla H|$ on compact sets.

Let $E=T_aX\oplus\operatorname{End}_{\R}(T_aX)$.
Which pairs at $a$ give global holomorphic Killing fields?
Transport a pair along every piecewise smooth loop at $a$
and require its return value to equal its initial value.
At the end of every path starting at $a$ also require
$H=0$ and $\mathcal L_R J=0$, where $J$ denotes the complex
structure. Both equations can be evaluated on the transported
pair since they involve only the first jet. These linear
conditions on $E$ are necessary and sufficient. Indeed the
loop conditions give path independence, hence a global smooth
parallel section. Its second component is the covariant
derivative of its first component. The two remaining equations
make that first component a holomorphic Killing field.

Although the family of paths is infinite, the scalar linear
conditions just obtained span a finite dimensional subspace
of $E^*$. Choose a basis from this family and let $Q$ have
the corresponding functionals as rows. Only finitely many
fixed loops and paths are now needed. For large $j$ they lie
in the domain of $R_j$. Write $w_j=(R_j,\nabla R_j)_a$.
Along each selected path the error in the transport equation
is $O(s^\epsilon)$ by \eqref{nearK}. By variation of constants
the transported pair therefore differs from the actual jet at
the endpoint by $O(s^\epsilon)$. At these endpoints
$\mathcal L_{R_j}J=0$ and \eqref{nearK} holds. Consequently
\[
    |Qw_j|=O(s^\epsilon),\qquad
    \operatorname{dist}(w_j,\ker Q)\le C|Qw_j| .
\]
The second inequality holds because $Q$ is fixed. Project
$w_j$ onto $\ker Q$ and take the corresponding global
holomorphic Killing field $Y'_j$. A second application of
variation of constants shows that its first jet differs
from that of $R_j$ by $O(s^\epsilon)$ on any compact set.
Indeed, paths to that set may be chosen with uniformly
bounded lengths and images in a larger compact set, by using
finitely many coordinate balls.

Every $Y'_j$ is complete. Its integral curves have constant
speed, and a curve with finite maximal time would have a
limit in $X$ by completeness of the Bergman metric.
Identifying real holomorphic fields with their complex
components, we have obtained fields $Y'_j$ in the finite
dimensional real space $\mathfrak k_X$ of holomorphic Killing
fields. By Lemma~\ref{shortflow},
\[
     \|Y'_j-W_j\|_{C^0}=O(s^\epsilon)
           \qquad\text{on each compact subset of } X .
\]

\smallskip
\noindent\textit{Descent to the base.}
The preceding construction suffices when $X=D$. In general,
the deck transformations multiply $W_j$ by constants tending
to one, and we must estimate the rate.

We use the following elementary observation, also useful in
the next section. Suppose $A$ is a fixed endomorphism of a
finite dimensional space, $\|v_j\|\asymp1$, $\lambda_j\to\lambda$
and $(A-\lambda_j I)v_j=O(s^\epsilon)$. Then $\lambda$ is
an eigenvalue and, if $m$ is its algebraic multiplicity,
\begin{equation}\label{eigestimate}
 |\lambda_j-\lambda|+\operatorname{dist}(v_j,\ker(A-\lambda I))
                      =O(s^{\epsilon/m}).
\end{equation}
Indeed, multiplying by the bounded adjugate gives
$|\det(A-\lambda_j I)|=O(s^\epsilon)$. Taking the limit and
factoring the determinant at $\lambda$ gives the estimate
for $\lambda_j-\lambda$. Apply the bounded inverse of
$A-\lambda I$ from its range to a fixed complement of its
kernel to obtain the second estimate.

Fix a closed coordinate ball $B\Subset X$ with nonempty
interior. The supremum over $B$ is a norm on $\mathfrak k_X$
by holomorphic uniqueness. In this norm $\|Y'_j\|\asymp1$,
since $Y'_j\to V$ locally uniformly by Lemma~\ref{nearhol}
and $V$ is nonzero. For a deck generator $\gamma$ the pullback
$A_\gamma=\gamma^*$ acts linearly on $\mathfrak k_X$, since
$\gamma$ is a Bergman isometry. By \eqref{inc} and
\eqref{approxfield}, $\gamma^*W_j=e^{\ell_j(\gamma)}W_j$
on $B$ for large $j$, and by Lemma~\ref{primitives}
$e^{\ell_j(\gamma)}\to\chi(\gamma)=1$. Comparing $Y'_j$
with $W_j$ on $B$ and $\gamma B$ therefore gives
\[
   \|(A_\gamma-e^{\ell_j(\gamma)}I)Y'_j\|=O(s^\epsilon).
\]
For a finite generating set $\mathcal S$ we obtain from
\eqref{eigestimate}, with a common $\epsilon'>0$,
\[
  (A_\gamma-I)Y'_j=O(s^{\epsilon'})
              \qquad (\gamma\in\mathcal S).
\]
Project onto the kernel of the fixed linear map
$Y\mapsto((A_\gamma-I)Y)_{\gamma\in\mathcal S}$. This changes
$Y'_j$ by $O(s^{\epsilon'})$ in $\mathfrak k_X$, hence
uniformly on each compact set. The resulting fields are
complete and invariant under the deck group. Their flows
descend to $D$, and the generators $Y_j\in\mathfrak g$ have
the asserted estimate. In either case $Y_j\to V$ locally
uniformly. The supremum on a closed interior ball of positive
radius is a norm on $\mathfrak g$, so convergence holds also
in this finite dimensional space.
\end{proof}

\section{Conjugation of the approximating fields}\label{lie}

We continue under the assumption that no field as in
Theorem~\ref{nilthm} has a boundary zero of trace zero,
including on the one-sheeted covering. Thus \eqref{notrace}
holds. By Lemma~\ref{trivial} we can apply
Theorem~\ref{globalfields} to any compactly divergent
sequence after passage to a subsequence.

Let $x\in D$ be fixed. Both the value and the divergence of
$(\varphi_j)_*Y_j$ at $\varphi_j x$ will tend to zero.
If $Y_j$ were fixed by this conjugation, the convergence
$Y_j\to V$ would give a zero with trace zero at $G(x)$.
We shall choose the sequence and correct the fields to recover
this argument.

By Lemma~\ref{allsmooth} each field in $\mathfrak g$ is smooth
up to the boundary and tangent there. The action of
$K=\Aut(D)^0$ on $\overline D$ is therefore smooth, since
products of flows of a basis give local coordinates at the
identity of $K$. We use no boundary regularity of an
automorphism in a different component. Convergence in any
norm on $\mathfrak g$ gives smooth convergence up to the
boundary.

Put $\operatorname{Ad}_\psi Y=\psi_*Y$ and $x_j=\varphi_j x$.
We claim that
\begin{equation}\label{smallpush}
 |(\operatorname{Ad}_{\varphi_j}Y_j)(x_j)|
   +|\diver(\operatorname{Ad}_{\varphi_j}Y_j)(x_j)|
                                          =O_x(s^\epsilon).
\end{equation}
The estimate persists, with a possibly smaller exponent, if
we replace $Y_j$ by $Y=Y_j+O(s^\eta)$ in $\mathfrak g$ for
any fixed $\eta>0$. Fix a ball $B\Subset D$ centred at
$x$ and work in one lift of a slightly larger ball. By
Theorem~\ref{globalfields} we have
$\|Z_j\|_{C^0(\overline B)}=O(s^\alpha)$ for $Z_j=Y-W_j$
and some $\alpha>0$. The estimate for the value follows
from $d\varphi_j W_j=s E_j$ and the local uniform bounds for
$E_j$ and $d\varphi_j$.

For the divergence set $J_j=\det d\varphi_j$ and write
\[
  D_j F=\diver F+F(\log J_j).
\]
The change of variables formula gives
$D_j Y=(\diver(\operatorname{Ad}_{\varphi_j}Y))\circ\varphi_j$.
This function is holomorphic.
Choose a smooth radial function $\eta_x$ of mass one about
$x$, nonnegative and compactly supported in $B$. Applying
the mean value formula and integrating by parts, we get
\[
 D_jY(x)=\int_B\eta_x D_jW_j\,dV
   -\sum_k\int_B(\partial_{z_k}\eta_x)Z_j^k\,dV
   +\int_B\eta_x Z_j(\log J_j)\,dV .
\]
On the larger ball, \eqref{scale} and the ball estimate
for the inverse give $|J_j|\ge c_xs^n$, while Cauchy's
inequality gives $|J_j|\le C_x$. The interior gradient estimate for
$\log |J_j|$ therefore gives
\[
  \sup_B |d\log J_j|\le C'_x(1+\log(1/s)).
\]
Together with \eqref{qpiola} this yields
\[
 |D_jY(x)|\le C''_x\big(s^\epsilon+
                 (1+\log(1/s))\|Z_j\|_{C^0(\overline B)}\big).
\]
The right hand side is bounded by a positive power of $s$ up
to a constant. This proves \eqref{smallpush} and its stability
under the indicated perturbations.

\subsection*{Noncompact identity component}
We shall take all the $\varphi_j$ to be powers of a
single $T\in K$. Their commutation with $T$ will imply that
$Y_j$ is almost an eigenvector of $\operatorname{Ad}_T$.
The trace condition \eqref{notrace} will force the limiting
eigenvalue to be one.

The Iwasawa--Mal'cev decomposition
\cite[Chapter~II, Theorem~5.11]{Osborn} expresses the connected
Lie group $K$ as a product of finitely many one-parameter
subgroups and a compact subgroup. Some one-parameter
subgroup $(S_t)$ must have noncompact closure, for otherwise
the product of the closures and the compact subgroup would
be compact and equal to $K$.

For $T=S_1$ the positive powers are not relatively compact,
since otherwise the same holds for all integer powers and
then for the whole flow. Take positive powers
$\varphi_j=T^{m_j}$ escaping compact subsets and apply the
preceding constructions, keeping the resulting subsequence.
The automorphism $T$ extends smoothly with smooth inverse.
Near the boundary write
\[
                  \rho\circ T=a\rho,\qquad a>0
\]
with smooth $a$. Thus, writing $\nu=2\partial\rho$,
\[
      \nu(Ty)dT_y=a(y)\nu(y)+O(\delta(y)).
\]
To compare $T_*W_j$ and $W_j$ it suffices to compare the
normal components of their transverse vectors. As $V\ne0$,
we can choose a ball $B_1\Subset D$ on which one component
of $V(Tx)$ is bounded away from zero. Let $x$ vary in this
ball and choose local lifts of $x$ and $Tx$, denoted by
$\tilde x$ and $\widetilde{Tx}$. For $y=\varphi_j x$ put
\[
        c_j(x)=a(y)\exp(p_j(\tilde x)-p_j(\widetilde{Tx})).
\]
These numbers are positive and bounded above and away from
zero. Since $Ty=\varphi_j Tx$, our choice gives
\[
 \nu(Ty)\big(dT_yE_j(\tilde x)-c_j(x)E_j(\widetilde{Tx})\big)
  =i a(y)e^{p_j(\tilde x)}
     -i c_j(x)e^{p_j(\widetilde{Tx})}+O(\delta(y))
  =O(\delta(y)).
\]
The vector in parentheses is bounded. Upon multiplication
by $s(d\varphi_j|_{Tx})^{-1}$ its norm is bounded by the
sum of the normal and tangential contributions from
Lemma~\ref{nearhol}, namely
\[
    Cs\,\frac{\delta(y)}{\delta(Ty)}
                    +\frac{Cs}{\sqrt{\delta(Ty)}}=O(\sqrt s)
\]
by smooth invertibility of $T$ up to the boundary and
\eqref{scale} on $T(\overline B_1)$. Commuting the
differentials and using Theorem~\ref{globalfields} gives
\[
         dT_xY_j(x)-c_j(x)Y_j(Tx)=O(s^\epsilon)
                                      \qquad(x\in B_1).
\]
Divide the chosen component of $dT_x Y_j(x)$ by the same
component of $Y_j(Tx)$. The resulting holomorphic functions
have imaginary parts $O(s^\epsilon)$. On a smaller ball
their differentials are $O(s^\epsilon)$ by the interior
gradient estimate and the Cauchy--Riemann equations. Hence
$c_j(x)$ may be replaced there by a constant $c_j>0$
at this cost. The supremum over the image of the smaller
ball is a norm on $\mathfrak g$. Consequently, for
$A_T=\operatorname{Ad}_T$,
\[
              (A_T-c_j I)Y_j=O(s^\epsilon).
\]

Passing to a subsequence, let $c_j\to c>0$. Then
$A_T V=cV$. To determine $c$, take a zero $p$ of $V$
in $\overline D$. Such a zero exists since
$|V(T_{it}x)|\le C/t$ by Cauchy's estimate, where $T_\zeta$
denotes the complex flow of $V$. At $p$,
\[
              \diver V(Tp)=c^{-1}\diver V(p)
\]
by conjugating the differential there, also at the boundary
by smoothness. The zero set is invariant. Iteration with
both signs, boundedness and \eqref{notrace} force $c=1$.
Since $Y_j\to V\ne0$, \eqref{eigestimate} gives fields
$H_j\in\ker(A_T-I)$ with $H_j=Y_j+O(s^{\epsilon'})$ for
some $\epsilon'>0$. These fields are fixed by
$\operatorname{Ad}_{\varphi_j}$. By \eqref{smallpush},
$H_j(x_j)\to0$ and $\diver H_j(x_j)\to0$. But $H_j\to V$
smoothly on $\overline D$ and $x_j\to G(x)\in\partial D$.
This contradicts \eqref{notrace}.

\subsection*{Compact identity component}
In this case take any compactly divergent sequence.
The conjugating maps may lie in different components.
We shall find an invariant subspace on which the adjoint
actions and their inverses are uniformly bounded. The
corresponding bounds on the quotient will allow us to move
$Y_j$ into this subspace with an error small enough to apply
\eqref{smallpush}. For this we need the value of a field at
any one point to control its class in the quotient.

Average a smooth Riemannian metric on $\overline D$ over $K$.
Put
\[
  \mathfrak g_y=\{Y\in\mathfrak g:Y(y)=0\},\qquad
  \mathfrak h=\operatorname{span}_{\R}
                 \bigcup_{y\in D}\mathfrak g_y .
\]
This subspace is invariant under $\operatorname{Ad}_\psi$
for every $\psi\in\Aut(D)$, by the definition using interior
points. It contains $\mathfrak g_y$ for boundary points too.
Indeed the inward normal exponential map of the invariant
metric is equivariant, and identifies the stabilizer at a
boundary point with the stabilizer at a nearby point on its
inward normal.

We first bound the restriction of the adjoint action to
$\mathfrak h$. Every $Y\in\mathfrak g$ is a Killing field
for the averaged metric, and we have uniformly in
$y\in\overline D$,
\[
              \|Y\|\le C(|Y(y)|+|dY_y|).
\]
In fact a Killing field with zero first jet vanishes by
uniqueness along geodesics. At a boundary point one may use
an open set of inward geodesics. Compactness of the unit
sphere and of $\overline D$ gives the estimate. Now choose
a basis of $\mathfrak h$ consisting of fields $Y$ each
vanishing at some interior point $y$. For any $\psi$ the
field $\psi_*Y$ vanishes at $\psi y$ and its differential
there is conjugate to $dY_y$. Both differentials are skew
with respect to the respective invariant inner products.
Their squared Hilbert--Schmidt norms are the same, being
minus the real trace of their squares. The metric is
uniformly comparable to the Euclidean metric on $\overline D$.
Applying the jet bound to the images of the basis proves
the assertion, which applies equally to inverses.

We also have
\begin{equation}\label{quot}
       \|Y+\mathfrak h\|_{\mathfrak g/\mathfrak h}
                      \le C |Y(y)|,\qquad y\in\overline D .
\end{equation}
For fixed $y$ this follows from $\mathfrak g_y\subset\mathfrak h$
by finite dimensionality. The bound is uniform along $Ky$ by
compactness of $K$ and equivariance. To preserve uniformity
where the dimension of the stabilizer changes, take a small
invariant tubular neighbourhood of an interior orbit and
the smooth equivariant projection $P$ to that orbit. Then
\[
       \|Y+\mathfrak h\|\le C |Y(Pz)|=C|dP_z Y(z)|
                          \le C' |Y(z)|
\]
on a smaller neighbourhood. At a boundary orbit first project
along the inward normals and then use the same construction
within the boundary. A finite cover proves \eqref{quot}.

For arbitrary $\psi\in\Aut(D)$ and fixed $x\in D$ this gives
\[
   \|\psi_*Y+\mathfrak h\|\le C|d\psi_x Y(x)|\le C_x\|Y\|
\]
by boundedness of $D$ and Cauchy's estimate. Taking the
infimum over representatives gives uniform boundedness
of the quotient action, again including its inverse.

Applying this inverse bound and then \eqref{quot} at $x_j$,
we obtain by \eqref{smallpush}
\[
 \operatorname{dist}(Y_j,\mathfrak h)
 \le C\|(\varphi_j)_*Y_j+\mathfrak h\|
 \le C'|((\varphi_j)_*Y_j)(x_j)|=O(s^\epsilon).
\]
Choose $H_j\in\mathfrak h$ within this error of $Y_j$. We
have $H_j\to V$, so $V\in\mathfrak h$. The norms of
$(\varphi_j)_*H_j$ are bounded above and below by fixed
positive multiples of $\|H_j\|$. A subsequence therefore
converges to a nonzero field $U$.
Since $H_j-V$ belongs to $\mathfrak h$ and tends to zero,
\[
  \|(\varphi_j)_*H_j-(\varphi_j)_*V\|
                         \le C\|H_j-V\|\longrightarrow0 .
\]
This comparison uses only the restriction to $\mathfrak h$.
The conjugates of $V$ generate positive imaginary time.
They are smooth on $\overline D$ by Lemma~\ref{allsmooth},
so their boundary inequalities follow by continuity of the
local flow from interior initial points. The inequalities
pass to $U$ by smooth convergence. Thus $U$ is a positive
generator, even though no positivity was required of $H_j$.
The stability in \eqref{smallpush} gives
\[
                    U(G(x))=0,\qquad \diver U(G(x))=0 ,
\]
again contradicting \eqref{notrace}.

\begin{proof}[Proof of Theorem~\ref{main}]
Suppose no field as in Theorem~\ref{nilthm} has a boundary
zero of trace zero. By Lemma~\ref{trivial} we may then apply
Theorem~\ref{globalfields} to any compactly divergent sequence
after passing to a subsequence. Noncompactness of $\Aut(D)$
provides such sequences. Whether or not the identity component
is compact, the preceding argument contradicts \eqref{notrace}.
Theorem~\ref{nilthm} now gives finite D'Angelo one-type at
every point of $\partial D$.
\end{proof}

\section{Extension at a strictly pseudoconcave point}\label{locpsh}

We turn to Theorem~\ref{mainc2}. Throughout the remaining sections
$D\Subset\C^2$ has smooth boundary. Let $N$ be the open subset
of $\partial D$ where the Levi form is strictly negative on the
complex tangent line. Our first aim is to prove that $N$ is empty
when $\Aut(D)$ is noncompact. The Levi criterion will then give
pseudoconvexity, and the argument of Section~\ref{lie} will give
finite type at every boundary point.

Greene and Krantz \cite{GKB} proved that the Levi form is
nonnegative at each boundary orbit accumulation point
(see also \cite[Theorem~4.4]{IK}). This gives $L(D)\cap N=\varnothing$.
To rule out negative Levi form elsewhere we shall need their
extension argument both for individual maps and for limits.

\begin{lem}\label{localcriterion}
Every $\psi\in\Aut(D)$ extends locally biholomorphically
across $N$ and maps $N$ onto itself. If $\varphi_j\in\Aut(D)$
converge on compact sets to $G:D\to\partial D$, then the
convergence extends across $N$ and $G(N)\subset\overline N$.
Moreover $L(D)\cap N=\varnothing$.

If $N\ne\varnothing$ and $G$ is nonconstant, there is a point
$q\in N$ where $dG_q$ has rank one and $\ker dG_q$ is
transverse to $\partial D$.
\end{lem}
\begin{proof}
Put a point of $N$ at the origin. After a quadratic change
of the normal coordinate the domain is given locally by
\[
           \im w>-c|z|^2+O(|z|^3+|wz|+|w|^2),\qquad c>0.
\]
For a small fixed $a>0$, all circles $|z|=a$ with $w$ in a
small disc about zero lie in $D$. For an open subset of these
$w$ the closed discs $|z|\le a$ also lie in $D$. Indeed at
$w=it$, $t>0$ small, the error is bounded by
$c|z|^2/2+C t^2$. The Cauchy integral on the circles extends
each holomorphic function on $D$ to a neighbourhood of zero.
It agrees with the function on the full discs and hence on the
interior side by uniqueness, shrinking to a graph neighbourhood
if necessary. The circles for a slightly smaller closed set of
parameters lie in a fixed compact subset of $D$. Consequently
compact convergence in $D$ gives convergence of the extensions
on a smaller neighbourhood, and a uniformly bounded family
has uniformly bounded first derivatives there.

Apply this to the components of $\psi$ and to $1/\det d\psi$.
The extended determinant is nonzero, and properness gives
$\psi(\partial D)\subset\partial D$ locally. Thus
$\rho\circ\psi$ is a positive smooth multiple of $\rho$ there.
The transformation law for the Levi form gives $\psi(N)\subset N$.
Applying the same argument to the inverse proves equality.
The assertions about convergence and $G(N)$ follow. If
$\varphi_j(a)\to q\in N$ for an $a\in D$, the common derivative
bound for the inverse maps would give $\varphi_j^{-1}(q)\to a$.
This contradicts $\varphi_j^{-1}(q)\in\partial D$.

Finally a nonconstant $G$ has rank one at its regular points,
since its image is in the boundary. The extensions have rank
at most one by uniqueness for the determinant, and rank one
points are dense in $N$ by uniqueness for the first derivatives.
Suppose the kernel is tangent at every such point of $N$.
In local coordinates in which a noncritical component of $G$
is the first coordinate, both real coordinate directions of
the second variable are then tangent to $\partial D$ along
a relatively open piece of $N$. Their flows preserve this
piece locally. It therefore contains a complex disc through
a strictly pseudoconcave point, which is impossible.
\end{proof}

\section{Constant limits in dimension two}\label{sec:c2trans}

Suppose $\varphi_j\in\Aut(D)$ converge on compact subsets of $D$
to a constant $p\in\partial D$. If $N\ne\varnothing$, we may
evaluate the extensions at any one point of $N$. By
Lemma~\ref{localcriterion},
\begin{equation}\label{frontbasic}
                         p\in\overline N .
\end{equation}
Thus a single constant limit near which $D$ is pseudoconvex
will imply that $N$ is empty.

As in the pseudoconvex case, we shall obtain the orbit from
a positive generator $V$ with a boundary zero $p$ satisfying
\begin{equation}\label{need}
                    V(p)=0,\qquad \operatorname{tr}dV_p=0 .
\end{equation}
Recall that the real flow of a positive generator is complete
and extends to a holomorphic semigroup for positive imaginary
time. The field is smooth up to the boundary by
Lemma~\ref{allsmooth}. At every boundary zero $q$ the normal
row of $dV_q$ vanishes and
\begin{equation}\label{specnew}
                    \operatorname{tr}dV_q\in i[0,+\infty)
\end{equation}
by the calculation preceding Lemma~\ref{logtimes} and
Corollary~\ref{weights}. Those arguments use the two signs
of real time, positive imaginary time and interior balls.

\subsection*{The field for a constant limit}
Suppose $\varphi_j$ converge on compact sets to $G=p$.
Take the unit vector $e$ with $2\partial\rho(p)e=i$ in
Lemma~\ref{jointtranslations}. The maps $T_\zeta=\mathcal T_{\zeta e}$
are now defined on all of $D$ for $\im\zeta\ge0$. By
\eqref{eq:c2laws} they form a semigroup, and
$T_t^{-1}=T_{-t}$ for real $t$. Their generator is given by
\begin{equation}\label{eq:c2scale}
       W_j(x)=s_j(d\varphi_j|_x)^{-1}e
            \longrightarrow V(x)=\mathcal W(x)e
\end{equation}
locally uniformly. Since $\mathcal W$ annihilates the complex
tangent space at $p$ and is not identically zero, $V$ is a
positive generator. Its smooth extension is tangent to the
boundary as a real field, and $d\rho(iV)\le0$ there by the
forward imaginary flow.

There are two obstacles to \eqref{need}. The real flow
could be a circle action, and a boundary zero could carry a
nonzero rotation in the complex tangent line. We first examine
how the translations transform when the original automorphisms
themselves belong to a real one-parameter group.

\begin{lem}\label{lem:c2adjoint}
Suppose $\varphi_j=S_{t_j}\to p$ as above for a real one-parameter group
$S_t$ of automorphisms of $D$. Then $S_t p=p$ and
\[
                  (S_t)_*V=e^{bt} V
\]
for some $b\in\R$. If the real flow of $V$ is relatively
compact, then $b=0$. If $b\ne0$, $V$ has a boundary zero
at which the trace of its differential vanishes.
\end{lem}
\begin{proof}
Commutation and smooth extension give $S_t p=p$. Write
$\rho\circ S_t=a_t\rho$ near $p$, $a_t>0$, and put $c_t=a_t(p)$.
Since $dS_t|_p$ is complex linear,
$dS_t|_p e-c_t e$ is complex tangent at $p$.
Differentiating $S_t\circ\varphi_j=\varphi_j\circ S_t$ gives
\[
 dS_t|_x \mathcal W_j(x)=
           \mathcal W_j(S_t x)\, dS_t|_{\varphi_j x}.
\]
Apply both sides to $e$ and pass to the limit. By
\eqref{eq:c2tensor} the right side tends to $c_t V(S_t x)$.
Since $c_t$ is a continuous positive character of $\R$, this
proves the transformation formula.

We first describe what happens if the real flow of $V$ has
compact closure $K$. This argument applies to any sequence
in \eqref{eq:c2scale}. We have $K\subset\Aut(D)^0$, and the
action of this component on $\overline D$ is smooth. Indeed,
products of exponentials of a basis of its Lie algebra give
local coordinates at the identity. Lemma~\ref{allsmooth} and
smooth dependence of their flows on time and initial data give
the assertion. We may therefore average a smooth Riemannian
metric on $\overline D$ over $K$.

By Cauchy's estimate in time, $|V(T_{iv}x)|\le C/v$ as
$v\to\infty$. Hence $V$ has a zero in $\overline D$, fixed
by $K$. If this point is on the boundary, $K$ fixes the
inward unit normal there and hence the short geodesic in
that direction. In either case $K$ has an interior fixed point.
Averaging a centred holomorphic chart $u$ in the form
$\int_K L_k^{-1}u(kx)\,dk$, where $L_k$ is the linear action
in the chart and $dk$ normalized Haar measure, gives equivariant
coordinates. In a unitary frame for an invariant Hermitian
metric the differential of $V$ there is skew-Hermitian.
It is nonzero by linearization and nontriviality of the action.
Its complex rank is one, since an invertible differential
would give a simple zero, which would persist for the nowhere
vanishing fields $W_j$ by \eqref{eq:c2scale}.
The nonzero eigenvalue is $i\beta$ with $\beta>0$ by boundedness
of $dT_{iv}$ at an interior fixed point for $v>0$. Hence the
real flow has least positive period $2\pi/\beta$, first locally
and then throughout $D$. Conjugation preserves this period, so
$c_t=1$.

If $b\ne0$, a zero cannot be interior, since its stabilizer in
$\Aut(D)$ would be compact and would contain the real flow.
At any boundary zero $q$ we have
\[
 \operatorname{tr}dV_{S_tq}
       =e^{-bt}\operatorname{tr}dV_q.
\]
The left hand side is bounded for both signs of $t$, proving
the assertion.
\end{proof}

\subsection*{Exclusion of a compact rotation}

\begin{prop}\label{prop:c2noncompact}
If a sequence of automorphisms of $D$ converges locally
uniformly to a boundary point, then $\Aut(D)^0$ is noncompact.
If the sequence consists of elements $S_{t_j}$ of a single
real one-parameter group, the real flow of the field in \eqref{eq:c2scale} is itself not relatively compact.
\end{prop}

\begin{proof}
We treat the two assertions together. If the flow were
compact, the derivative of the automorphisms along the
fixed axis could be estimated in a planar domain. We shall
compare this derivative with the scale $s_j$. The comparison
will force rapid variation of the transverse derivative, which
we use to obtain a contradiction in each case.

For the first assertion suppose
$K=\Aut(D)^0$ is compact. For the second, suppose the flow of
$V$ is relatively compact and $\varphi_j=S_{t_j}$.
In both cases $V$ generates a circle action with an interior
fixed point $a$ and one nonzero weight $\beta>0$, by the
fixed point argument in Lemma~\ref{lem:c2adjoint}.
We use coordinates $(\xi,\eta)$ about $a$ in which this action is
$(\xi,\eta)\mapsto(\xi,e^{i\beta t}\eta)$.

Put $U_j=(\varphi_j)_*V$. In the second case $U_j=V$ by
Lemma~\ref{lem:c2adjoint}. In the first case these fields are
bounded in the Lie algebra of $K$. To see this, average a smooth
metric on $\overline D$ over $K$. The fields are Killing fields
vanishing at $a_j=\varphi_j a$, and $dU_j|_{a_j}$ is skew for
the metric, with fixed eigenvalues by conjugation. Its norm is
therefore bounded. If the fields were unbounded, normalization
and passage to a subsequence in the finite dimensional Lie
algebra would give a nonzero Killing field with zero first jet
at $p$. This is impossible by uniqueness along the geodesics
pointing into $D$. Thus, after extraction, $U_j$ converge
smoothly on $\overline D$ to a field $U$ fixing $p$. Its
differential at $p$ has eigenvalues $0,i\beta$, by convergence
at $a_j$. The linear action fixes the complex normal quotient
since it preserves the real tangent space and is periodic.
The nonzero weight is therefore on the complex tangent line.

There are coordinates $(z,w)$ near $p$, depending on $j$, in
which the action of $U_j$ is
$(z,w)\mapsto(z,e^{i\beta t}w)$. We give the construction since
uniformity at the boundary is important. For the action of $U$
choose linear coordinate functions centred at $p$ with
differentials in the two dual weight spaces, the first chosen
so that $\im z$ points inwards. Along the flow of $U_j$ average
the first function over one period and take the Fourier
coefficient of weight $\beta$ of the second. Denote the
resulting map by $\Theta_j=(Z_j,Q_j)$. These maps are holomorphic
in $D$ and converge smoothly up to the boundary to a map with
the prescribed invertible differential at $p$. Thus the
coordinates and inverses are defined on one-sided neighbourhoods
of uniform size and have uniform bounds to every fixed order.
This follows also by smooth extension of the flows for bounded
real time to a neighbourhood of the closure and the inverse
function theorem. All real orbits of points sufficiently near
$p$ stay in the coordinate neighbourhood for a full period,
since the limiting action fixes $p$.

Writing $z=u+iv$, the boundary and the domain are locally
\[
 v=F_j(u,w),\qquad v>F_j(u,w).
\]
Here $F_j$ is rotation invariant in $w$. Put $g_j(u)=F_j(u,0)$.
The positive imaginary flow of $U_j$ contracts $w$ at fixed
$z$, whence $F_j(u,w)\ge g_j(u)$. Indeed the local trajectory
$(z,e^{-\beta t}w)$ cannot leave the coordinate neighbourhood
when it starts in a sufficiently small one, and it remains in
the domain for all finite $t\ge0$. Rotational invariance and
smoothness give
\begin{equation}\label{eq:c2graph}
           (F_j)_u(u,w)=g'_j(u)+O(|w|^2)
\end{equation}
uniformly. In particular the projection onto the $z$-axis
takes its values in the planar domain $v>g_j(u)$.

Write $(z_j,w_j)=\Theta_j\circ\varphi_j$ wherever defined.
On a fixed polydisc about $a$, equivariance gives
\begin{equation}\label{eq:c2local}
              (z_j,w_j)=(h_j(\xi),k_j(\xi)\eta).
\end{equation}
Both $h'_j$ and $k_j$ are zero free. Put
$d_j=\delta(a_j)$ and $z_j(a)=u_j+i v_j$. Then
$v_j-g_j(u_j)\asymp d_j$. On every compact subset $E$ of $D$,
\begin{equation}\label{eq:c2axial}
  |z_j-z_j(a)|\le C_E d_j,\qquad
  |h'_j(0)|\asymp d_j,\qquad |k_j(0)|\ge c\sqrt{d_j}.
\end{equation}
For the first bound, take an exterior tangent disc of fixed
radius for the planar graph at $u_j+i g_j(u_j)$. A linear
fractional map takes its exterior to a half-plane, sending the
point of tangency to zero and the opposite point to infinity.
The map and its inverse have uniformly bounded derivatives near
the contact. The half-plane estimate along a finite chain of
balls from $a$ to $E$ gives the bound, since $z_j$ tends to zero
locally uniformly and its value at $a$ has distance $O(d_j)$
from the contact. This also gives the upper derivative bound
by Cauchy's inequality. For the lower bounds apply Cauchy's
inequality to $\varphi_j^{-1}\circ\Theta_j^{-1}$ on the axial
disc of radius $c d_j$ and on the transverse disc of radius
$c\sqrt{d_j}$ centred at $(z_j(a),0)$. These discs exist by
the uniform graph estimates. Use the original bounded affine
components of the inverse map in Cauchy's inequality and change
coordinates only at the centre. The derivatives there
in the fixed source coordinates are the reciprocals of
$h'_j(0)$ and $k_j(0)$.

We now compare the two lengths $s_j$ and $d_j$. In the source
coordinates, \eqref{eq:c2scale} and \eqref{eq:c2local} give
\begin{align*}
 W_j^1&=s_j\frac{dZ_j|_{\varphi_j x}e}{h'_j(\xi)},\\
 W_j^2&=s_j\frac{dQ_j|_{\varphi_j x}e}{k_j(\xi)}
          -\frac{k'_j(\xi)}{k_j(\xi)}\eta W_j^1 .
\end{align*}
The numerator $dZ_j|_{a_j}e$ stays separated from zero. Since
$W_j^1(a)\to0$, we have $s_j/d_j\to0$. At $\xi=0$ and fixed
$\eta\ne0$ the first term of $W_j^2$ is $O(s_j/\sqrt{d_j})$
and $W_j^2\to i\beta\eta$. Thus
\begin{equation}\label{eq:c2large}
       \left|\frac{k'_j(0)}{k_j(0)}\right|
                    \ge c\frac{d_j}{s_j}\longrightarrow\infty .
\end{equation}

This already disposes of the second case. Let $Y$ generate
$S_t$. Since $Y$ commutes with $V$, in the source coordinates
it has the form $(A(\xi),B(\xi)\eta)$. At the target take
$\Theta_j$ independent of $j$, as $U_j=V$. There $Y$ has
components $(C(z),E(z)w)$ near the interior points of the axis,
with $E$ bounded by smoothness of $Y$ up to $p$. Since
$S_{t_j}a\to p$, $Y(a)\ne0$, so $A(0)\ne0$. Differentiating
$d\varphi_j Y=Y\circ\varphi_j$ in $\eta$ at $a$ gives
\[
      A(0)\frac{k'_j(0)}{k_j(0)}+B(0)=E(h_j(0)),
\]
contrary to \eqref{eq:c2large}.

Suppose now that $K$ is compact. A translation of length
$d_j$ parallel to the tangent of the planar graph at
$u_j+i g_j(u_j)$ changes the height above that graph by
$O(d_j^2)$. To make the same translation at points off the
axis we must bound the extra error $O(d_j|w_j|^2)$
uniformly on compact sets by $o(s_j)$. The gradient
estimate for the positive harmonic function
$\log(M/|k_j|)$ on a fixed smaller disc, with $M$ a uniform
upper bound larger than $\sup|k_j|$, gives
\[
      d_j/s_j\le C\log(M/|k_j(0)|)
                      \le C'\log(1/d_j)
\]
by \eqref{eq:c2large} and \eqref{eq:c2axial}. Harnack's inequality then gives an
exponential upper bound on $|k_j|$ on a still smaller disc.
By the three-circles theorem on successive overlapping balls
this bound propagates from \eqref{eq:c2local} to every compact
subset $E\Subset D$, with a change of constants. Thus
\begin{equation}\label{eq:c2thin}
          \sup_E|w_j|\le C_E\exp(-c_E d_j/s_j).
\end{equation}
Only finitely many balls are needed for each $E$, and on their
union the functions $w_j$ are defined and bounded for large $j$.

Translate now in the $z$-plane in the direction
$b_j=1+i g'_j(u_j)$, keeping $w$ fixed. For bounded real $t$
the translation by $t d_j b_j$ changes the height $v-F_j(u,w)$
at $(z_j(x),w_j(x))$ by at most
\[
 C_E d_j\big(d_j+|w_j(x)|^2\big)=o(s_j)
\]
uniformly on $E$. Indeed \eqref{eq:c2graph} and
\eqref{eq:c2axial} give the first bound, while
$d_j^2/s_j=O(d_j\log(1/d_j))$ and
$(d_j/s_j)|w_j(x)|^2\to0$ by \eqref{eq:c2thin}. By \eqref{translower}
the maps
\[
 M_{j,t}(x)=\varphi_j^{-1}\circ\Theta_j^{-1}
                  \big(z_j(x)+t d_j b_j,w_j(x)\big)
\]
are consequently defined on any fixed compact subset of $D$
for all large $j$, uniformly for bounded $t$.

For sufficiently small $t_0>0$ the points $M_{j,t}(a)$,
$|t|\le t_0$, stay in a compact subset of $D$. In fact the maps
$(h_j-h_j(0))/d_j$ are uniformly bounded on a fixed disc
and their derivatives at zero are bounded below. They have
inverse branches on a common disc about zero, so
\eqref{eq:c2local} gives the assertion with $\eta=0$.
For any sequence $|t_j|\le t_0$ take simultaneous limits of
$M_{j,t_j}$ and $M_{j,-t_j}$. Both have interior values near
$a$. The two inverse identities pass to the limit there.
Their Jacobians are therefore nonzero at $a$ and, by Hurwitz,
throughout $D$. Both limits take values in $D$ by openness,
and the identities extend to all of $D$. The limits are
automorphisms.

All such limits belong to $K$. Indeed, $K$ is compact and open
in $\Aut(D)$. There are a compact $E_0\Subset D$ and $r_0>0$
such that every automorphism at uniform distance less than
$2r_0$ from $K$ on $E_0$ belongs to $K$. Otherwise an
exhaustion and compactness of $K$ would give automorphisms
outside $K$ converging to a member of $K$. The paths
$t\mapsto M_{j,t}|_{E_0}$ start at the identity. If their
distance from $K$ reached $r_0$ for arbitrarily large $j$,
the preceding limit argument at these times would give an
automorphism at distance exactly $r_0$, a contradiction.

Finally fix $0<|t|<t_0$ and pass to simultaneous limits
\[
 M_{j,t}\longrightarrow M\in K,\qquad
        \frac{z_j-z_j(a)}{d_j b_j}\longrightarrow Z
\]
on compact subsets of $D$, using \eqref{eq:c2axial}. The
translation formula yields $Z\circ M=Z+t$. Iteration
contradicts boundedness of $Z$ on the compact orbit $Ka$.
\end{proof}

\section{Removing a rotation at a boundary fixed point}\label{secondpass}

Suppose $\Aut(D)$ is noncompact and every locally uniform limit
of an escaping sequence is constant. By Proposition~\ref{prop:c2noncompact}
the identity component is noncompact. Choose a real one-parameter
group $S_t$ with noncompact closure, as in Section~\ref{lie}.
Pass to an escaping sequence $\varphi_j=S_{t_j}\to p\in\partial D$.
Lemma~\ref{jointtranslations} and Proposition~\ref{prop:c2noncompact}
give a nonzero positive generator $V$ with noncompact real flow.

The obstruction left by \eqref{specnew} is a rotation.
A full turn gives a time map tangent to the identity.
On one orbit we shall control its differential well enough
to apply a second translation, this time with trace zero.

Assume, seeking a contradiction, that no nonzero positive generator
has a boundary zero with trace zero. Then $(S_t)_*V=V$ by
Lemma~\ref{lem:c2adjoint}, so
$V(\varphi_j x)=d\varphi_j(x)V(x)\to0$. In particular $V(p)=0$.

By \eqref{specnew},
the eigenvalues of $dV_p$ are $0$ in the normal quotient and
$i\omega$ in the complex tangent space, where $\omega>0$.
Take linear coordinates $(z,w)$
diagonalizing this matrix, with $p=0$, the tangent plane $\im w=0$
and the domain above it. Let $T_t$ be the flow of $V$ and
$f=T_{2\pi/\omega}$. We have
\[
 f(z,w)=(z,w)+(azw,cw^2)+O(|(z,w)|^3),\qquad c\in\R .
\]
Indeed $df_0=I$ and the quadratic term commutes with
$(z,w)\mapsto(e^{i\omega t}z,w)$ by commutation of the flows.
The reality of $c$ follows by tangency of the quadratic displacement.
The map $f$ is not the identity since the real group is noncompact.

\subsection*{The normal coefficient}
Suppose $c=0$ and $a\ne0$. After replacing $f$ by its inverse
if necessary, choose $w_0$ in the upper half-plane such that
$\sigma=\re(aw_0)>0$. We shall follow an orbit near $(0,dw_0)$
long enough for the product of the Jacobians to contradict
Cauchy's estimate. To compensate for the first tangential
displacement, write
\[
 f(z,w)=(z+azw,w)+Q(z,w)+O(|(z,w)|^4)
\]
with $Q$ homogeneous of degree three. Put
$q_i=Q_i(0,w_0)$ and $Z=-q_1/(aw_0)$. For $d>0$ small, set
$L=\log(1/d)$, fix $C>6/\sigma$ and take
\[
 X_k=(d^2Z,dw_0+kd^3 q_2),\qquad
 0\le k\le M_d=\lfloor CL/d\rfloor .
\]
These points have depth comparable to $d$. Since
$aw_0 Z+q_1=0$, Taylor expansion gives
\[
                        f(X_k)-X_{k+1}=O(d^4(1+L)).
\]
For $k<m\le M_d$ the segment from $f(X_k)$ to $X_{k+1}$
lies in a ball on which $\|d(f^{m-k-1})\|\le C'/d$, by
boundedness of $D$ and Cauchy's estimate. Taking successive
differences of $f^{m-k}(X_k)$, we obtain
\[
 |f^m(X_0)-X_m|\le C''m d^3(1+L)=O(d^2(1+L)^2)=o(d).
\]
Thus $\log|\det df|=\sigma d+o(d)$ uniformly along this part
of the orbit. It follows that
\[
 |\det d(f^{M_d})_{X_0}|\ge \exp(\sigma dM_d/2),
\]
contrary to the bound $O(d^{-2})$ on the determinant given by
Cauchy's estimate at $X_0$.
Thus $a=0$ if $c=0$. But then the two-jet of $f$ agrees with that of the
identity, and the remark following Lemma~\ref{jets} gives
$f=\mathrm{id}$, a contradiction. Hence $c\ne0$.

\subsection*{A second translation}
After inversion if needed and a positive linear change of $w$ take
$c=1$, renaming $a$. We still use linear coordinates. The orbit
construction in the proof of Lemma~\ref{orbits}, with $b=0$ and the polynomial
$Y=0$, gives $x\in D$ with
\[
 x_j=f^j x=(0,-1/j)+O(j^{-2}L_j^m),\qquad
 \delta(x_j)\asymp j^{-2},\qquad L_j=1+\log j .
\]
Only the forward construction is needed. It uses tangency to
third order and Cauchy's estimate for the inverse iterates on
interior balls, and is independent of tautness.

The sequence $f^j$ is compactly divergent and tends to $p$, since
every subsequential limit is constant. Put $M_j=d(f^j)_x$,
$e=(0,1)$, and $B_j=j^{-2}M_j^{-1}e$. The point of this particular
orbit is that the vectors $B_j$ converge with a rate, although the
order of convergence of the maps on other orbits is unknown. Indeed
\[
 \|M_j^{-1}\|\le Cj^2,\qquad
 df_{x_j}=I-j^{-1}\operatorname{diag}(a,2)+O(j^{-2}L_j^m).
\]
Since $M_{j+1}^{-1}=M_j^{-1}(df_{x_j})^{-1}$ and
$(j+1)^{-2}(1+2/j)=j^{-2}+O(j^{-4})$, we get
\begin{equation}\label{rateone}
 B_{j+1}-B_j=O(j^{-2}L_j^m),\qquad
 B_j=B_\infty+O(j^{-1}L_j^m).
\end{equation}

Apply Lemma~\ref{jointtranslations} to $f^j$ in these linear coordinates,
using the signed distance of the transformed domain. Thus $e=(0,1)$
has the required normalization. On the resulting subsequence write
$s_j$ for the scale and $U$ for the generator.
Since $f^j$ belongs to the real group of $V$, the second
assertion of Proposition~\ref{prop:c2noncompact} shows that
the flow of $U$ is not relatively compact. Thus $U$ has no
interior zero, by compactness of interior stabilizers. Also
$f_*U=U$ by Lemma~\ref{lem:c2adjoint}, since the normal
multiplier of $f$ is one. The depth bound at $x$ gives
$s_j=O(j^{-2})$. Conversely $s_j M_j^{-1}e\to U(x)\ne0$
and $\|M_j^{-1}\|\le Cj^2$ give $s_j\ge c'j^{-2}$.
On a further subsequence $j^2s_j\to b>0$.
Consequently
\[
 W_j=j^{-2}(d f^j)^{-1}e\longrightarrow W=U/b
\]
locally uniformly on $D$, including all derivatives on compacta.
By \eqref{rateone} the convergence of values at $x$ has error
$O(j^{-1}L_j^m)$.

Let $J_j=\det d f^j$. On a fixed ball around $x$ the determinants
are uniformly bounded, and $|J_j(x)|\ge c_1j^{-4}$ by the estimate
of the inverse. The gradient estimate for the positive harmonic
functions $C_1-\log |J_j|$ gives $|d\log J_j(x)|=O(L_j)$.
The identity for the divergence of a pushforward yields
\[
 \diver W_j(x)+W_j(\log J_j)(x)=0
\]
since $(f^j)_*W_j$ is constant. The divergences converge by
locally uniform holomorphic convergence. In the second term
we may replace $W_j$ by $W$
with an error $O(j^{-1}L_j^{m+1})$ by \eqref{rateone}.
Since $f_*W=W$, the resulting sum equals $\diver W(x_j)$. Also
$W(x_j)=M_j W(x)\to0$. Passing to the limit gives
\[
           W(p)=0,\qquad \operatorname{tr}dW_p=0 .
\]
This contradicts our assumption. Thus if all limits are constant,
there is a positive generator satisfying \eqref{need}.

\section{Limits of rank one}\label{sec:rankone}

Suppose now that $\varphi_j\in\Aut(D)$ converge on compact sets to a nonconstant
map $G:D\to\partial D$. We assume that the set $N$ of strictly
pseudoconcave points of $\partial D$ is nonempty.

There are two lengths to consider near a disc in the boundary.
One is the distance of $\varphi_j(a)$ to the boundary. The other
measures the displacement of $\varphi_j(a)$ from the disc in the
complex normal coordinate. If the second length is comparable
to the first, the limiting half-planes in the normal coordinate
have the origin on their edges. Hence they admit a common group
of dilations. Otherwise the displacement itself gives the direction
of a translation along the edges. We shall see that dilations are
incompatible with strict pseudoconcavity somewhere on the boundary.

\begin{prop}\label{prop:rankoneflow}
If a sequence of automorphisms has a nonconstant limit
$G:D\to\partial D$ and $N\ne\varnothing$, then there is a
positive generator $V$ satisfying \eqref{need} at some
boundary point. Its real flow preserves $G$.
\end{prop}

\begin{proof}
Apply Lemma~\ref{jointtranslations}. As the limit has rank one,
its differential has a nonzero adjugate on the regular set.
This determines the scale of the Jacobian of $\varphi_j$.

\smallskip
\noindent\textit{The determinant and the normal coordinate.}
The regular set $D_*=\{x:\operatorname{rank}dG_x=1\}$
is connected as the complement of a proper analytic set in $D$.
The identity
\[
           \mathcal W_j=\frac{s_j}{\det d\varphi_j}
                          \operatorname{adj}(d\varphi_j)
\]
shows that $s_j/\det d\varphi_j$ converges locally uniformly
on $D_*$, by division by a nonzero entry of the adjugate.
Convergence holds on all of $D$. At a critical point choose a
small complex line disc whose circumference misses the critical
set and apply Cauchy's formula on parallel translates.
The limit is not identically zero by \eqref{eq:c2tensor} and
Lemma~\ref{jointtranslations}, so Hurwitz's theorem gives
\begin{equation}\label{eq:c2jac}
 \frac{\det d\varphi_j}{s_j}\longrightarrow J,\qquad
 J(x)\ne0,\qquad
 \mathcal W=J^{-1}\operatorname{adj}(dG).
\end{equation}
In particular $\mathcal W$ vanishes precisely on $D\setminus D_*$.

Near a regular point use a graph chart in the target.
Take a fixed transverse vector $e$, use affine coordinates
with last coordinate direction $e$, and subtract the graph
of the image of $G$ from that coordinate. Write
\[
          G=(g,0),\qquad \varphi_j=(z_j,w_j),\qquad
          \partial_w=e .
\]
Here $\rho$ in the chart denotes the pullback of signed
distance. The graph consists of boundary points. Consequently
$|w_j|\ge c s_j$ on smaller compact subsets by \eqref{translower}.
Moreover $w_j$ takes values in a fixed sector of opening
less than $2\pi$. Indeed
\[
     \rho(z_j,w_j)=-\im\big(\theta((z_j,0))e\, w_j\big)
                          +O(|w_j|^2)<0
\]
where $\theta((z_j,0))e$ stays close to a fixed
nonzero number. The imaginary part of a branch of $\log w_j$
has bounded oscillation. The interior gradient bound for
harmonic functions and the Cauchy--Riemann equations then
bound the oscillation of $\log|w_j|$ on a smaller ball.

On overlapping source charts the two local image curves
coincide as germs along the common image, by the rank theorem.
The new normal coordinate is $w'=\alpha(z)w+O(w^2)$
with $\alpha\ne0$. Fix $a\in D_*$ in one such chart and
put $r_j=|w_j(a)|$ using this chart. Chaining the preceding
estimates along $D_*$ gives $|w_j|\asymp r_j$ locally there.
There are two cases after extraction.
\begin{enumerate}
\item $r_j/s_j\to\infty$. In each graph chart take a limit
$b=\lim_j w_j/r_j$.
\item $r_j/s_j$ stays bounded. In each graph chart take
$h=\lim_j w_j/s_j$.
\end{enumerate}
A diagonal subsequence over a countable cover suffices.
All these local limits are holomorphic and nowhere zero.
For either choice $f=b$ or $f=h$, the vector $fe$ is
intrinsic modulo the tangent space to the image. Indeed it
represents the first-order displacement from the graph in
the quotient by its tangent space, as is also seen from the
transition formula for $w'$. Thus $\theta_x^G e f$ and
$\mathcal W(x)e f$ agree on overlaps, by \eqref{eq:c2tensor}.

By \eqref{translower} and its upper bound on $D_*$, the first case
gives $\im(\theta_x^G e b)=0$. After changing the sign of all
the $b$ if necessary, connectedness gives
\[
                         \theta_x^G e b(x)>0.
\]
In the second case $\im(\theta_x^G e h(x))>0$. In the first
case $b$ is constant along each connected local fibre since
it is holomorphic there and has fixed argument.

In either case the field $\mathcal W e f$ extends holomorphically to $D$, vanishing
at the critical points. To see this, fix a small ball about
a critical point $x_0$ and use the same affine projection and
the same $e$ in all graph charts there, with
$\theta_{x_0}^G e=1$. This is possible since at regular points
the image tangent space equals $\ker\theta_x^G$. On overlaps
the graph germs are then identical and $f$ is a single
holomorphic function on the regular part of the ball. Since
$\theta_x^G e$ is close to $1$, the values of $f$ lie in
a sector of opening less than $2\pi$, also in the second case.
Map this sector conformally onto the unit disc. The bounded
function so obtained extends across the analytic set and has
modulus strictly less than one by the maximum principle.
Inverting the conformal map extends $f$. Now apply \eqref{eq:c2jac}.

\smallskip
\noindent\textit{Translations.}
In the first case set $V=\mathcal W e b$. On $D_*$ define
\[
          R_\tau x=\mathcal T_{\tau b(x)e}x,\qquad \im\tau\ge0 .
\]
This is independent of the chart by Lemma~\ref{jointtranslations}.
For a fixed $v$ the equality $G\circ \mathcal T_v=G$ and local
invertibility imply that rank is preserved. At an edge point
the same identity holds as a germ, by holomorphic continuation
in the joint variables before fixing $v$. Hence $R_\tau x\in D_*$. Along a trajectory
$\theta_x^G e b(x)$ is constant by local constancy on the
fibres. Equations \eqref{eq:c2laws} now give the addition law
for $R$, and differentiation at zero gives $V$. These maps
are holomorphic jointly, locally also across real time.
They extend to fix all critical points. Indeed a holomorphic
field vanishing at a point has a holomorphic flow near that
point for any prescribed bounded disc of times, on shrinking
the space neighbourhood. This follows by the local existence
theorem and the estimate $|V(x)|\le C|x-x_0|$ along the
radial time segments. Uniqueness identifies this flow with
$R_\tau$ at regular points. In particular $R_t$, $t\in\R$,
is a group of automorphisms of $D$.

We claim that $V$ has no interior zero. By \eqref{eq:c2jac}
and the nonvanishing of $b$,
\[
                 V(x)=0\quad\Longleftrightarrow\quad dG_x=0.
\]
Indeed, at a regular point the kernel of $\mathcal W(x)$ is
the image of $dG_x$, and $e$ is transverse to that line.

Suppose $V(x_0)=0$ in $D$. The closure of the real flow is
contained in the compact stabilizer of $x_0$. Linearize its
action there as in Lemma~\ref{lem:c2adjoint}. Both weights
are nonnegative, since the differentials of $R_{iv}$ at
$x_0$ are bounded for $v>0$, and at least one is positive.
If both were positive, invariance under the real flow would
force the Taylor series of $G$ at $x_0$ to be constant.
Otherwise the action in suitable coordinates is
$(\xi,\eta)\mapsto(\xi,e^{i\beta t}\eta)$ with $\beta>0$,
and $G$ depends only on $\xi$. But $V$ vanishes along
$\eta=0$, so $dG$ vanishes along that axis. Again $G$ is
constant, a contradiction.

\smallskip
\noindent\textit{The first integral.}
Choose a nonconstant affine component $g$ of $G$ and $x\in D$ with
$dg_x\ne0$. Let $y(t)=R_{it}x$, $t\ge0$. Cauchy's estimate in time
gives $|V(y(t))|\le C/t$, so every cluster point is a boundary zero
of $V$. At each such zero the last row of $dV$ in tangential and
normal coordinates is zero, by real tangency and the sign of the
inward component. In particular the function
$u=d\delta(iV)$ and its differential vanish at the zero, and $u$
is nonnegative on the boundary. Integrating along the normal segment
from the nearest boundary point to $y(t)$ yields
\[
  \frac{d}{dt}\delta(y(t))\ge-o(1)\delta(y(t)),\qquad
  \log(1/\delta(y(t)))=o(t).
\]
Here the small bound for the derivative of $u$ on those segments
is uniform by compactness of the cluster set.

If no cluster point has trace zero, \eqref{specnew}
gives $\im\diver V(y(t))\ge c>0$ for large $t$.
For $M_t=d(R_{it})_x$ the variational equation now gives
\[
 \frac{d}{dt}\log|\det M_t|=-\im\diver V(y(t)),
 \qquad |\det M_t|\le C e^{-ct}.
\]
Yet $dg_{y(t)}M_t=dg_x$ and $M_t V(x)=V(y(t))$. With
$J_0\big((\xi_1,\xi_2)^{\mathsf T}\big)=(-\xi_2,\xi_1)^{\mathsf T}$ on column
vectors, write $V(x)=b J_0(dg_x)^{\mathsf T}$ for a fixed scalar $b$.
The two by two matrix identity $M J_0 M^{\mathsf T}=(\det M)J_0$ gives
\[
  |V(y(t))|=|b|\,|\det M_t|\,|dg_{y(t)}|
  \le C e^{-ct}/\delta(y(t))=O(e^{-ct/2}).
\]
The inequality follows from boundedness of $g$. Integrating the speed
from $t$ to infinity gives an exponentially small distance to the
limiting boundary point, in contradiction with the lower bound above.
Thus a boundary zero with trace zero exists.

We have proved the proposition when $r_j/s_j\to\infty$.
We finish by excluding the other possibility.

\smallskip
\noindent\textit{Dilations.}
In the second case
\[
           Q_j=(z_j,w_j/s_j)\longrightarrow Q=(g,h)
\]
locally in every regular chart, and $Q$ is locally biholomorphic
by \eqref{eq:c2jac}. We show that $Y=\mathcal W e h$ generates a real group
$S_t$ preserving $G$ with expression $(0,\xi)$ for $Y$ in the
coordinates $(z,\xi)=Q(x)$. The formula for the field follows
at once from
\[
                    dQ_j(x)\mathcal W_j(x)e=(0,1).
\]
To see completeness, consider in a fixed regular chart
\[
             S_{j,t}(x)=\varphi_j^{-1}(z_j(x),e^t w_j(x)).
\]
For $x$ in a smaller ball and $t$ in a complex neighbourhood
of any fixed compact real interval containing zero, these
maps are eventually defined. Indeed $s_j^{-1}\rho(z_j,e^t w_j)$
converges to $-\im(\theta_x^G e\,e^t h(x))$, strictly negative
for real $t$. The Jacobian in $x$ of a joint normal limit
is nonvanishing by Hurwitz's theorem, since the maps at time
zero are the identity. Thus the limit takes values in $D$,
preserves $G$ and preserves rank. Near $t=0$ it agrees with
the local flow by inversion of $Q_j$ and the expression of $Y$.
The equation $\partial_t S_t=Y(S_t)$ continues along the
whole interval by holomorphic uniqueness. Hence the limits
agree wherever the charts overlap, and uniqueness of solutions
gives the real group law. At critical points extend by the
same local existence argument as for $V$.

\smallskip
\noindent\textit{A family of half-planes.}
Lemma~\ref{localcriterion} gives $q\in N$ where the extension
of $G$ has rank one and its fibre is transverse to $\partial D$.
By transversality, every nearby local fibre meets $D$. Hence
the image of a full neighbourhood of $q$ under the extension
lies in $\partial D$. Choose target coordinates as above in
which this image lies in the graph $\gamma(z)=(z,0)$. In this chart
$Q_j\to Q$ also across $q$. Indeed the fixed Cauchy circles
of Lemma~\ref{localcriterion} can be taken in the regular
part of $D$ in this chart. Apply the Cauchy formula to
$w_j/s_j$ on these circles. The same argument for the
normalized determinants and their reciprocals proves that
$Q$ is locally biholomorphic at $q$.

The rescaled defining functions
converge smoothly on bounded subsets,
\[
 \frac{\rho(z,s_j\xi)}{s_j}\longrightarrow
       R(z,\xi)=2\re(\rho_w(z,0)\xi).
\]
Since $Q_j$ takes the source boundary to the zero set of the
left side, $Q$ identifies a neighbourhood of $q$ in $D$ with
the side $R<0$ near $Q(q)$. The defining functions have nonzero
differentials there. In particular $Q(q)$ is strictly
pseudoconcave for this side, and $h(q)\ne0$ since $\xi=0$ lies
on a complex curve in the edge.

After shrinking the base disc $U$ around $g(q)$ write
\[
 \Omega=\{(z,\xi):z\in U,\ \im(e^{-i\vartheta(z)}\xi)>0\}
       =\{R<0,\ z\in U\},
\]
with $\vartheta$ smooth and real. The angle $\vartheta$ is not harmonic
on $U$. Otherwise multiplication by a holomorphic nonzero
factor with argument $-\vartheta$ would make the edge Levi flat.
For one fixed sign $\sigma\in\{1,-1\}$ all points
$(z,\sigma e^{i\vartheta(z)}s)$, $z\in U$, $s>0$, are strictly
pseudoconcave, by continuity at $Q(q)$ and the dilation symmetry.

The inverses
\[
               F_j(z,\xi)=\varphi_j^{-1}(z,s_j\xi)
\]
converge, after extraction, on compact subsets of $\Omega$ to
a holomorphic map $F$ agreeing with $Q^{-1}$ near $Q(q)$ on
the interior side. Its Jacobian never vanishes by Hurwitz's
theorem. Thus $F(\Omega)\subset D$ by openness. It is
injective, since two local inverses at the same value would
persist for $F_j$. The identities
\[
           G(F(z,\xi))=\gamma(z),\qquad
           Y(F(z,\xi))=dF_{(z,\xi)}(0,\xi)
\]
hold near $Q(q)$ and then on $\Omega$ by holomorphic uniqueness. Hence the real flow $S_t$ of $Y$ satisfies
\begin{equation}\label{rank:dilations}
                  S_t F(z,\xi)=F(z,e^t\xi)\qquad(t\in\R).
\end{equation}

The inverse $Q^{-1}$ extends $F$ across a neighbourhood of
$Q(q)$ on the edge and takes the edge there into $N$.
After shrinking $U$, every point of the strictly pseudoconcave
ray over each $z\in U$ can be dilated into this neighbourhood.
Choose such a real time $t$ at the point in question. The formula
\[
                       F(z,\xi)=S_{-t}F(z,e^t\xi)
\]
then gives a holomorphic extension across that point. Indeed
$S_{-t}$ extends biholomorphically near every point of $N$
and preserves $N$ by the proof of Lemma~\ref{localcriterion}.
Thus $F$ takes the whole strictly pseudoconcave ray into $N$.

\smallskip
\noindent\textit{Conjugation of the real fields.}
Let $\mathfrak g$ denote the real Lie algebra of $\Aut(D)$.
By Lemma~\ref{allsmooth} each $Z\in\mathfrak g$ is smooth on
$\overline D$ and tangent to $\partial D$ as a real field.
By the remark following Lemma~\ref{jets}, a zero two-jet at
any boundary point forces $Z=0$.

Write $Z=(Z^1,Z^2)$ in the target chart. The functions
$\partial_w^l Z^i(z,0)$ are holomorphic in $z$, by restriction
to parallel interior discs and passage to the limit.
Tangency gives $e^{-i\vartheta(z)} Z^2(z,0)\in\R$. We may take
$U$ connected. Since $\vartheta$ is not harmonic,
$Z^2(z,0)=0$ on $U$. In fact a nonzero holomorphic function
with the prescribed argument modulo $\pi$ would imply
harmonicity off its isolated zeros, hence everywhere by smoothness.

Consider the linear operators on $\mathfrak g$
\[
                  A_j Z=(\varphi_j^{-1})_*Z .
\]
They converge to a linear operator $A$. Indeed, on a fixed
open set in the source near $q$ their expression in the
coordinates $Q_j$ is
\[
     \big(Z^1(z,s_j\xi),\,s_j^{-1} Z^2(z,s_j\xi)\big)
      \longrightarrow
     \big(Z^1(z,0),\,\xi\,\partial_w Z^2(z,0)\big).
\]
Since $Q_j\to Q$ in $C^1$ here and $Q$ is locally
biholomorphic, this gives convergence also in the original
source coordinates. The supremum norm on a compact ball
inside this open set is a
norm on the finite dimensional space $\mathfrak g$. In particular
the convergence there suffices for convergence in the Lie
algebra. We prove that $A$ is injective.

If $0\ne Z\in\ker A$, there is a least integer $k\ge1$ for which
the coefficient pair
\[
           b(z)=\frac{\partial_w^k Z^1(z,0)}{k!},
 \qquad    c(z)=\frac{\partial_w^{k+1} Z^2(z,0)}{(k+1)!}
\]
is not identically zero. In fact $k\le2$. Otherwise differentiation of the
vanishing coefficients in $z$ shows that the two-jet of $Z$
is zero at each point of the disc. Repeating the preceding calculation,
$s_j^{-k} A_j Z$ converges to a field $X\in\mathfrak g$ whose
expression in the coordinates of $F$ throughout $\Omega$ is
\[
                   (b(z)\xi^k,c(z)\xi^{k+1}).
\]
This follows first on a small open set and then by holomorphic
continuation. It implies $(S_t)_* X=e^{-kt}X$, also globally.

Let $E_t$ be the real flow of $X$. For fixed $z$ the bounded
holomorphic map
\[
              \xi\longmapsto G(E_t F(z,\xi))
\]
extends across the whole strictly pseudoconcave ray, since
$F$ maps it to $N$, the automorphism $E_t$ extends there and
preserves $N$, and $G$ extends there as well. We claim that
$b(z)=0$. To see this, recall that $G$ in the coordinates
of $F$ is the graph parametrization $\gamma(z)$, since it is
so near $Q(q)$. For small $t$ and fixed $\xi$ the flow equation
gives
\[
               G(E_t F(z,\xi))=f_z(t\xi^k),
\]
where $f_z$ is a holomorphic germ at zero satisfying
$f_z'(0)=\gamma'(z)b(z)$. Indeed divide the second coordinate
of the solution by its initial value $\xi$ and change time to
$t\xi^k$. The resulting equation has initial data $(z,1)$
independent of $\xi$.

We show that this germ extends to a bounded entire function.
The relation between the two real flows and \eqref{rank:dilations}
give
\[
 G(E_{\pm1}F(z,r\xi))=G(E_{\pm r^k}F(z,\xi)),\qquad r>0 .
\]
Here $G\circ S_t=G$. Along each interior radius this gives
$G(E_{\pm1}F(z,\xi))=f_z(\pm\xi^k)$ for $\xi$ close to zero,
hence on a small half-disc by uniqueness.

For $k=2$ the two signed squares of the open half-plane cover
$\C\setminus\{0\}$. Their inverse branches yield continuations
agreeing on each component of the overlap, since each component
reaches zero. For $k=1$ the opposite half-planes omit two rays.
The two signs on the extended ray supply continuations across
both of them. On the other side each continuation agrees
with the opposite function near zero. To propagate the equality
along the ray, use a chain of overlapping discs centred on it
and missing zero. Each consecutive overlap meets the opposite
half-plane in an open set. Boundedness on the rays follows by
continuity. Liouville's theorem gives
$f_z'(0)=0$, whence $b(z)=0$.

Tangency of $X$ on the extended ray now gives
$e^{ik\vartheta(z)}c(z)\in\R$. Again nonharmonicity forces $c=0$.
This contradicts the choice of $k$ and establishes injectivity.
As $\mathfrak g$ is finite dimensional, there is $Z\in\mathfrak g$
with $AZ=Y$. The formula for $A$ implies
\[
          Z(z,0)=0,\qquad \partial_w Z^2(z,0)=1
                       \quad (z\in U).
\]
The next observation excludes precisely such a field.

\smallskip
\noindent\textit{A fixed disc with nonzero normal eigenvalue.}
For the field $Z$ just obtained put
\[
 K=\{p\in\partial D: Z(p)=0,\ dZ_p|_{T^{1,0}_p\partial D}=0,\
                            \operatorname{tr}dZ_p=1\}.
\]
This compact set contains the graph $w=0$ over $U$. We shall show
that every $p\in K$ lies on a nonconstant
holomorphic disc in $K$, an impossibility at a maximum of
$|p|^2$.

Let $\psi_t$ denote the real flow of $-Z$ and put $f=\psi_1$.
The eigenline for the eigenvalue one of $dZ_p$ is transverse.
Take it as the vertical axis in linear coordinates at $p=0$.
Then $\im w>0$ on the
inward normal side to first order, and
\[
              f(z,w)=(z,\lambda w)+R(z,w),\qquad
              \lambda=e^{-1},\qquad R=O(|(z,w)|^2).
\]
There is an interior point $a$ whose forward orbit tends to
zero exponentially. Here is a direct construction. Extend $R$
smoothly across the boundary, and fix $\lambda<\mu<1$.
On sequences $x_l=(z_l,w_l)$, $l\ge0$, with
$\sup_l\mu^{-l}|x_l|\le 2d$, use the operator with components
\[
 -\sum_{m=l}^{\infty}R_1(x_m),\qquad
 \lambda^l id+\sum_{m=0}^{l-1}\lambda^{l-1-m}R_2(x_m).
\]
In the indicated norm the sums involving $R$ are $O(d^2)$
and have Lipschitz constant $O(d)$, by the geometric series.
For $d>0$ small the fixed point has $a=x_0=(O(d^2),id)\in D$
and $x_{l+1}=f(x_l)$. All its terms belong to $D$ by invariance.

Along this orbit $df_{x_l}=\operatorname{diag}(1,\lambda)
+O(d\mu^l)$. The products of these matrices differ from
$\operatorname{diag}(1,\lambda^m)$ by $O(d)$ uniformly in
the number $m$ of factors, by telescoping and
$\prod_l(1+C d\mu^l)\le e^{Cd/(1-\mu)}$. Thus a normal limit
$Q$ of positive iterates of $f$ satisfies $Q(a)=p$ and
$dQ_a\ne0$. It maps $D$ into $\partial D$ by compact divergence
of the automorphisms. Near $a$ its image is a regular analytic
disc through $p$.

For each real $t$ we have $Q\circ\psi_t=\psi_t\circ Q$ by
continuity up to the boundary. Differentiating at $t=0$ shows
that $Z$ is tangent to the disc near $p$. Its restriction is
holomorphic, as seen by inward translation of smaller discs.
Its constant and linear terms vanish. If its first nonzero
term had degree $l\ge2$, the coefficient of degree $l$ of
the restricted time map in a graph coordinate would be a
nonzero multiple of $t$. But the first coordinate of $\psi_t$
on a fixed smaller disc is holomorphic and uniformly bounded
for all real $t$, again by inward translation. Its germ at $p$
agrees with that restricted time map. Cauchy's inequality gives
a contradiction. Hence $Z$ vanishes along the disc. The normal
eigenvalue is real by real tangency, and is equal to the trace,
which is holomorphic along the disc. It is therefore identically
one. The disc is contained in $K$, as asserted.

This excludes the dilation and completes the proof.
\end{proof}

\section{The Levi form near a boundary fixed point}\label{sec:half}

We now follow the flow for times of order $1/|w|$, where $w$
is a normal coordinate. At this scale the limiting flow has
a pole on the real axis. Passing above the pole will relate
the Levi forms on the two sides of the fixed point.

\begin{thm}\label{thm:half}
Let $D\Subset\C^2$ have $C^\infty$ boundary. If a positive
generator on $D$ has a boundary zero at which its differential
has trace zero, then $D$ is pseudoconvex.
\end{thm}

\begin{proof}
Let $V$ be the generator and $T_t$ its flow. We first recover
the orbit needed in the proof of Theorem~\ref{nilthm}.
There we used pseudoconvexity to eliminate part of the linear
term and tautness to study the quadratic term. In two variables
a direct comparison of weights suffices for both steps.

\smallskip
\noindent\textit{The fixed point.}
By Corollary~\ref{weights} the differential is nilpotent at
each zero satisfying \eqref{need}. Choose $p$ of maximum
Euclidean norm among these boundary zeros. No nonconstant
boundary disc passes through $p$ by Lemma~\ref{nildisc}.
Since there is only one complex tangential variable, the
vanishing of the normal row and of the trace leaves just
a possible normal column in $dV_p$.

Use coordinates centred at $p$ with $D$ above
$\im w=g(z,\bar z,s)$, $s=\re w$, $g(0)=dg(0)=0$.
Successive changes $(z,w)\mapsto(z,w+Q(z,w))$ give, as formal series,
\[
 g(z,0,s)=0,\qquad g=r(z,\bar z)+s h(z,\bar z)+O(s^2).
\]
Indeed at each degree choose $\im Q(z,s)$ to cancel the terms
depending only on $s$ and the terms pure in $z$ or $\bar z$
with their powers of $s$. This leaves the preceding degrees unchanged.
Every remaining term of $g$ contains both $z$ and $\bar z$.
We need only $h=O(|z|^2)$. In estimates involving points
we use a polynomial change performing this normalization
through a sufficiently large finite degree. Complexifying real
tangency at $\bar z=s=0$ gives the formal expansions
\[
 V_z=A(z)+wB(z)+O(w^2),\qquad
 V_w=w c(z)+w^2 C(z,w),\qquad A=O(z^2),\quad c(0)=0 .
\]
Here subscripts on $V$ denote components. On the graph,
\begin{equation}\label{eq:half-sign}
 (1-i g_s)V_w-2i g_z V_z\ \in [0,\infty).
\end{equation}

Write $k=\operatorname{ord}r$, with value $\infty$ for a flat
series. For finite $k$ the weight calculation in the proof of
Lemma~\ref{oneweak} gives
\begin{equation}\label{eq:half-weight}
          B(0)=0,\qquad A=O(z^{k+1}),\qquad c=O(z^k).
\end{equation}
Indeed, \eqref{c2weight} uses only the mixed terms of $r$,
the absence of pure terms in $g$ and the sign in
\eqref{eq:half-sign}. No condition on the sign of the leading
polynomial of $r$ enters that calculation.

If $k=\infty$, give $z,\bar z$ weight $1/2$ and
$w,\bar w$ weight $1$.
Then $V_z$ has weight at least $1$, $V_w$ has weight at
least $3/2$, and the graph function has weight at least $1$.
The comparison of real trajectories in Section~\ref{corank}
therefore gives \eqref{arcadm} with exponent $1/2$.
This initial estimate uses no pseudoconvexity. For the arc
$\gamma(\zeta)=\zeta$ we may take $L$ arbitrarily large,
so the estimate for the first derivative gives $A=0$ formally.
Now \eqref{arclam} gives $\lambda=0$ formally, whence
$\lambda_1=0$ by nonnegativity and $c=0$ by \eqref{arcpure}.

If $B(0)\ne0$, the formal curve $(\gamma_*,0)$ with
$\gamma_*'=B(\gamma_*)$, $\gamma_*(0)=0$, consists of zeros
in the formal boundary. On it $dV\,e=(B,0)$ is its velocity.
The change back to holomorphic coordinates in the proof of
Lemma~\ref{oneweak} therefore gives \eqref{arcformal}.
Estimate \eqref{arcgradient} uses only tangency, the sign
in \eqref{eq:half-sign} and smoothness. The radial differential
equation, \eqref{arcerror} and \eqref{arcreal}, followed by
the weighted supremum estimate in Section~\ref{corank},
give a nonconstant boundary disc through $p$, a contradiction.
This proves
$B(0)=0$ in the flat case too.

\smallskip
\noindent\textit{An orbit.}
We have $dV_p=0$ and the quadratic part of the field is
$(a zw+b w^2,c_0 w^2)$, where $c_0\ge0$ by
\eqref{eq:half-sign}. If $c_0=0$, the second case of
Lemma~\ref{logtimes} gives $a=0$. The Fourier argument
in the proof of Lemma~\ref{jets}, with tangential radius
$d^\nu$ for $2/3<\nu<1$ and normal radius $d/4$, would
then give $V=0$. It uses only boundedness of the real
iterates and an interior tangent ball.
Thus $c_0>0$. Rescale time by a positive constant to make
$c_0=1$, and denote the coefficient of $zw$ after rescaling
by $\alpha$.

Apply the approximate orbit construction in the proof of
Lemma~\ref{orbits} to $f=T_1$. It uses the quadratic jet just obtained,
real tangency to third order, and Cauchy's inequality for
inverse iterates on interior balls. It gives an orbit
$x_j=f^j(a_+)$ tending to $p$, with
\begin{equation}\label{eq:half-orbit}
 \delta(x_j)\asymp j^{-2},\qquad
 |x_j-p|=O(j^{-1}L_j^M),\qquad
 \re w_j=-1/j+O(j^{-2}L_j^M)
\end{equation}
for some $M$, where $L_j=1+\log j$ and $\delta$ denotes the
distance to the boundary.
Every normal limit of $f^j$ maps $D$ into $\partial D$ by
compact divergence of the automorphisms. Since there is no nonconstant
boundary disc through $p$, we have $f^j\to p$ uniformly on
compact sets. In particular the derivatives tend to zero on
compact sets. This is precisely the convergence used in the
proof of \eqref{powerbd}. The matrix estimate there now gives,
for some $\eta>0$,
\begin{equation}\label{eq:half-power}
 \|d(f^j)_{a_+}\|=O(j^{-\eta}).
\end{equation}

Write $l=\operatorname{ord}h$. The case $k=l=\infty$ is
impossible. In the chart normalized through degree $J$ we have
\[
 |g(z,\bar z,s)|\le C_J\big((|z|+|s|)^{J+1}+s^2|z|^2\big).
\]
Choose $J>2$ so that $2/J<\eta$. The estimate and
\eqref{eq:half-orbit} put the discs
$(z_j+\zeta j^{-2/J},w_j)$, $|\zeta|<1$, in $D$ for large $j$,
since the change in height of the graph is $o(j^{-2})$.
Cauchy's inequality for $f^{-j}$ on these discs gives
$\|d(f^j)_{a_+}\|\ge c j^{-2/J}$, contradicting
\eqref{eq:half-power}.

If $k=2$, the Levi form at $p$ is nonzero. Its sign must be
positive since $p\in L(D)$ and $L(D)\cap N=\varnothing$ by
Lemma~\ref{localcriterion}. This gives local pseudoconvexity at
$p$. If $N$ were nonempty, \eqref{frontbasic} would contradict
this conclusion. Hence the theorem holds in this case, and we
may assume $k>2$.

\smallskip
\noindent\textit{Passage above the pole.}
Put $m=\min(k/2,l)$, so $1<m<\infty$.
Let $P$ be the homogeneous term of degree $2m$ in $r$, and
$H$ the term of degree $m$ in $h$, understood to be zero for
a nonintegral degree. At least one of $P,H$ is nonzero.
Use the dilation
\[
 z=\epsilon^{1/m}Z,\qquad w=\epsilon W,\qquad
 t=\tau/\epsilon,\qquad S=\re W .
\]
In these coordinates the boundary and the differential
equation have the forms
\begin{align}
 \im W&=\epsilon\big(P(Z,\bar Z)+S H(Z,\bar Z)+o(1)\big),
                  \label{eq:half-scaled-graph}\\
 \dot W&=W^2+o(1),\qquad \dot Z=\alpha WZ+o(1).
                  \label{eq:half-scaled-flow}
\end{align}
The errors tend to zero in $C^2$ on bounded sets, using smooth
extensions across the boundary. In particular the equations
of the limiting flow do not involve $P$ or $H$. We will recover
both polynomials from the first variation of the Levi form.
For the estimates, observe that all terms in $g$
divisible by $s^2$ have additional weight at least $2/m$.
In the field the pure tangential term $A$ has order at least
$2m+1$ and $c$ has order at least $2m$. The $w^2$ term
in $V_z$ contributes $O(\epsilon^{1-1/m})$. These assertions
and their differentiated versions follow by Taylor expansion,
for example after normalization through degree $J>6m+6$.

Fix $Z$ and start at the point of
\eqref{eq:half-scaled-graph} with that coordinate and $S=1$.
For any $u\in\R\setminus\{0\}$ join $0$ to $1-1/u$ by a
piecewise smooth arc in the closed upper half-plane avoiding
$1$, with interior in the open half-plane. The limiting
solution along this arc is
\[
 W(\tau)=(1-\tau)^{-1},\qquad
 Z(\tau)=Z(1-\tau)^{-\alpha}.
\]
It is bounded on the arc. For $u<0$ the two real times lie on
opposite sides of the pole, so that one cannot obtain the
endpoint by following the limiting real trajectory. The
positive imaginary flow is essential here. The scaled endpoint and its
differential therefore tend to the endpoint and differential
of the limiting flow, which for general initial data is
\[
 (Z_0,W_0)\longmapsto
  \left(Z_0(1-\tau W_0)^{-\alpha},
                      W_0/(1-\tau W_0)\right).
\]
To justify the continuation for boundary initial data, first
take interior points tending to the initial point. Along the arc
their images are given by the holomorphic semigroup.
In the real parameter of the arc its equation is
\eqref{eq:half-scaled-flow} multiplied by the complex velocity
of the arc. Continuous dependence for the smoothly extended
equation, including its variational equation, keeps these
solutions in a fixed bounded scaled set. At the endpoint the
time is real, so taking the initial points to the boundary gives
the real flow and its differential there. This uses no
holomorphic extension across the boundary.

At the endpoint the limiting coordinates are $(u^\alpha Z,u)$,
with $\arg u=\pi$ if $u<0$. The limiting differential maps
$(1,0)$ to $(u^\alpha,0)$, and its normal entry is $u^2$.
Use the graph minus $\im W$ in \eqref{eq:half-scaled-graph}
as defining function. Its factor under pullback by the real
time map tends to $u^2$, by evaluation on the normal.
A complex tangent with first coordinate one has second
coordinate $O(\epsilon)$. The Levi transformation law on this
vector, divided by $\epsilon$, consequently gives
\begin{equation}\label{eq:half-cocycle}
 |u^\alpha|^2
 \big(\Delta P(u^\alpha Z)+u\Delta H(u^\alpha Z)\big)
       =u^2\big(\Delta P(Z)+\Delta H(Z)\big).
\end{equation}
Here $\Delta$ is the planar Laplacian. The transformation law
holds up to the boundary since the real time map and its inverse
are smooth there and satisfy the Cauchy--Riemann equations to
every order.

Compare the two degrees in $Z$ in \eqref{eq:half-cocycle}. For $u>0$ the
maximum of the absolute value on the unit circle in either
nonzero identity gives $\re\alpha=1/m$. For $u=-1$ the same
argument gives $|e^{i\pi\alpha}|=1$, hence $\alpha=1/m$.
Thus $\Delta H$ changes sign under rotation by $\pi/m$,
while $\Delta P$ is invariant under that rotation.
The angular frequencies of $\Delta H$ have absolute value at
most $m-2$ if $H\ne0$, so none can change sign under this
rotation. The frequencies of $\Delta P$ have absolute value
at most $2m-2$, so only the constant one can be invariant.
Neither $P$ nor $H$ has harmonic terms. We conclude that
\begin{equation}\label{eq:half-radial}
 m\in\mathbb N,\qquad m\ge2,\qquad
 P=a|Z|^{2m},\quad a\ne0,\qquad H=0.
\end{equation}

In particular $k=2m$ and $l>m$. We claim that $a>0$.
If $a<0$, at $s=0$ the circles
$|z|=r_0$, $w=0$, lie inside $D$ for small fixed $r_0>0$.
This persists for $w$ in a small disc about zero.
For $w=it$, $t>0$ small, the full closed discs are inside
as well. The Cauchy integral in $z$ as in the proof of
Lemma~\ref{localcriterion} therefore extends $f^{-j}$ to a
common neighbourhood of $p$ with uniformly bounded derivatives
on a smaller neighbourhood. This contradicts
$f^{-j}(x_j)=a_+$ and $f^{-j}(p)=p$.

\smallskip
\noindent\textit{The sign near the normal direction.}
Away from the normal axis the leading polynomial determines
the Levi sign. Near the axis we shall follow the real flow
towards $p$. For the limiting flow the quotient $z/w^{1/m}$
is constant. For the actual flow it has a limit which is
holomorphic in the interior initial point. Boundary uniqueness
will then exclude an open set of negative Levi values.
First, for every fixed $c>0$ the tangential Levi form is
strictly positive at all sufficiently small boundary points
with $z\ne0$ and $|z|^m\ge c|s|$. Indeed take
$\epsilon=|z|^m$ in \eqref{eq:half-scaled-graph}.
Then $|Z|=1$, $|S|\le 1/c$, and the Levi form divided by
$\epsilon$ tends uniformly to the strictly positive form of
$a|Z|^{2m}$.

For each sign consider the connected open set
\[
 0<\pm s<s_0,\qquad |z|^m<|s|,\qquad
 0<\im w-g(z,\bar z,s)<s^2 .
\]
We include its lower face $\im w=g(z,\bar z,s)$ when taking
continuous limits. By \eqref{eq:half-scaled-graph},
$w=s+iO(s^2)$ uniformly on these sets and their lower faces.
Put
\[
                     U=-1/w,\qquad v=z/w^{1/m},
\]
choosing a branch on each half-plane $\pm\re w>0$.
Initially $|\re U|\asymp |s|^{-1}$, $\im U=O(1)$ and
$|v|\le1$. In real time the equations are
\begin{equation}\label{eq:half-uv}
 U'=1+E(U,v),\qquad v'=F(U,v).
\end{equation}
For $|v|\le3$, $|\im U|\le|\re U|$ and $|U|$ large we have,
with $\beta=1/m$,
\[
              |E|\le C|U|^{-\beta},\qquad
              |F|\le C|U|^{-1-\beta}.
\]
Indeed $U'=V_w/w^2$ and
$v'=w^{-1/m}(V_z-zV_w/(mw))$. The terms in $zw$ cancel.
The remaining terms in the parentheses are
$O(|w|^{1+2/m})$ by \eqref{eq:half-weight} and
\eqref{eq:half-radial}, including the term in $w^2$
since $m\ge2$.

Let $R=|s|^{-1}$ and follow time $t=\sigma T$, $T\ge0$,
with $\sigma=\operatorname{sgn}(\re U(0))$. This sign is fixed
on each of the two sets. As long as the estimates apply,
$\sigma\re U$ increases with $T$ at speed between $1/2$ and $2$.
The changes in $\im U$ and $v$ are bounded respectively by
\[
 C\int_0^T(R+t)^{-\beta}\,dt\le C T R^{-\beta},\qquad
 C\int_0^T(R+t)^{-1-\beta}\,dt\le C'R^{-\beta}.
\]
For $s_0$ sufficiently small these bounds exclude an exit from
the region of the estimates. Thus $|U|\asymp R+T$ for all
$T\ge0$, and $v$ tends to a limit $v_\infty$ with
\[
 |v_\infty-v(\sigma T)|\le C(R+T)^{-\beta},\qquad
 |v_\infty-v(0)|\le C|s|^\beta.
\]
The convergence is uniform up to the lower face. Hence
$v_\infty$ is holomorphic on each open set and continuous up
to that face. It is not identically zero on either set, as is
seen by taking $|z|=|s|^{1/m}/2$ for small $|s|$.

At any point of the lower face where $v_\infty\ne0$, the
ratio $|z(t)|^m/|w(t)|$ tends to a positive number. Thus the
orbit eventually lies where $|z(t)|^m\ge c|\re w(t)|$ for
some $c>0$ depending on the initial point. Since the orbit
tends to $p$, its Levi form is eventually strictly positive.
The real time maps preserve Levi sign, so it was strictly
positive initially.

A strictly negative Levi value on the lower face would
therefore give a relatively open piece on which $v_\infty=0$.
For each fixed $z$ near the point in question, extend
$v_\infty(z,\cdot)$ by zero across the corresponding smooth
arc in the $w$-plane. This extension is holomorphic by Morera's
theorem and hence vanishes near the arc. Varying $z$ gives an
open set of zeros inside, contrary to the identity theorem.

This proves local pseudoconvexity near $p$. If $N$ were
nonempty, the convergence $f^j\to p$ on compact subsets of $D$
would imply $p\in\overline N$ by \eqref{frontbasic}.
Thus $N=\varnothing$, and $D$ is pseudoconvex.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{mainc2}]
Let $D\Subset\C^2$ have $C^\infty$ boundary and noncompact
automorphism group. Suppose $N\ne\varnothing$. By normality,
a compactly divergent sequence of automorphisms has a
subsequence converging on compact subsets of $D$ to a map
into $\partial D$. If some such limit is nonconstant,
Proposition~\ref{prop:rankoneflow} gives a positive generator
satisfying \eqref{need}. If all such limits are constant,
Section~\ref{secondpass} gives the same conclusion.
In either case Theorem~\ref{thm:half} contradicts the
existence of a point with negative Levi form.

It follows from the Levi criterion that $D$ is pseudoconvex.
The proof of Theorem~\ref{main} in
Sections~\ref{construction}--\ref{lie} applies also for $n=2$.
Hence every point of $\partial D$ has finite D'Angelo one-type.
\end{proof}

\end{document}